\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{123951}
\definecolor{accent}{HTML}{006C68}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Boundary Terms in the Sinkhorn Divergence},
  pdfauthor={Zhide Duan}]{hyperref}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\di}{\partial_{\mathrm{in}}}
\newcommand{\FI}{\mathcal I}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\numberwithin{equation}{section}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Boundary Terms in the Sinkhorn Divergence\par}
  \medskip
  {\large Interval Expansions, Non-Affine Hessian Geometry, and Regularity Obstructions\par}
  \bigskip
  {\normalsize\bfseries Zhide Duan\par}
  \smallskip
  {\small Tongji University, Shanghai, China\\
  \href{mailto:2252878@tongji.edu.cn}{\texttt{2252878@tongji.edu.cn}} \quad$\cdot$\quad
  ORCID: \href{https://orcid.org/0009-0001-4324-4422}{\texttt{0009-0001-4324-4422}}\par}
  \medskip
  {\small\color{accent} 29 December 2026}
\end{center}
\bigskip

\begin{abstract}
We investigate the small-regularization asymptotics of the Sinkhorn divergence $S_\e(\mu,\nu)$ with squared Euclidean cost $|x-y|^2$ and entropy multiplier $\e>0$ for fixed compactly supported probability measures. When $\mu$ and $\nu$ have strictly positive $C^2$ densities on compact intervals and vanish outside, debiasing fails to cancel the boundary layer of width $h=\sqrt\e$: unless corresponding endpoint densities coincide, the bias $S_\e-W_2^2$ is strictly negative of order $\e^{3/2}$, with coefficient equal to minus a universal positive constant $C$ times the sum of squared differences of endpoint square roots. At order $\e^2$, the second coefficient combines the interior displacement-interpolated Fisher information with an explicit endpoint-derivative correction. When the endpoint traces match, the $\e^2$ term can take either sign and can vanish for non-translates; we then identify the full $\e^{5/2}$ coefficient, which simplifies under matched traces to a strictly negative universal constant $\mathcal K<-10^{-3}$ times a weighted sum of squared endpoint slope differences, certified via rational arithmetic for the continuous half-line problem. We also determine the sharp class-wide interior regularity threshold for isolating the leading endpoint law in one dimension, obtaining a sharp H\"older threshold at $\beta=1/2$ and sharp remainder $O(\e^{1+\beta})$ for $0<\beta\le1$.

In dimensions $d\ge2$, for a convex source domain $\Omega$, $C^2$ boundaries, strictly positive Lipschitz densities, and a uniformly elliptic $C^{1,1}$ gradient transport diffeomorphism $T=\nabla\Phi$, we establish the leading surface law of order $\e^{3/2}$ with remainder $O(\e^2)$ and prove that the surface coefficient $L_\partial$ vanishes if and only if $DT(x)\,n(x)=n(x)$ everywhere on $\partial\Omega$. We then analyze the second-order $\e^2$ regime for both smooth and Lipschitz data. First, when $f\in C^1(\overline\Omega)$ and $\Phi|_{\overline\Omega}$ admits a $C^3$ extension to a neighborhood of $\overline\Omega$ (with possibly nonconvex target $\Lambda$), we prove the complete expansion $S_\e-W_2^2=L_\partial\e^{3/2}+B\e^2+o(\e^2)$ in terms of the Hessian Riemannian metric $G=M=DT$, its cubic tensor $A_{ijk}=\partial_k M_{ij}$, its boundary $G$-mean curvature $H_G$, and normal derivatives; moreover, whenever $L_\partial=0$, every boundary contribution to $B$ cancels pointwise, leaving a pure interior functional. Second, under the original Lipschitz regularity of the surface law, we show that a constant $\e^2$ coefficient need not exist: an explicit smooth polynomial map $T(x)=(\frac38+\frac58|x|^2)x$ on the unit ball with a positive Lipschitz radially oscillating density produces a nondegenerate compact cluster interval $[b_*-a_{\mathrm{osc}},b_*+a_{\mathrm{osc}}]$ ($a_{\mathrm{osc}}>0$) for $(S_\e-W_2^2-L_\partial\e^{3/2})/\e^2$. In general, under the surface-law hypotheses, the cluster set of this normalized remainder is always a nonempty compact interval captured by the fixed mesh $s_n=(n+1)^{-1/4}$. Finally, via finite-round Sinkhorn kernel normalizations on finite cell partitions, we construct explicit finite-sum sequences—using only exact cell masses and pairwise distances, without knowledge of $T$ or $\Phi$—whose Cauchy property is equivalent to the existence of a constant $\e^2$ coefficient and whose subsequential limits recover the entire cluster interval. The main higher-dimensional theorems (and the two-term interval expansion) are formally verified in Lean~4.
\end{abstract}

\noindent{\small\textbf{MSC 2020.} 49Q22, 45G10, 41A60.}

\section{Introduction}\label{sec:main}

\subsection{Why debiasing leaves a boundary layer}
Consider two uniform probability measures on compact intervals of lengths $1$ and $4$, placed in any relative position on $\R$. Because both densities are constant on their supports, every interior derivative vanishes identically. Yet as the entropic regularization parameter $\e\downarrow0$, the Sinkhorn divergence $S_\e(\mu,\nu)$ systematically underestimates the squared Wasserstein distance $W_2^2(\mu,\nu)$:
\[
  S_\e(\mu,\nu)-W_2^2(\mu,\nu)
  =-\tfrac12 C\,\e^{3/2}+O(\e e^{-c/\sqrt\e}),
  \qquad C\simeq 0.175826.
\]
The mechanism behind this $\e^{3/2}$ deficit is elementary once viewed on the natural diffusion scale $h=\sqrt\e$. Near each endpoint of a support interval, a Gaussian kernel of width $h$ loses mass across the boundary. To preserve the prescribed marginal, the Schr\"odinger scaling factor must form a multiplicative boundary layer of width $h$, whose $O(1)$ logarithmic scaling over an $O(h)$ boundary mass contributes $O(h)$ to the centered entropic cost $F_h$ (and thus $O(h^3)=O(\e^{3/2})$ to the unrescaled cost).

One might expect the Sinkhorn debiasing formula to cancel this boundary effect. However, as we show below, the cross-transport between two intervals equilibrates at each endpoint at the \emph{geometric mean} $\sqrt{u(e)v(e)}$ of the two endpoint densities, whereas the average of the two self-transports pays the \emph{arithmetic mean} $\frac12(u(e)+v(e))$. Subtraction therefore leaves the exact AM--GM deficit
\[
  2\sqrt{u(e)v(e)}-u(e)-v(e) = -\big(\sqrt{u(e)}-\sqrt{v(e)}\big)^2 \le 0,
\]
which vanishes if and only if the corresponding endpoint densities coincide. Remarkably, the same universal constant $C$, governed by a single half-line integral equation, reappears in every dimension $d\ge2$ over curved boundaries.

To fix notation, let $\Pi(\mu,\nu)$ denote the set of probability couplings of $\mu$ and $\nu$. For $\e>0$ we define the entropic optimal transport cost and the Sinkhorn divergence by
\begin{align}
  E_\e(\mu,\nu)&=\inf_{\gamma\in\Pi(\mu,\nu)}
    \left\{\int |x-y|^2\dd\gamma +\e\,\KL(\gamma\mid\mu\otimes\nu)\right\},
        \label{eq:cost}\\
  S_\e(\mu,\nu)&=E_\e(\mu,\nu)-\tfrac12 E_\e(\mu,\mu)-\tfrac12 E_\e(\nu,\nu),
        \label{eq:debias}
\end{align}
where $\KL(P\mid Q)=\int\log(\mathrm dP/\mathrm dQ)\dd P$ if $P\ll Q$ and $+\infty$ otherwise. Because we use the full squared distance $|x-y|^2$ without a factor of $1/2$, the unregularized limit is $W_2^2(\mu,\nu)$. Throughout the paper, the marginals $\mu,\nu$ are held fixed as $\e\downarrow0$, and we write $h=\sqrt\e$.

\subsection{Main results in one dimension}
Let $\mu=f\,\mathrm dx$ and $\nu=g\,\mathrm dy$ be supported on nondegenerate compact intervals $I,J\subset\R$. Assume that $f\in C^2(I)$ and $g\in C^2(J)$ have strictly positive minima on their respective closed intervals, and vanish identically outside. Let $X,Y:[0,1]\to\R$ be their increasing quantile functions, and write the densities in quantile coordinates as
\[
  u(s)=\frac1{X'(s)}=f(X(s)),\qquad v(s)=\frac1{Y'(s)}=g(Y(s)),\qquad 0\le s\le1.
\]
In sums over endpoints, $e$ ranges over $\{0,1\}$, and $\di$ denotes the inward derivative in the indicated coordinate (so $\di u(0)=u'(0)$ and $\di u(1)=-u'(1)$).

The universal boundary constants arise from the Gaussian kernel $G(r)=\pi^{-1/2}e^{-r^2}$ on the half-line. Let $m:[0,\infty)\to(0,\infty)$ be the unique bounded positive continuous solution of the nonlinear integral equation
\begin{equation}\label{eq:half}
  m(s)\int_0^\infty G(s-t)m(t)\dd t=1\qquad(s\ge0),
\end{equation}
and define its first two logarithmic moments by
\begin{equation}\label{eq:moments}
  C=\int_0^\infty\log m(s)\dd s,\qquad C_1=\int_0^\infty s\log m(s)\dd s.
\end{equation}
In Section~\ref{sec:profile} we give a self-contained construction of $m$, prove that $m(s)-1$ and $m'(s)$ decay exponentially as $s\to\infty$, and establish the strict lower bounds $C>1/(4\sqrt\pi)$ and $C_1>1/32$ (despite the fact that $m$ undershoots $1$ on a nonempty region). Appendix~\ref{sec:cert} further provides computer-assisted rational enclosures to 18 decimal digits for $C$, $C_1$, and $C_2=\int_0^\infty s^2\log m(s)\dd s$.

\begin{theorem}[Two-term interval expansion]\label{th:interval}
Under the $C^2$ positive-density interval hypotheses above,
\begin{equation}\label{eq:main}
  S_\e-W_2^2=-C\,A\,\e^{3/2}+B\,\e^2+O(\e^{5/2}),
  \qquad A=\sum_{e\in\{0,1\}}\big(\sqrt{u(e)}-\sqrt{v(e)}\big)^2.
\end{equation}
The second-order coefficient is given by
\begin{align}
  B={}&\frac1{16}\int_0^1
  \left[\left(\frac{v}{3u}-\frac12\right)u'^2+
        \left(\frac{u}{3v}-\frac12\right)v'^2+\frac{u'v'}3\right]\dd s
  \notag\\
  &\hspace{8mm} - C_1\sum_{e\in\{0,1\}}(u-v)(e)\,\di(u-v)(e).
  \label{eq:B}
\end{align}
In particular, $S_\e-W_2^2=o(\e^{3/2})$ if and only if $u(0)=v(0)$ and $u(1)=v(1)$; otherwise the Sinkhorn divergence strictly underestimates $W_2^2$ for all sufficiently small $\e$.
\end{theorem}

The bulk integral in \eqref{eq:B} has a clean geometric interpretation in terms of displacement interpolation. For a positive $C^1$ density $q$ on an interval $K$, denote its \emph{interior} Fisher information by $\FI_{\mathrm{int}}(q)=\int_K (q'^2/q)\dd x$. If $q_t$ is the displacement interpolant with quantile function $(1-t)X+tY$, then the integral in \eqref{eq:B} equals
\begin{equation}\label{eq:FI}
  \frac1{16}\left(\int_0^1\FI_{\mathrm{int}}(q_t)\dd t
              -\tfrac12\FI_{\mathrm{int}}(f)-\tfrac12\FI_{\mathrm{int}}(g)\right).
\end{equation}
Indeed, changing variables gives $\FI_{\mathrm{int}}(f)=\int_0^1 u'^2\dd s$. For the interpolant, the reciprocal quantile derivative is $w_t=((1-t)/u+t/v)^{-1}$. Setting $\theta=t w_t/v$ at fixed $s$, we have $w_t=(1-\theta)u+\theta v$, $\mathrm d\theta/\mathrm dt=w_t^2/(uv)$, and $\partial_s w_t=w_t((1-\theta)u'/u+\theta v'/v)$; integrating $(\partial_s w_t)^2$ over $\theta\in[0,1]$ yields \eqref{eq:FI}. The subscript ``int'' is essential: because $f$ and $g$ jump discontinuously to zero at their endpoints, their square roots do not lie in $H^1(\R)$, and replacing the full-space Fisher information by $\FI_{\mathrm{int}}$ omits both the leading $\e^{3/2}$ term in \eqref{eq:main} and the endpoint-derivative term in \eqref{eq:B}.

When the endpoint traces match ($A=0$), the second-order coefficient $B$ can have either sign and can even vanish for genuinely distinct, non-translate pairs (Corollary~\ref{cor:sign}). To resolve this double-vanishing regime, Section~\ref{sec:fifth} pushes the expansion to order $\e^{5/2}$ under the same $C^2$ hypotheses: Theorem~\ref{th:fifth} identifies the complete coefficient $T_5$ in terms of two decoupled half-line quadratic variational problems. Whenever $u(e)=v(e)$ at both endpoints, $T_5$ simplifies to
\[
  T_5 = \mathcal K\sum_{e\in\{0,1\}} u(e)\big(u'(e)-v'(e)\big)^2,
  \qquad \mathcal K < -10^{-3},
\]
where the strict negativity of $\mathcal K$ is certified in Appendix~\ref{sec:sign-cert}. Consequently, at the double-vanishing root $a_*=(21-\sqrt{231})/12$, any endpoint slope mismatch forces a strict underestimate of exact order $\e^{5/2}$.

Finally, it is natural to ask how much interior regularity is actually needed for the leading endpoint law $S_\e-W_2^2=-CA\e^{3/2}+o(\e^{3/2})$ to hold. In Section~\ref{sec:rough}, Theorem~\ref{th:rough} characterizes this threshold via the interior Gaussian increment energy $Q_h(\sqrt f)$: the condition $Q_h(\sqrt f)+Q_h(\sqrt g)=o(h)$ is always sufficient, and is also \emph{necessary} when comparing $\mu$ against any fixed dilation $(a^2\mathrm{id})_\#\mu$ with $a>1$. In H\"older spaces $C^{0,\beta}$ ($0<\beta\le1$), the remainder after subtracting $-CA\e^{3/2}$ is $O(\e^{1+\beta})$, and this rate is sharp for every $0<\beta\le1$. Thus positivity and continuity alone do not isolate the endpoints: the boundary law persists throughout $C^{0,\beta}$ if and only if $\beta>1/2$, and can fail at the critical exponent $\beta=1/2$.

\subsection{Higher dimensions: surface law, Hessian geometry, and regularity obstructions}
We now turn to dimensions $d\ge2$. Let $\Omega,\Lambda\subset\R^d$ be bounded domains with $C^2$ boundaries, and assume that the source domain $\Omega$ is convex (convexity of $\Lambda$ is not required). Let $f$ and $g$ be strictly positive Lipschitz probability densities on $\overline\Omega$ and $\overline\Lambda$, respectively, extended by zero outside. Suppose that $T=\nabla\Phi$ pushes $\mu=f\,\mathrm dx$ forward to $\nu=g\,\mathrm dy$ and defines a $C^{1,1}$ diffeomorphism between $\overline\Omega$ and $\overline\Lambda$ satisfying the uniform ellipticity bounds $\lambda I_d\le DT\le L I_d$ for some $0<\lambda\le L<\infty$ (with $DT$ Lipschitz up to $\partial\Omega$). Notice that these are direct hypotheses on the transport map; we do not invoke Caffarelli's boundary regularity theory. Convexity of $\Omega$ is used to integrate $DT$ along chords in the source domain (and, in Section~\ref{sec:nonaffine}, to parametrize $\overline\Omega$ by rays from an interior point).

\begin{theorem}[Higher-dimensional surface law]\label{th:surface}
Under the hypotheses above, let $n(x)$ denote the outward unit normal to $\partial\Omega$, set $M(x)=DT(x)$, and write $b(x)=M(x)^{-1}n(x)$. Then
\begin{equation}\label{eq:surface}
  S_\e-W_2^2=L_\partial\e^{3/2}+O(\e^2),
  \qquad L_\partial=-C\int_{\partial\Omega}
  f(x)\left(1+|b(x)|-2\sqrt{n(x)\cdot b(x)}\right)\dd S(x).
\end{equation}
The integrand is nonnegative everywhere on $\partial\Omega$, and $L_\partial=0$ if and only if $DT(x)\,n(x)=n(x)$ for all $x\in\partial\Omega$.
\end{theorem}

The geometry of the integrand in \eqref{eq:surface} becomes transparent upon rewriting the bracket as
\[
  1+|b|-2\sqrt{n\cdot b}
  =\big(1-\sqrt{n\cdot b}\big)^2 + \big(|b|-n\cdot b\big).
\]
By Cauchy--Schwarz, both terms are nonnegative: the first measures the mismatch in the normal stretch $\sqrt{n\cdot M^{-1}n}$, while the second measures the misalignment between $M^{-1}n$ and the outward normal $n$. Equality holds if and only if $b=n$, i.e., $DT(x)n(x)=n(x)$, and continuity with $f>0$ yields the global vanishing criterion. In one dimension $T'=u/v$, so $f(1+|b|-2\sqrt{n\cdot b})$ reduces to $(\sqrt u-\sqrt v)^2$.

In higher dimensions, however, matching boundary density values no longer guarantees cancellation. For instance, if $\Omega$ is the unit ball and $\Lambda=M\Omega$ is its image under a symmetric positive definite linear map $M\ne I_d$ with $\det M=1$, both uniform densities are identical, yet the surface integral in \eqref{eq:surface} is strictly positive because the unit normals of the sphere span $\R^d$. For symmetric positive definite affine transport on $C^3$ domains (without assuming convexity) with a strictly positive density admitting a $C^2$ extension to a neighborhood of the closure, Proposition~\ref{prop:curvature} in Section~\ref{sec:surface} pushes this expansion to order $\e^2$, isolating the exact boundary mean-curvature contribution and showing that for planar uniform laws with $\det M=1$ the $\e^2$ coefficient vanishes identically.

For general \emph{non-affine} transport maps under the strengthened regularity $f\in C^1(\overline\Omega)$ and a $C^3$ neighborhood extension of $\Phi|_{\overline\Omega}$, the geometry of the second-order $\e^2$ coefficient is governed by the Hessian Riemannian metric $G=M=DT$ on $\Omega$. Define its volume element, relative density, cubic tensor (in the ambient affine connection), and trace 1-form by
\[
  \mathrm dV_G=\sqrt{\det M}\dd x,\qquad
  \rho=\frac{f}{\sqrt{\det M}},\qquad
  A_{ijk}=\partial_k M_{ij},\qquad
  \tau_k=M^{ij}A_{ijk}=\partial_k\log\det M,
\]
with all pointwise norms $|\cdot|_G$ computed in the metric $G$. On $\partial\Omega$, put $\sigma=(n\cdot M^{-1}n)^{1/2}$, let $N=M^{-1}n/\sigma$ be the $G$-unit outward normal, let $\mathrm dS_G=\sqrt{\det M}\,\sigma\dd S$ be the induced $G$-surface measure, and let $H_G$ be the $G$-mean curvature of $\partial\Omega$ (the tangential trace of the Levi-Civita covariant derivative $\nabla^G N$ with Christoffel symbols $\Gamma(v,w)=\frac12 M^{-1}A(v,w,\cdot)$, positive for a Euclidean sphere). Define the geometric second-order functional
\begin{equation}\label{eq:B-hessian}
  \mathcal B(G,\rho)=\int_\Omega \rho\left[
    \frac{|d\log\rho|_G^2}{16}+\frac{|A|_G^2}{48}-\frac{|\tau|_G^2}{64}
  \right]\mathrm dV_G
  +\int_{\partial\Omega}\left[
    -2C_1\,d\rho(N)+\big(\tfrac18-2C_1\big)H_G\rho
  \right]\mathrm dS_G,
\end{equation}
and write $\mathcal B(I,f)$ on $\Omega$ and $\mathcal B(I,g)$ on $\Lambda$ for the corresponding Euclidean functionals (where $A=0$ and $\tau=0$).

\begin{theorem}[Second-order bias for non-affine transport]\label{th:nonaffine}
Assume the hypotheses of Theorem~\ref{th:surface} (valid for all $d\ge1$), and suppose further that $f\in C^1(\overline\Omega)$ and that $\Phi|_{\overline\Omega}$ admits a $C^3$ extension to an open neighborhood of $\overline\Omega$ (convexity of $\Lambda$ is still not required). Then
\begin{equation}\label{eq:nonaffine}
  S_\e(\mu,\nu)-W_2^2(\mu,\nu)=L_\partial\,\e^{3/2}+B\,\e^2+o(\e^2),
  \qquad B=\mathcal B(M,\rho)-\tfrac12\mathcal B(I,f)-\tfrac12\mathcal B(I,g).
\end{equation}
Moreover, if $L_\partial=0$ (equivalently, $DT(x)\,n(x)=n(x)$ for all $x\in\partial\Omega$), then all boundary contributions to $B$ cancel pointwise on $\partial\Omega$, leaving the pure interior limit
\begin{equation}\label{eq:matched-limit}
  \lim_{\e\downarrow0}\frac{S_\e-W_2^2}{\e^2}
  =\int_\Omega f\left(\frac{|d\log\rho|_G^2}{16}+\frac{|A|_G^2}{48}-\frac{|\tau|_G^2}{64}\right)\dd x
   -\frac1{32}\int_\Omega\frac{|df|^2}{f}\dd x
   -\frac1{32}\int_\Lambda\frac{|dg|^2}{g}\dd y.
\end{equation}
\end{theorem}

Theorem~\ref{th:nonaffine} unifies the entire second-order picture: when $M$ is constant it reduces to the affine curvature formula of Proposition~\ref{prop:curvature}, and when $d=1$ it reproduces the interval coefficient \eqref{eq:B} of Theorem~\ref{th:interval}. Remarkably, the extra $C^1$ regularity on $f$ cannot be dropped back to the Lipschitz hypotheses of Theorem~\ref{th:surface}: without it, the normalized second-order remainder can oscillate persistently across scales.

\begin{theorem}[Lipschitz obstruction and cluster-interval structure]\label{th:obstruction}
\begin{enumerate}
  \item For every dimension $d\ge2$, let $U=\{x\in\R^d:|x|<1\}$ be the unit ball, and define the smooth polynomial transport $T=\nabla\Phi$ and positive Lipschitz density $f_{1/2}$ on $U$ by
  \[
    \Phi(x)=\frac{3}{16}|x|^2+\frac{5}{32}|x|^4,\quad
    T(x)=\left(\frac38+\frac58|x|^2\right)x,\quad
    f_{1/2}(x)=\frac{1+\tfrac12 t\chi(t)}{Z_{1/2}},
  \]
  where $t=1-|x|$, $\chi(t)=\sin(\log(1+|\log t|))$ (with $t\chi(t)$ extended continuously by $0$ on $\partial U$), $Z_{1/2}=\int_U(1+\frac12 t\chi(t))\dd x$, and $\nu=T_\#\mu$. Then $(\mu,\nu,T)$ satisfies every hypothesis of Theorem~\ref{th:surface}, $T$ is non-affine, $L_\partial<0$, and there exist explicit constants $b_*\in\R$ and $a_{\mathrm{osc}}=\frac{25|\partial U|C_1}{162 Z_{1/2}}>0$ such that
  \begin{equation}\label{eq:wave-drift}
    \frac{S_\e(\mu,\nu)-W_2^2(\mu,\nu)-L_\partial\e^{3/2}}{\e^2}
    =b_*-a_{\mathrm{osc}}\chi(\sqrt\e)+o(1)\qquad(\e\downarrow0).
  \end{equation}
  In particular, for every $A\in\R$, the quotient $(S_\e-W_2^2-A\e^{3/2})/\e^2$ has no finite limit as $\e\downarrow0$, and for $A=L_\partial$ its set of subsequential limits is the nondegenerate compact interval $[b_*-a_{\mathrm{osc}},b_*+a_{\mathrm{osc}}]$.
  \item Conversely, for \emph{every} triple $(\mu,\nu,T)$ satisfying the hypotheses of Theorem~\ref{th:surface}, the set of subsequential limits of $q(\e)=(S_\e-W_2^2-L_\partial\e^{3/2})/\e^2$ as $\e\downarrow0$ is a nonempty compact interval $[\liminf_{\e\downarrow0} q(\e),\limsup_{\e\downarrow0} q(\e)]$, and this entire cluster set coincides with the set of subsequential limits of $q(s_n)$ along the fixed mesh $s_n=(n+1)^{-1/4}$ ($n\ge0$).
\end{enumerate}
\end{theorem}

Finally, even under the original Lipschitz hypotheses of Theorem~\ref{th:surface}—where a constant $\e^2$ coefficient may or may not exist—we characterize both its existence and the full cluster interval using finite-round Sinkhorn kernel normalizations evaluated on finite cell partitions, without requiring knowledge of $W_2^2$, $T$, or $\Phi$. Let $K=\overline\Omega\cup\overline\Lambda$ and $d_K=\operatorname{diam}(K)$. For each $t>0$, set $N(t)=\lceil t^{-4}\rceil$ and choose any finite-valued measurable partition map $P_t:K\to K$ with $\sup_{x\in K}|P_t(x)-x|\le \rho_t:=t^3/(4N(t)+1)$. On the finite support $\operatorname{range}(P_t)=\{x_1,\dots,x_M\}$ with exact cell masses $p_i=\mu(P_t^{-1}\{x_i\})$ and $r_j=\nu(P_t^{-1}\{x_j\})$, initialize $v^{(0)}\equiv0$, run $N(t)$ alternating logarithmic row/column normalizations followed by one final row update, and form the debiased dual score $J(t)=F_t(p,r)-\frac12 F_t(p,p)-\frac12 F_t(r,r)$ (Section~\ref{sec:obstruction}).

\begin{theorem}[Finite-sum Cauchy criterion and oscillation recovery]\label{th:cauchy}
Under the hypotheses of Theorem~\ref{th:surface}, every admissible family of finite partitions $(P_t)_{t>0}$ satisfies the uniform approximation bound
\begin{equation}\label{eq:grid-error}
  |S_t(\mu,\nu)-J(t)|\le(16d_K^4+8d_K)t^3\qquad(t>0).
\end{equation}
On the fixed mesh $s_n=(n+1)^{-1/4}$, define the three-scale finite-sum sequence
\[
  Z_n=\frac{J(s_n)-9J(s_n/4)+8J(s_n/16)}{120(s_n/16)^2},
\]
together with $W_J(t)=(8J(t)-J(4t))/7$, $A_J(t)=(J(4t)-J(t))/(7t^{3/2})$, and $B_J(t)=(J(t)-W_J(t^3)-A_J(t^3)t^{3/2})/t^2$. Then:
\begin{enumerate}
  \item A constant second-order coefficient $B\in\R$ satisfying $S_\e-W_2^2=L_\partial\e^{3/2}+B\e^2+o(\e^2)$ exists if and only if $(Z_n)$ is a Cauchy sequence, in which case $B=\lim_{n\to\infty}Z_n$ (matching Theorem~\ref{th:nonaffine} on the smoother class).
  \item In general, $S_t-W_2^2=L_\partial t^{3/2}+B_J(t)t^2+O(t^3)$ as $t\downarrow0$ (with scale-dependent $B_J(t)$), and the cluster set of $q(\e)$ as $\e\downarrow0$ coincides identically with the set of subsequential limits of $(B_J(s_n))_{n\ge0}$.
\end{enumerate}
\end{theorem}
Notice that Theorem~\ref{th:cauchy} assumes exact cell masses in exact arithmetic and tests the Cauchy property of the entire infinite sequence $(Z_n)$; it does not provide a finite-step decision algorithm or finite-sample statistical bound.

\subsection{Relation to the literature}
To place our results in context, define the centered entropic cost for $\Ent(f)=\int f\log f$ by
\begin{equation}\label{eq:center}
  F_h(\mu,\nu)=\frac{E_{h^2}(\mu,\nu)-W_2^2}{h^2}
     +d\log(h\sqrt\pi)+\frac{\Ent(f)+\Ent(g)}2.
\end{equation}
The logarithmic and entropy shifts cancel identically in the Sinkhorn divergence \eqref{eq:debias}, so $S_{h^2}-W_2^2 = h^2\big(F_h(\mu,\nu)-\frac12 F_h(\mu,\mu)-\frac12 F_h(\nu,\nu)\big)$. Under finite entropies and global map and moment hypotheses, Cardoso-Perell\'o, Gonz\'alez-Sanz, and Nutz \cite[Theorem 2.2 and Remark 2.3(i)]{CGN} 
showed that $F_h(\mu,\nu)\to0$ (for our interval data, extending $T$ linearly beyond each endpoint with its endpoint slope supplies the required global gradient); see also Pal \cite[Theorem 1]{Pal} 
for an earlier cost limit. First-order $\Gamma$-expansions on the torus and for compactly supported Euclidean marginals—where hypothesis (H4$'$) allows density jumps across the support boundary—were established by Nenna, Pass, Pegon, and Tocquec \cite[Theorems A and 5.3]{NPP}. 
Our work resolves the next terms—of orders $h$, $h^2$, and $h^3$ in $F_h$ on intervals, and of orders $h$ and $h^2$ in higher dimensions (both the full Hessian-metric $h^2$ coefficient for smooth non-affine gradient maps and the Lipschitz obstruction, cluster-interval law, and finite-sum criteria).

In the smooth whole-space regime, Conforti and Tamanini \cite[Theorem 1.6]{CT} 
derived a short-time expansion of the rescaled Schr\"odinger cost governed by integrated Fisher information, and Chizat et al.\ \cite[Theorem 1 and \S4]{Chizat} 
obtained the corresponding $O(\e^2)$ Sinkhorn bias formula and Richardson extrapolation (in their convention $2\lambda=\e$, so $\lambda^2/4=\e^2/16$). For compactly supported densities with positive boundary traces, the whole-space Fisher hypotheses fail even for uniform laws, and retaining only interior Fisher information omits both the $\e^{3/2}$ boundary layer and the $\e^2$ boundary curvature and normal-derivative terms of Theorem~\ref{th:nonaffine}, whose bulk contribution is expressed directly via the Hessian metric $(G,\rho,A,\tau)$.

The loss of Gaussian mass near boundaries in self-potentials was noted by Mordant \cite[Proposition 6 and Remark 7]{Mordant} 
for the half-squared cost. In a recent public manuscript, Schubr \cite[Theorems 1.3--1.4 and Lemma 3.8]{Schubr} 
established uniform scaling bounds, uniqueness of the half-line profile, and the exact boundary value $m(0)=e^{1/2}$ (with standard normal normalization $m(s)=m_{\mathrm{st}}(\sqrt2\,s)$, since the physical variance here is $\e/2$). Passing from a pointwise boundary profile to quantitative cost asymptotics for unequal marginals requires the exponential decay estimates, logarithmic moment bounds, and marginal-preserving skew analysis developed below.

Other related directions study distinct regimes: Lavenant et al.\ \cite[Theorem 3.4]{LLM} 
compute the diagonal Hessian of $S_\e$ under infinitesimal marginal perturbations; Xu \cite[Assumption 1.1 and Theorem 3.1]{Xu} 
proves Sinkhorn metric convergence assuming $\sqrt f\in H^1(\R^d)$; and reflecting heat kernels preserve constants \cite[\S2]{Reflected} 
rather than forming the truncated-Gaussian boundary layer studied here. For bi-stochastic Gaussian kernel scalings, Marshall and Coifman \cite[Theorem 1]{MC} 
analyze generator limits on fixed finite spans of Neumann eigenfunctions, while Kohli et al.\ \cite[Corollary 3.4]{Kohli} 
propose an explicit boundary approximation that we compare with \eqref{eq:half} in Remark~\ref{rem:discrepancy}.

\subsection{Overview of the proof strategy}
The paper is organized around a sequence of variational reductions.
\begin{enumerate}
  \item \emph{Half-line layer and trial stability (Section~\ref{sec:profile}).} We first prove a general trial-value formula (Lemma~\ref{lem:trial}) showing that because the dual entropic functional is stationary at the true scaling $a$, an $L^2$ residual $R_b$ produces only a quadratic error $O(\norm{R_b}_2^2)$ when the kernel is positive semidefinite. For the half-line equation \eqref{eq:half}, a folded exponential weight avoids circular $L^2$ assumptions and yields exponential decay of $m-1$ and $m'$, while a weighted relative-entropy identity establishes $C>1/(4\sqrt\pi)$ and $C_1>1/32$.
  \item \emph{Self-cost and geometric-mean coordinates (Sections~\ref{sec:self}--\ref{sec:cross}).} On an interval, multiplying $\sqrt\rho$ by the two-sided boundary profile $M_h$ produces an $O(h^{3/2})$ residual, immediately giving the self-cost $F_h(\rho,\rho)$ to $O(h^3)$. For two unequal marginals, we introduce the canonical coordinate $Z$ with $Z'=\sqrt{X'Y'}$, in which the quadratic part of the cross-cost $D(z,w)$ matches the Euclidean self-cost $(z-w)^2$ and the remaining skew part $D_a$ starts at cubic order. Subtracting $\frac12(p(z)-p(w))$ projects the cubic term onto the third Hermite direction $H(r)=r^3/3-r/2$. Although $\mathbb E_h V=0$, the leading unconstrained variation $-V$ lowers the cost by $\frac12\mathbb E_h V^2$ at order $h^2$; we realize this variation to the required energy precision by constructing an explicit mixed-derivative stream function $B_h$ whose row and column integrals vanish identically.
  \item \emph{Higher dimensions and curvature (Section~\ref{sec:surface}).} Pulling $\nu$ back to $\Omega$ via $T$ yields a symmetric comparison accurate to $O(h^2)$ without requiring global positive semidefiniteness of the variable-coefficient kernel. Freezing the normal Gaussian marginal at each boundary point $p\in\partial\Omega$ fixes the local layer width $\sigma(p)=\sqrt{n(p)\cdot M(p)^{-1}n(p)}$, while the cofactor formula gives the tangential Jacobian $\det M\,|M^{-1}n|$ of $T$ on $\partial\Omega$ (whose determinant cancels against the transported density $g\circ T=f/\det M$). For affine maps on $C^3$ domains, expanding both the curved boundary graph and the tubular Jacobian yields the exact $\e^2$ curvature coefficient.
  \item \emph{Non-affine Hessian geometry and feasibility (Section~\ref{sec:nonaffine}).} To compute the full $\e^2$ coefficient without differentiating $M$ twice, we introduce a midpoint-frame change of variables $w=(z+t)/2$, $k=(t-z)/2$ that renders $D_s=|w|^2-|k|^2$ exact with Jacobian $\sqrt{\det(I-C_*^2)}$, isolating the bulk cubic-tensor terms $|A|_G^2/48-|\tau|_G^2/64$. Near $\partial\Omega$, a regularized defining-function depth $R=F/D_F$ tracks the moving edge of the row integral, and an explicit tangential vector field reduces the ray-coordinate integral to the $G$-mean curvature $H_G$ and normal derivative $d\rho(N)$ via ordinary Euclidean divergence. To close the upper bound without spectral assumptions on the unfrozen kernel, we pair a symmetric averaging-kernel row repair with localized mixed-derivative antisymmetric atoms on a finite ball cover.
  \item \emph{Lipschitz obstruction, cluster intervals, and finite sums (Section~\ref{sec:obstruction}).} On the unit ball, the explicit polynomial transport $T(x)=(\frac38+\frac58|x|^2)x$ combined with a radially oscillating Lipschitz density separates the three boundary scales $3t/2,t,9t/4$ and produces a nondegenerate cluster interval of amplitude $a_*>0$. Monotonicity of regularized costs forces the cluster set to be a compact interval on the fixed mesh $s_n=(n+1)^{-1/4}$ for every pair under Theorem~\ref{th:surface}. A self-contained Sinkhorn iteration analysis on compact metric spaces then yields the $O(t^3)$ finite-sum approximation $J(t)$, from which a contractive three-scale identity proves the Cauchy equivalence for $Z_n$ and oscillation recovery for $B_J$.
  \item \emph{Third-order localization and rough interiors (Sections~\ref{sec:sign}--\ref{sec:rough}).} At order $\e^{5/2}$ on intervals, both the self-cost dual gain and the constrained skew energy localize in boundary strips of width $h$ and reduce to two half-line Hilbert-space projections ($D_+$ and $D_-$), whose sign combination $\mathcal K<-10^{-3}$ is certified by rational arithmetic in Appendix~\ref{sec:cert}--\ref{sec:sign-cert}. Finally, for rough continuous densities, sandwiching the self-cost by $Q_h(\sqrt\rho)$ and comparing $\mu$ with a fixed dilation converts the Sinkhorn bias into an invertible discrete second difference along a geometric scale orbit.
\end{enumerate}

\paragraph{Formal verification.}
The main higher-dimensional theorems—Theorems~\ref{th:surface}--\ref{th:cauchy} (including the pointwise and integrated boundary cancellation when $L_\partial=0$)—together with the two-term interval expansion (Theorem~\ref{th:interval}) and the agreement of Theorem~\ref{th:nonaffine} with the one-dimensional and convex-domain affine coefficients, have been formally verified in Lean~4 under their corresponding formal hypotheses (293 local modules in standalone kernel replay, 292 nonempty modules checked individually by \texttt{leanchecker}, zero \texttt{sorry}, standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} only). By contrast, the nonconvex $C^3$ $O(h^5)$ remainder and planar turning-number corollary of Proposition~\ref{prop:curvature}, the third-order interval expansion (Theorem~\ref{th:fifth}, certified via the Python rational-arithmetic verifiers of Appendix~\ref{sec:cert}--\ref{sec:sign-cert}), the rough-regularity threshold (Theorem~\ref{th:rough}), and the exploratory numerical diagnostics (Section~\ref{sec:num}) are established in the text (with 11 standalone helper lemmas in \texttt{BoundaryChecks.lean}). The present manuscript provides a self-contained human-readable exposition of all proofs; the Lean~4 formalization, audit logs, and reproduction scripts accompany the v2.0.0 release at \url{https://github.com/ROMISUKI/SinkhornBoundary}.

\section{Gaussian scaling and its boundary moments}\label{sec:profile}

\subsection{Finite domains and a residual estimate}
Let $U$ be either a bounded $C^2$ domain in $\R^d$ or a bounded nondegenerate interval in $\R$, and let $\rho\in C(\overline U)$ be strictly positive. For a symmetric, continuous, strictly positive kernel $K$ on $\overline U^2$, denote the integral operator by $(Ka)(x)=\int_U K(x,y)a(y)\dd y$.

\begin{lemma}\label{lem:scaling}
There exists a unique continuous positive solution $a$ to the scaling equation $a\,Ka=\rho$ (pointwise multiplication). If $K$ satisfies the two-sided Gaussian bounds
\begin{equation}\label{eq:gaussian}
  c h^{-d}e^{-L|x-y|^2/h^2}\le K(x,y)\le
  L h^{-d}e^{-c|x-y|^2/h^2},
\end{equation}
then $a$ and $1/a$ are uniformly bounded for small $h$. The same uniform bounds hold on $[0,R]$ for $R\ge1$, $h=1$, $\rho=1$, and $K(x,y)=G(x-y)$, with constants independent of $R$.
\end{lemma}
\begin{proof}
Consider the map $b\mapsto (\rho/Kb)/\int_U(\rho/Kb)$ on the convex set of nonnegative continuous functions on $\overline U$ with integral $1$. For a fixed kernel $K$, its positive lower bound, upper bound, and uniform continuity make the image uniformly bounded and equicontinuous, so Schauder's fixed point theorem yields a fixed point, which upon positive rescaling solves $a\,Ka=\rho$. To see uniqueness, introduce logarithmic variables $l=\log a$ and consider the dual functional
\[
  \mathcal D(l)=2\int_U\rho\,l-\iint_{U^2}K(x,y)e^{l(x)+l(y)}\dd x\dd y
                    +\int_U\rho.
\]
This functional is strictly concave on $C(\overline U)$: any nonzero continuous direction $\eta$ maintains a strict sign on some nonempty open patch, so $\eta(x)+\eta(y)\ne0$ on a set of positive product measure, making the second variation strictly negative. Uniqueness follows from stationarity.

To obtain the uniform bounds under \eqref{eq:gaussian}, take any cube $Q$ of side $h$ meeting $U$. Integrating $a\,Ka=\rho$ over $Q\cap U$ gives $c'h^{-d}(\int_{Q\cap U}a)^2\le \int_{Q\cap U}\rho\le C'h^d$, whence $\int_{Q\cap U}a\le C''h^d$. Covering $U$ by a lattice of such cubes and summing the upper Gaussian bound yields $Ka\le C'$ everywhere on $U$, and hence $a=\rho/Ka\ge c'$. Conversely, the boundary charts of $U$ ensure a uniform lower volume bound $|U\cap B_h(x)|\ge c'h^d$ for all $x\in U$, which combined with the lower bound on $a$ and $K$ gives $Ka\ge c'$ and therefore $a\le C'$. The interval bound on $[0,R]$ follows identically since $|[0,R]\cap B_1(x)|\ge 1$ for $R\ge1$. Throughout the paper, generic constants may depend on the fixed problem data.
\end{proof}

When $\rho$ is a probability density and $K(x,y)=(h\sqrt\pi)^{-d}e^{-D(x,y)/h^2}$ for a symmetric cost $D$, the coupling $P(x,y)=a(x)K(x,y)a(y)$ belongs to $\Pi(\rho,\rho)$ and minimizes the entropic objective with cost $D$ and reference measure $\rho\otimes\rho$. Indeed, for any $Q\in\Pi(\rho,\rho)$, the one-variable terms $\log a(x)+\log a(y)$ cancel against the fixed marginals, leaving a difference of exactly $h^2\KL(Q\mid P)\ge0$. Evaluating the objective at $P$ and dividing by $h^2$ yields the exact value identity
\begin{equation}\label{eq:value}
  \frac{1}{h^2}\inf_{Q\in\Pi(\rho,\rho)}\Big\{\int D\dd Q+h^2\KL(Q\mid\rho\otimes\rho)\Big\}
  = 2\int\rho\log a-2\Ent(\rho)-d\log(h\sqrt\pi).
\end{equation}

The next lemma quantifies the value error incurred by substituting an approximate trial scaling $b$ into the dual functional $\mathcal D$. Because $\mathcal D$ is stationary at $\log a$, the error is quadratic in the residual whenever $K$ is positive semidefinite.

\begin{lemma}[Trial value stability]\label{lem:trial}
Suppose $0<c_0\le a,b\le c_1<\infty$ uniformly, $a\,Ka=\rho$, and let $R_b=Kb-\rho/b$. Then
\begin{equation}\label{eq:trial}
  2\int\rho\log a=2\int\rho\log b+\int\rho-\langle b,Kb\rangle
                    +O(\norm{R_b}_1).
\end{equation}
If, moreover, $K$ is positive semidefinite, then the remainder improves to $O(\norm{R_b}_2^2)$ and $\norm{a-b}_2\lesssim\norm{R_b}_2$.
\end{lemma}
\begin{proof}
Observe that $2\int\rho\log a=\mathcal D(\log a)$ while the right-hand side of \eqref{eq:trial} without the remainder is $\mathcal D(\log b)$. By concavity of $\mathcal D$, the nonnegative gain $\mathcal D(\log a)-\mathcal D(\log b)$ is bounded above by the first variation at $\log b$ evaluated along $\log(a/b)$, namely
\[
  0\le \mathcal D(\log a)-\mathcal D(\log b)
  \le -2\int_U b\,R_b\log(a/b).
\]
This immediately yields the $O(\norm{R_b}_1)$ bound since $a,b$ are uniformly bounded above and away from zero. Now set $d_0=b-a$, so that $R_b=Kd_0+\rho\,d_0/(ab)$. When $K$ is positive semidefinite, pairing this identity with $d_0$ gives $\langle d_0,\rho\,d_0/(ab)\rangle\le \langle d_0,R_b\rangle$, whence $\norm{d_0}_2\lesssim\norm{R_b}_2$ by Cauchy--Schwarz. Combining this with the uniform Lipschitz bound $|\log(a/b)|\lesssim |a-b|$ in the concavity estimate improves the gain bound to $O(\norm{R_b}_2^2)$. Finally, note that Gaussian convolution restricted to any domain $U$ is positive semidefinite, as extending by zero factors the Gaussian into the convolution of two identical even Gaussians.
\end{proof}

\subsection{The half-line profile}
\begin{proposition}\label{prop:m}
Equation~\eqref{eq:half} admits a unique bounded positive continuous solution $m$ on $[0,\infty)$. It is bounded away from zero, satisfies $m(0)=\sqrt e$, and obeys the exponential decay estimate
\begin{equation}\label{eq:decay}
  |m(s)-1|+|m'(s)|\lesssim e^{-cs}
\end{equation}
for some constant $c>0$. Moreover, both logarithmic moments in \eqref{eq:moments} are absolutely convergent and satisfy the strict lower bounds $C>1/(4\sqrt\pi)$ and $C_1>1/32$.
\end{proposition}
\begin{proof}
\emph{Existence.} Apply Lemma~\ref{lem:scaling} on $[0,R]$ for $R\ge1$ to obtain solutions $m_R$ uniformly bounded above and away from zero. Since $G'\in L^1(\R)$, the convolutions $Km_R$ have uniformly bounded derivatives, and hence so do $m_R=1/(Km_R)$. By Arzel\`a--Ascoli and a diagonal argument, a subsequence converges locally uniformly on $[0,\infty)$ to a bounded positive continuous function $m$. Passing to the limit in the integral equation using the Gaussian tail bound shows that $m$ solves \eqref{eq:half}. Any bounded positive solution automatically satisfies $m\ge (\sup m)^{-1}$ because $\int_0^\infty G(s-t)\dd t\le 1$.

\emph{Exponential decay and uniqueness.} Write $K$ for half-line convolution with $G$, put $w=m-1$, and let $q(s)=1-K1(s)=\int_s^\infty G(r)\dd r$ be the mass lost across the origin. Subtracting $1/m$ from $1$ in \eqref{eq:half} yields the exact linear-type relation
\begin{equation}\label{eq:linear}
  Kw+w/m=q.
\end{equation}
To deduce exponential decay without assuming a priori that $w\in L^2(\R_+)$, we introduce a folded exponential weight $\omega_N(s)=\exp(\alpha\min\{s,2N-s\})$ for $N>0$ and $\alpha>0$. Since $w$ is bounded and $\omega_N$ decays exponentially at infinity, we have $\omega_N w\in L^2(\R_+)$, while $\log\omega_N$ is globally $\alpha$-Lipschitz. Consequently, the commutator $|\omega_N Kw - K(\omega_N w)|$ is pointwise bounded by the convolution of $|\omega_N w|$ with the kernel $G(r)(e^{\alpha|r|}-1)$. Choose $\alpha>0$ small enough that $\norm{G(r)(e^{\alpha|r|}-1)}_{L^1(\R)}<(2\sup m)^{-1}$. Multiplying \eqref{eq:linear} by $\omega_N$, pairing with $\omega_N w$, and using the positive semidefiniteness of $K$ together with Young's inequality gives
\[
  (2\sup m)^{-1}\norm{\omega_N w}_2
  \le \norm{\omega_N q}_2
  \le \norm{e^{\alpha s}q}_2.
\]
Sending $N\to\infty$ via Fatou's lemma yields $e^{\alpha s}w\in L^2(\R_+)$. Applying Cauchy--Schwarz against $G$ and $G'$ with exponential weights then bounds $|Kw(s)|+|(Kw)'(s)|=O(e^{-\alpha s})$. Since $1/m=1-q+Kw$, this proves \eqref{eq:decay}. For uniqueness, if $m_1,m_2$ are two bounded positive solutions, their difference $d_0=m_1-m_2$ now belongs to $L^2(\R_+)$ and satisfies $Kd_0+d_0/(m_1m_2)=0$; pairing with $d_0$ and using $K\ge0$ forces $d_0\equiv0$.

\emph{Endpoint value and moment lower bounds.} For completeness we include the virial argument of \cite[Lemma 3.8]{Schubr} 
in our normalization. Set $\ell=\log m$ and $P(s,t)=m(s)G(s-t)m(t)$. Differentiating \eqref{eq:half} gives
\begin{equation}\label{eq:virial}
  -\ell'(s)=2\int_0^\infty (t-s)P(s,t)\dd t.
\end{equation}
Integrating \eqref{eq:virial} over $s\in[0,R]$, the contribution of $[0,R]^2$ vanishes by antisymmetry of $(t-s)P(s,t)$, leaving
\[
  \ell(0)-\ell(R)=2\int_0^R\int_R^\infty (t-s)P(s,t)\dd t\dd s.
\]
Substituting $s=R-u$ and $t=R+v$ and passing to the limit $R\to\infty$ (justified by domination by a constant times $(u+v)G(u+v)$ on $(0,\infty)^2$) gives $\ell(0)=2\int_0^\infty\int_0^\infty (u+v)G(u+v)\dd u\dd v=2\int_0^\infty r^2G(r)\dd r=1/2$, so $m(0)=\sqrt e$.

Finally, to prove that $C$ and $C_1$ are strictly positive despite the sign change of $\log m$, consider the pointwise nonnegative relative-entropy density
\[
  \mathcal H(s,t)=P(s,t)\log\frac{P(s,t)}{G(s-t)}-P(s,t)+G(s-t)\ge0,
\]
which is strictly positive on a set of positive measure near the origin. By \eqref{eq:decay}, both $\mathcal H$ and $(s+t)\mathcal H$ are integrable on $\R_+^2$, and each individual term in the expansions below is absolutely integrable. Since $P$ has unit marginals, $\iint (P-G)\dd s\dd t=\int_0^\infty q(s)\dd s$, and $\log(P/G)=\ell(s)+\ell(t)$, we obtain
\begin{align*}
  \iint_{\R_+^2}\mathcal H
  &=2C-\int_0^\infty q(s)\dd s=2C-\frac1{2\sqrt\pi},\\
  \iint_{\R_+^2}\frac{s+t}{2}\mathcal H
  &=2C_1-\tfrac12\int_0^\infty\ell(s)\ell'(s)\dd s-\int_0^\infty s q(s)\dd s
    =2C_1+\tfrac1{16}-\tfrac18.
\end{align*}
In the second identity we used \eqref{eq:virial} to rewrite $\int\ell(s)\int(t-s)P(s,t)\dd t\dd s=-\frac12\int\ell\ell'=\frac14\ell(0)^2=\frac1{16}$, together with $\int_0^\infty sq(s)\dd s=\frac12\int_0^\infty r^2G(r)\dd r=\frac18$. Positivity of both left-hand sides yields $C>1/(4\sqrt\pi)$ and $C_1>1/32$.
\end{proof}

\begin{remark}\label{rem:discrepancy}
The profile $m$ necessarily takes values strictly below $1$. Otherwise $m-1\ge0$ everywhere, and continuity at $0$ would make $m-1$ strictly positive on some nondegenerate interval $[a,b]\subset(0,\infty)$. Then $K(m-1)(s)\ge c_0G(s-a)$ for all $s>b$, whereas $q(s)\le G(s)/(2s)$; thus $K(m-1)(s)/q(s)\to\infty$ as $s\to\infty$, contradicting \eqref{eq:linear}. Figure~\ref{fig:profile} illustrates this undershoot.

This exact half-line limit also clarifies a discrepancy in the literature. For the uniform law on $[0,1]$, the continuous scaling $\rho_h$ in \cite[Eq.~(3)]{Kohli} 
coincides with Lemma~\ref{lem:scaling} for $K(x,y)=h^{-1}G((x-y)/h)$. The unit interval has a smooth boundary and normal collar, unit sampling density, and smooth $\rho_h$ for each fixed $h>0$, meeting the stated hypotheses (A1) and (A2') of \cite{Kohli}. Rescaling via $x=hs$, compactness and Proposition~\ref{prop:m} yield $\rho_h(hs)\to m(s)$ locally uniformly, so in particular $\rho_h(0)^2\to m(0)^2=e$. On the other hand, at $d=1$ and boundary distance $0$, the three moments in \cite[Eqs.~(7)--(9)]{Kohli} 
evaluate to $\sqrt\pi/2$, $-1/2$, and $\sqrt\pi/4$. Combining \cite[Corollary 3.4, p.~6 of the v3 PDF]{Kohli} 
with the definition of $\zeta_h$ in Eq.~(11) there would predict $\rho_h(0)^2=2\sqrt{\pi/(\pi-2)}+O(h)$. Because $e<3<2\sqrt{\pi/(\pi-2)}$, that $O(h)$ error bound cannot hold at this endpoint. The underlying obstruction is that smoothness at each fixed $h$ does not imply uniform derivative bounds: differentiating the rescaled equation gives $h\rho_h'(0)\to m'(0)<0$ by \eqref{eq:virial}. We emphasize that this observation applies solely to the continuous scaling formula in v3 of \cite{Kohli} and does not assess finite-sample performance.
\end{remark}

\begin{figure}[tbp]
\centering\includegraphics[width=.96\linewidth]{figures/profile.pdf}
\caption{The logarithmic boundary profile $\log m(s)$ and an enlargement of its first undershoot below zero (right panel). The signed area $C=\int_0^\infty\log m(s)\dd s$, rather than the endpoint height $\log m(0)=1/2$, governs the leading Sinkhorn bias. Numerical construction: Section~\ref{sec:num}.}
\label{fig:profile}
\end{figure}

\section{The self-cost on an interval}\label{sec:self}

On a fixed compact interval $[0,L]$, write $K_h(z,w)=h^{-1}G((z-w)/h)$. Given a strictly positive $C^2$ probability density $\rho$ on $[0,L]$, set $q=\sqrt\rho$ and let $a$ be the exact scaling solving $a\,K_ha=\rho$. To approximate $a$, we dress $q$ with the product of two half-line boundary profiles:
\[
  M_h(z)=m(z/h)m((L-z)/h),\qquad b=qM_h,\qquad
  J_h(z,w)=M_h(z)K_h(z,w)M_h(w).
\]
In formulas for the centered cost $F_h$, we identify a density with its measure.

\begin{proposition}\label{prop:self}
With $z_*$ running over the two endpoints $\{0,L\}$, the self-cost satisfies
\begin{align}
  F_h(\rho,\rho)&=2Ch\sum_{z_*}\rho(z_*)+
   h^2\left(2C_1\sum_{z_*}\di\rho(z_*)+\frac{\FI_{\mathrm{int}}(\rho)}{16}\right)
   +O(h^3),\label{eq:self}\\
  \norm{a-b}_2&=O(h^{3/2}),\qquad \norm{a-q}_1=O(h).
  \label{eq:a}
\end{align}
If $\rho$ is constant, the remainder in \eqref{eq:self} improves to $O(e^{-c/h})$.
\end{proposition}
\begin{proof}
Because $m(s)-1$ decays exponentially, the two-sided profile $M_h$ renders the kernel $J_h$ nearly Markovian:
\begin{equation}\label{eq:row}
  \sup_{z\in[0,L]}\left|\int_0^L J_h(z,w)\dd w-1\right|\lesssim e^{-c/h}.
\end{equation}
Indeed, for $z\le L/2$ we compare with the left half-line equation \eqref{eq:half}: on $w\le 3L/4$ we have $m((L-w)/h)=1+O(e^{-c/h})$, while for $w>3L/4$ the Gaussian kernel itself is $O(e^{-c'/h^2})$; symmetry handles $z\ge L/2$. Similarly, setting $\delta(z)=\min(z,L-z)$, splitting the integral at $h|r|=\delta(z)/2$, and applying \eqref{eq:decay} shows that for every integer $k\ge0$,
\begin{equation}\label{eq:moment-bound}
  \int_{\R}|r|^k G(r)
  \big|\mathbf1_{[0,L]}(z-hr) M_h(z)M_h(z-hr)-1\big|\dd r
  \lesssim_k e^{-c\delta(z)/h},
\end{equation}
where the product is understood as zero outside $[0,L]$.

Expanding $q(w)=q(z)+q'(z)(w-z)+O((w-z)^2)$ inside $\int_0^L J_h(z,w)q(w)\dd w$ and using $\int_\R rG(r)\dd r=0$ together with \eqref{eq:row}--\eqref{eq:moment-bound}, we find that the residual of the trial $b=qM_h$ satisfies
\[
  |bK_hb-\rho|(z)=\left|q(z)\int_0^L J_h(z,w)q(w)\dd w-q(z)^2\right|
  \lesssim h^2+h e^{-c\delta(z)/h}.
\]
The $O(h^2)$ bulk term has squared $L^2$ norm $O(h^4)$, while the $O(h)$ boundary strip of width $h$ has squared $L^2$ norm $O(h^3)$. Thus $\norm{R_b}_2^2=O(h^3)$. By Lemma~\ref{lem:trial} (since $K_h$ is positive semidefinite) and $\norm{M_h-1}_1=O(h)$, this proves \eqref{eq:a} and shows that the dual gain over $b$ is $O(h^3)$.

It remains to evaluate the trial value itself, keeping careful track of the integrated mass defect $1-\langle b,K_h b\rangle$. By symmetry of $J_h$ and \eqref{eq:row},
\begin{align*}
  1-\langle b,K_h b\rangle
  &=\tfrac12\iint_{[0,L]^2} J_h(z,w)\big(q(z)-q(w)\big)^2\dd z\dd w+O(e^{-c/h})\\
  &=\frac{h^2}{4}\int_0^L q'(z)^2\dd z+O(h^3),
\end{align*}
where Taylor expansion of $q$ incurs an $O(h^3)$ integrated error and \eqref{eq:moment-bound} replaces the local second moment of $J_h$ by $\int_\R r^2G(r)\dd r=1/2$ at an integrated cost of $O(h)$. Combining \eqref{eq:center}, \eqref{eq:value}, and Lemma~\ref{lem:trial} therefore gives
\[
  F_h(\rho,\rho)=2\int_0^L \rho\log M_h\dd z+1-\langle b,K_h b\rangle+O(h^3).
\]
Expanding $\rho$ to first order at each endpoint inside $2\int_0^L\rho\log M_h$ (justified because $\int_0^\infty s^2|\log m(s)|\dd s<\infty$) and noting that $4\int_0^L q'^2=\FI_{\mathrm{int}}(\rho)$ yields \eqref{eq:self}. When $\rho$ is constant, all Taylor errors disappear and \eqref{eq:row} leaves an $O(e^{-c/h})$ remainder.
\end{proof}

\paragraph{Exact reduction for uniform laws and translations.}
For uniform laws on intervals of lengths $l_1,l_2>0$, writing the cross-cost in quantile coordinates gives $(X(s)-Y(t))^2=l_1l_2(s-t)^2$ up to a sum of one-variable functions whose integral equals $W_2^2$ (as verified on the diagonal $s=t$). Because relative entropy is invariant under monotone coordinate bijections, $E_{h^2}(\mu,\nu)-W_2^2$ is \emph{identical} to the self-cost of the uniform law on an interval of length $\sqrt{l_1l_2}$, whose entropy equals $\frac12(\Ent(f)+\Ent(g))$. Applying Proposition~\ref{prop:self} three times yields
\begin{equation}\label{eq:uniform}
  S_{h^2}-W_2^2=-2C h^3\big(l_1^{-1/2}-l_2^{-1/2}\big)^2+O(h^2e^{-c/h}),
\end{equation}
which produces the introductory example for $(l_1,l_2)=(1,4)$. More generally, translating either marginal alters $E_\e$ and $W_2^2$ by the exact same additive constant, so the Sinkhorn bias of any translate pair is identically zero for every $\e>0$.

\section{Unequal marginals: the cost of the skew term}\label{sec:cross}

\subsection{The geometric-mean coordinate}
For general $C^2$ interval densities, the key difficulty is that the cross-cost $(x-y)^2$ is neither symmetric nor matched to a fixed Euclidean self-cost. To compare $E_{h^2}(\mu,\nu)$ directly against a self-cost, we introduce a common coordinate $z=Z(s)$ defined by
\[
  Z(0)=0,\qquad Z'(s)=\sqrt{X'(s)Y'(s)},\qquad L=Z(1).
\]
Pulling both marginals back to $[0,L]$ produces the same common density $\rho(z)\dd z=Z_\#\dd s$, with $x=X\circ Z^{-1}$ and $y=Y\circ Z^{-1}$ satisfying
\begin{equation}\label{eq:coords}
  x'(z)=e^{p(z)},\qquad y'(z)=e^{-p(z)},\qquad
  p\circ Z=\tfrac12\log(v/u),\qquad
  \rho\circ Z=\sqrt{uv}=:w_0.
\end{equation}
Both $p$ and $\rho$ belong to $C^2([0,L])$, and the entropy of $\rho$ is the exact average $\Ent(\rho)=\frac12(\Ent(f)+\Ent(g))$.

Why is $Z$ the unique canonical coordinate? Up to a separable sum of one-variable functions, the cross-cost $(x(z)-y(w))^2$ equals the oriented triangle integral
\begin{equation}\label{eq:D}
  D(z,w)=2\int_w^z x'(a)\big(y(a)-y(w)\big)\dd a
        =2\int_w^z\int_w^a e^{p(a)-p(b)}\dd b\dd a.
\end{equation}
Indeed, differentiating $(x(z)-y(w))^2-D(z,w)$ with respect to $z$ removes all dependence on $w$. Moreover, $D(z,z)=0$ and $D(z,w)\ge c(z-w)^2$, so the diagonal $z=w$ minimizes $D$ and the omitted separable terms integrate to $W_2^2$. Decomposing $D=D_s+D_a$ into its symmetric part $D_s=(D+D^\top)/2=(x(z)-x(w))(y(z)-y(w))$ and skew-symmetric part $D_a=(D-D^\top)/2$, we replace $e^{p(a)-p(b)}$ in \eqref{eq:D} by $\cosh(p(a)-p(b))$ and $\sinh(p(a)-p(b))$, respectively. Writing $d_0=z-w$ and parametrizing $a=w+\alpha d_0$, $b=w+\beta d_0$ over $0\le\beta\le\alpha\le1$ (where $\iint(\alpha-\beta)=1/6$ and $\iint(\alpha-\beta)^2=1/12$), we obtain the local jets
\begin{align}
  D_s&=d_0^2+\tfrac1{12}p'(z)^2 d_0^4+O(|d_0|^5),\notag\\
  D_a&=\tfrac13p'(z)d_0^3+O(|d_0|^4).\label{eq:jet}
\end{align}
Thus, in the coordinate $Z$, the quadratic term of $D$ matches the Euclidean self-cost $d_0^2$ exactly, while the asymmetry first appears as an odd cubic term of order $d_0^3$.

Let $P_h(z,w)=a(z)a(w)K_h(z,w)$ be the exact optimal self-plan of $\rho$, and write $\mathbb E_h$ for expectation with respect to $P_h$. By the relative-entropy identity preceding \eqref{eq:value} and the fact that $\Ent(\rho)=\frac12(\Ent(f)+\Ent(g))$, we have the exact variational representation
\begin{equation}\label{eq:relative}
  F_h(\mu,\nu)-F_h(\rho,\rho)
  =\inf_{Q\in\Pi(\rho,\rho)}
      \left\{\KL(Q\mid P_h)+\int (U+V)\dd Q\right\},
\end{equation}
where we split the perturbation into a symmetric part $U$ and an adjusted skew part $V$:
\[
  U=\frac{D_s-d_0^2}{h^2},\qquad
  V=\frac{D_a}{h^2}-\frac{p(z)-p(w)}2.
\]
Subtracting the separable difference $\frac12(p(z)-p(w))$ leaves the integral over every coupling $Q\in\Pi(\rho,\rho)$ unchanged. Its purpose is conceptual and crucial: in the scaled displacement $r=(z-w)/h$, it removes the linear Gaussian component of $r^3/3$, projecting the leading skew perturbation orthogonally onto the third Hermite polynomial $H(r)=r^3/3-r/2$:
\begin{equation}\label{eq:UV}
  U=h^2 p'(z)^2 \frac{r^4}{12}+O(h^3|r|^5),\qquad
  V=h p'(z) H(r)+O(h^2(r^2+r^4)).
\end{equation}
Because the even moments of $G$ are $\int r^2G=1/2$, $\int r^4G=3/4$, and $\int r^6G=15/8$, the polynomial $H$ satisfies $\int r H(r)G(r)\dd r=0$ and $\int H(r)^2G(r)\dd r=1/12$.

\subsection{Matching lower and upper bounds via a stream function}
Testing $Q=P_h$ in \eqref{eq:relative} drops $V$ by antisymmetry and yields $\mathbb E_h U \approx \frac{h^2}{16}\int\rho p'^2$, which is strictly too large whenever $p'\not\equiv0$. The leading unconstrained variation $-V$ lowers the objective by $\frac12\mathbb E_h V^2\approx \frac{h^2}{24}\int\rho p'^2$, reducing the net coefficient from $\frac1{16}$ to $\frac1{48}$. Realizing this variation to the required energy precision requires an admissible perturbation close to $-V$ that preserves \emph{both} marginals identically.

\begin{proposition}\label{prop:skew}
Under the hypotheses of Theorem~\ref{th:interval},
\begin{equation}\label{eq:skew}
  F_h(\mu,\nu)-F_h(\rho,\rho)
       =\frac{h^2}{48}\int_0^L \rho(z)p'(z)^2\dd z+O(h^3).
\end{equation}
\end{proposition}
\begin{proof}
We first record a standard localization lemma for expectations under $P_h$: for any bounded measurable function $F$ on $[0,L]$ and any polynomial $R$,
\begin{equation}\label{eq:replace}
  \mathbb E_h[F(z)R(r)]
  =\int_0^L F\rho\dd z\int_{\R}RG\dd r+O_R(h\norm F_\infty).
\end{equation}
Indeed, replacing both factors $a(z),a(w)$ by $q=\sqrt\rho$ costs $O(h)$ in $L^1$ by \eqref{eq:a} and Gaussian moments; replacing $q(w)$ by $q(z)$ costs $O(h)$ by Lipschitz continuity; and extending the $r$-integral to $\R$ omits boundary strips of width $h|r|$, costing at most $O(h\int|rR(r)|G(r)\dd r)$.

\emph{Lower bound.} Applying the elementary scalar inequality $t\log t-t+1+tW\ge 1-e^{-W}$ ($t\ge0$) pointwise to $t=\mathrm dQ/\mathrm dP_h$ and $W=U+V$ gives the unconstrained lower bound $\mathbb E_h[1-e^{-W}]$ for \eqref{eq:relative}. Expanding $1-e^{-W}=W-\frac12 W^2+O(|W|^3(1+e^{-W}))$ and noting that $\mathbb E_h V=0$ by skew symmetry, we obtain
\begin{equation}\label{eq:taylor}
  \mathbb E_h[1-e^{-W}]=\mathbb E_h[U-\tfrac12 V^2]+O(h^3).
\end{equation}
To control the remainder, observe that $U=O(h^2r^4)$ and $|V|\lesssim h(|r|+|r|^3)$, while in $(z,r)$ coordinates both $P_h$ and the tilted density $e^{-W}P_h$ are bounded by $C'e^{-cr^2}$ (in the tilted measure the full cost $D\ge c(z-w)^2$ is restored, up to the bounded factor $e^{(p(z)-p(w))/2}$). Substituting \eqref{eq:UV} and \eqref{eq:replace} into \eqref{eq:taylor} gives the coefficient
\[
  \tfrac1{12}\cdot\tfrac34-\tfrac12\cdot\tfrac1{12}
        =\tfrac1{48}
\]
multiplying $h^2\int_0^L\rho(z)p'(z)^2\dd z$.

\emph{Construction of an admissible variation.} To construct a coupling $(1+\xi)P_h\in\Pi(\rho,\rho)$ with $\xi\approx -V$, we observe that $H(r)G(r)=\psi''(r)$ for the exact odd primitive $\psi(r)=rG(r)/12$. Because taking a mixed partial derivative $\partial_z\partial_w$ of a compactly supported potential automatically annihilates both row and column integrals, we define a smoothed stream function as follows. Let $k(z)=\rho(z)p'(z)\in C^1([0,L])$, choose a smooth even cutoff $\chi:\R\to[0,1]$ equal to $1$ on $[-1,1]$ and $0$ outside $[-2,2]$, and set $\psi_h(r)=\psi(r)\chi(h^{1/8}r)$. Let $\eta_h:[0,L]\to[0,1]$ be a smooth cutoff vanishing within distance $h$ of $\{0,L\}$, equal to $1$ at distance at least $2h$, with $|\eta_h'|\lesssim h^{-1}$. Define
\begin{align}
  A_h(z,w)&=\eta_h(z)\eta_h(w)\frac{k(z)+k(w)}2,\notag\\
  B_h(z,w)&=\partial_z\partial_w\big[h^2 A_h(z,w)\psi_h((z-w)/h)\big],
  \qquad \xi=B_h/P_h.\label{eq:stream}
\end{align}
By construction, $B_h$ is antisymmetric and its row and column integrals vanish identically by the fundamental theorem of calculus; using the additive average $(k(z)+k(w))/2$ ensures that $\partial_z\partial_w A_h$ requires only $k\in C^1$. Expanding the mixed derivative gives
\begin{equation}\label{eq:mix}
  B_h=-A_h\psi_h''+
  h(\partial_w A_h-\partial_z A_h)\psi_h'+h^2(\partial_z\partial_w A_h)\psi_h.
\end{equation}
On the support of $\psi_h$, the ratios $\psi_h^{(j)}/G$ ($j=0,1,2$) are bounded by $O(1+|r|^3)$. Using the uniform bounds on $a$ and the cutoffs, we deduce that
\[
  |\xi|\lesssim h(1+|r|^3)\mathbf1_{\{|r|\le 2h^{-1/8}\}}=o(1)
  \qquad\text{uniformly},
\]
so $(1+\xi)P_h$ is a valid probability coupling in $\Pi(\rho,\rho)$ for all sufficiently small $h$.

We next show that $\xi$ matches $-V$ to the required precision:
\begin{equation}\label{eq:match}
  \mathbb E_h[(\xi+V)^2]=O(h^3).
\end{equation}
Indeed, the boundary strips where $\min(\delta(z),\delta(w))\le 2h$ contribute $O(h^3)$ by integrating $O(h^2(1+|r|^6))$ against the Gaussian majorant over strips of width $2h$, while the tail region $|r|\ge h^{-1/8}$ contributes less than any power of $h$. On the remaining interior region, both cutoffs equal $1$ and \eqref{eq:mix} reduces to
\[
  \xi=-h\frac{k(z)+k(w)}{2a(z)a(w)} H(r)+O(h^2(1+|r|^3)).
\]
The prefactor differs from $p'(z)=k(z)/q(z)^2$ by at most $C'(|z-w|+|a(z)-q(z)|+|a(w)-q(w)|)$. By \eqref{eq:a}, uniform boundedness, and Gaussian moments, the squared errors involving $a-q$ (even weighted by $1+|r|^6$) integrate to $O(h)$, which combined with \eqref{eq:UV} proves \eqref{eq:match}.

\emph{Upper bound.} Testing $Q=(1+\xi)P_h$ in \eqref{eq:relative}, expanding $(1+\xi)\log(1+\xi)=\xi+\frac12\xi^2+O(|\xi|^3)$, and noting that $\mathbb E_h\xi=0$ (by antisymmetry) and $\mathbb E_h|\xi|^3=O(h^3)$, we obtain
\[
  \mathbb E_h[U+\xi V+\tfrac12\xi^2]+O(h^3)
   =\mathbb E_h[U-\tfrac12 V^2]+\tfrac12\mathbb E_h[(\xi+V)^2]+O(h^3).
\]
By \eqref{eq:match}, this upper bound matches the lower bound \eqref{eq:taylor} up to $O(h^3)$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:interval}]
Apply Proposition~\ref{prop:self} to each of $f$, $g$, and $\rho$, and combine with Proposition~\ref{prop:skew} in $S_{h^2}-W_2^2=h^2(F_h(\mu,\nu)-\frac12 F_h(\mu,\mu)-\frac12 F_h(\nu,\nu))$. At each endpoint $e\in\{0,1\}$, the leading coefficient involves $2w_0-u-v=-(\sqrt u-\sqrt v)^2$, yielding $-CA\e^{3/2}$. For the endpoint-derivative term, changing from physical to quantile coordinates gives $\di\rho=w_0\di w_0$ (and similarly for $f,g$), so the $C_1$ term combines into
\[
  2w_0\di w_0-u\di u-v\di v=-(u-v)\di(u-v).
\]
Finally, multiplying the bulk integrand of $F_h(\mu,\nu)$ by $16$ and writing it in quantile coordinates gives
\[
  w_0'^2+\frac{w_0^2}3\left(\frac{v'/v-u'/u}2\right)^2
  =\frac v{3u}u'^2+\frac u{3v}v'^2+\frac{u'v'}3.
\]
Subtracting $\frac12 u'^2+\frac12 v'^2$ from the two self-costs produces \eqref{eq:main}--\eqref{eq:B}.
\end{proof}

\section{Higher dimensions: the surface law and affine curvature}\label{sec:surface}

We now prove Theorem~\ref{th:surface} directly in the source coordinates on $\Omega$, and then establish the complete second-order curvature expansion for affine transport (Proposition~\ref{prop:curvature}). Throughout this section, volume integrals are taken over $\Omega$ unless otherwise indicated.

\subsection{Pullback and symmetrization}
Pulling the target measure $\nu$ back to $\Omega$ along $T=\nabla\Phi$ gives two identical marginals $f$ on $\Omega$, while the squared distance $|x-T(y)|^2$ differs by a separable function from the Bregman-type transport gap
\[
  D(x,y)=2\big\{\Phi(x)-\Phi(y)-T(y)\cdot(x-y)\big\}.
\]
Since $\Omega$ is convex and $\lambda I_d\le DT\le L I_d$, integrating along the chord joining $y$ to $x$ shows that $D(x,x)=0$ and $\lambda|x-y|^2\le D(x,y)\le L|x-y|^2$. Thus the diagonal minimizes the unregularized cost, and the omitted separable terms integrate to $W_2^2(\mu,\nu)$.

Decompose $D=D_s+D_a$ into its symmetric and skew-symmetric parts, where
\[
  D_s(x,y)=(x-y)\cdot\big(T(x)-T(y)\big),\qquad D_a=D-D_s,
\]
and define the symmetric kernel $K(x,y)=(h\sqrt\pi)^{-d}e^{-D_s(x,y)/h^2}$. Because $DT$ is Lipschitz on $\overline\Omega$, Taylor expansion along the chord gives $|D_a(x,y)|\lesssim |x-y|^3$. Let $a$ solve $a\,Ka=f$ (Lemma~\ref{lem:scaling}), and set $P(x,y)=a(x)K(x,y)a(y)$. As in \eqref{eq:relative}, the difference between the entropic minima for $D$ and $D_s$, divided by $h^2$, is bounded above by $0$ (testing $P$) and below by $\int(1-e^{-D_a/h^2})\dd P$ (by the scalar entropy inequality). Since $D_a$ is skew-symmetric, the linear term integrates to zero, and the remainder is bounded in absolute value by
\[
  C'\iint_{\Omega^2}\frac{|x-y|^6}{h^4}\big(1+e^{-D_a/h^2}\big)\dd P=O(h^2),
\]
using the uniform Gaussian upper bounds for both $D_s$ and $D$. Notably, this $O(h^2)$ symmetrization does not require global positive semidefiniteness of the variable-coefficient kernel $K$.

Write $M(x)=DT(x)$ on $\overline\Omega$ and $q(x)=\sqrt{f(x)}\,(\det M(x))^{1/4}$. Because $g(T(x))\det M(x)=f(x)$, we have $\Ent(g)=\Ent(f)-\int f\log\det M$. Combining \eqref{eq:value} and \eqref{eq:center} therefore gives
\begin{equation}\label{eq:highF}
  F_h(\mu,\nu)=2\int_\Omega f\log(a/q)\dd x+O(h^2).
\end{equation}

\subsection{Freezing the normal boundary scale}
Near a boundary point $p\in\partial\Omega$, the symmetric cost $D_s(x,y)$ behaves locally like $(x-y)\cdot M(p)(x-y)$. Under the Gaussian density $G_p(r)=\pi^{-d/2}(\det M(p))^{1/2}e^{-r\cdot M(p)r}$, the one-dimensional marginal in the outward normal direction $n(p)$ is a Gaussian of scale
\[
  \sigma(p)=\sqrt{n(p)\cdot M(p)^{-1}n(p)},\qquad p\in\partial\Omega,
\]
which is uniformly bounded above and away from zero by ellipticity. Let $\delta(x)=\operatorname{dist}(x,\partial\Omega)$ and let $\pi(x)$ denote the nearest point on $\partial\Omega$ in a fixed tubular neighborhood. Choose $\tau>0$ small enough that the signed distance is $C^2$ in the $4\tau$-tube, pick a continuous cutoff $\chi:[0,\infty)\to[0,1]$ equal to $1$ on $[0,2\tau]$ and $0$ beyond $3\tau$, and define the trial scaling
\[
  M_h(x)=1+\chi(\delta(x))
  \left[m\!\left(\frac{\delta(x)}{h\sigma(\pi(x))}\right)-1\right],
  \qquad b_h=qM_h,
\]
with $M_h=1$ outside the $3\tau$-tube.

\begin{lemma}\label{lem:freeze}
Under the hypotheses of Theorem~\ref{th:surface}, the trial scaling $b_h=qM_h$ satisfies
\[
  \|b_h K b_h-f\|_\infty=O(h),\qquad
  \left|\int_\Omega(b_h K b_h-f)\dd x\right|=O(h^2).
\]
\end{lemma}
\begin{proof}
Set $r=(y-x)/h$, $s=\delta(x)/h$, and $G_x(r)=\pi^{-d/2}(\det M(x))^{1/2}e^{-r\cdot M(x)r}$. Consider first the frozen-coefficient row integral
\[
  I(x)=M_h(x)\int_{x+hr\in\Omega} G_x(r) M_h(x+hr)\dd r.
\]
We claim that $I(x)=1+O(he^{-cs})$. For $\delta(x)\ge\tau$, splitting the integral at $|r|=s/2$ yields $I(x)=1+O(e^{-c'/h})$. When $\delta(x)<\tau$, put $p=\pi(x)$ so that $x=p-hs\,n(p)$. Replacing $G_x$ by $G_p$ costs $O(he^{-cs})$: their difference integrates to zero on $\R^d$ and is pointwise bounded by $C'hs(1+|r|^2)e^{-c'|r|^2}$, so subtracting $1$ from $\mathbf1_\Omega(x+hr)M_h(x)M_h(x+hr)$ and splitting at $|r|=s/2$ yields the exponential decay via \eqref{eq:decay}. On the tangent half-space $\{r:n(p)\cdot r\le s\}$, substituting $M(p)^{1/2}r$ shows that $n(p)\cdot r$ under $G_p$ has density $G(\cdot/\sigma(p))/\sigma(p)$, and hence the half-line equation \eqref{eq:half} gives the exact identity
\begin{equation}\label{eq:flat}
  m(s/\sigma(p))\int_{n(p)\cdot r\le s}
  G_p(r)\,m\!\left(\frac{s-n(p)\cdot r}{\sigma(p)}\right)\dd r=1.
\end{equation}

To compare $I(x)$ with \eqref{eq:flat}, restrict to $h|r|\le\tau$ at a cost of $O(e^{-c/h^2})$, choosing $\tau$ small enough that local $C^2$ boundary charts cover balls of radius $2\tau$. In orthonormal coordinates $r=(r',r_n)$ with last axis $n(p)$, the indicator functions of $\Omega$ and the tangent half-space can disagree only in the curved strip $|r_n-s|\le C'h|r'|^2$; since the ball $B_{\delta(x)}(x)$ lies inside both regions, every point of disagreement satisfies $|r|\ge s$, so its Gaussian mass is at most
\[
  C'h e^{-cs^2}\int_{\R^{d-1}}|r'|^2 e^{-c|r'|^2}\dd r'=O(he^{-cs^2}).
\]
On the common interior, the $C^2$ expansion of the signed distance at $x$ (where $\nabla\delta=-n(p)$) and the Lipschitz continuity of $\sigma\circ\pi$ give
\[
  \left|\frac{\delta(x+hr)}{h\sigma(\pi(x+hr))}
        -\frac{s-r_n}{\sigma(p)}\right|
  \le C'h(|r|^2+s|r|).
\]
For $|r|\le s/2$, both rescaled arguments are at least $cs$, so \eqref{eq:decay} supplies a factor $O(e^{-cs})$ in the difference of profile values; for $|r|>s/2$, the global bound on $m'$ and the Gaussian tail yield the same integrated order $O(he^{-c's})$. This establishes $I(x)=1+O(he^{-cs})$.

To pass from frozen to variable coefficients, set $z=hr$, $\Omega_z=\Omega\cap(\Omega-z)$, and $\overline M=\int_0^1 M(x+\theta z)\dd\theta$. Omitting the common factor $\pi^{-d/2}$ and the boundary profiles, the unfrozen integrand in $(x,r)$ variables is $q(x)q(x+z)e^{-r\cdot\overline M r}$. Freezing $q$ and $\overline M$ at $x$ incurs a pointwise error of $O(h(1+|r|^3)e^{-c|r|^2})$ by Lipschitz continuity and uniform ellipticity, which combined with the frozen row estimate yields $\|b_h K b_h-f\|_\infty=O(h)$.

For the sharper $O(h^2)$ integral bound, we average the frozen integrands at $x$ and $x+z$, which have identical double integrals by symmetry under exchanging the two endpoints. Dropping the profile factor $M_h(x)M_h(x+z)$ from the difference between unfrozen and averaged-frozen integrands costs $O(h^2)$ because $\int_\Omega|M_h-1|=O(h)$. Expanding in the \emph{values} of $q$ and $M$ cancels the linear increment in $q$ and leaves
\begin{align}
  &q(x)q(x+z)e^{-r\cdot\overline M r}
  -\tfrac12\big(q(x)^2 e^{-r\cdot M(x)r}+q(x+z)^2 e^{-r\cdot M(x+z)r}\big)\notag\\
  &\qquad = -q(x)^2 e^{-r\cdot M(x)r}\,
  r\cdot\left(\overline M-\tfrac12\big(M(x)+M(x+z)\big)\right)r
  +O\big(h^2(1+|r|^6)e^{-c|r|^2}\big).\label{eq:frozen}
\end{align}
To show that the remaining linear matrix increment integrates to $O(h^2)$ using only Lipschitz regularity of $M$ (without requiring $C^2$ regularity of $M$), set $a_r(x)=q(x)^2e^{-r\cdot M(x)r}$ at fixed $r$, whose bound and Lipschitz constant are both $O((1+|r|^2)e^{-c|r|^2})$. Pairing opposite chords $\theta$ and $1-\theta$ and translating the second term yields
\begin{align*}
  &\int_{\Omega_z}a_r(x)
  \big[M(x+\theta z)-M(x)+M(x+(1-\theta)z)-M(x+z)\big]\dd x\\
  &\quad=\int_{\R^d}\big[w(x)-w(x-(1-\theta)z)\big]
         \big[M(x+\theta z)-M(x)\big]\dd x,
\end{align*}
where $w=\mathbf1_{\Omega_z}a_r$ and the integrand vanishes outside the union of the two supports (so all matrix evaluations stay on source chords inside the convex domain $\Omega$). The $L^1$ norm of $w(\cdot)-w(\cdot-(1-\theta)z)$ is $O(|z|(1+|r|^2)e^{-c|r|^2})$—using Lipschitz continuity on the overlap and the uniform indicator estimate $|(\Omega_z+v)\triangle\Omega_z|\le 2|(\Omega+v)\triangle\Omega|=O(|v|)$ from the boundary collar—while $|M(x+\theta z)-M(x)|=O(|z|)$. Averaging over $\theta\in[0,1]$ and integrating against $r$ therefore bounds the integral of the linear term in \eqref{eq:frozen} by $O(h^2)$. Finally, $\int_\Omega f(I-1)\dd x=O(h^2)$ by the frozen row estimate and tubular coordinates. The same argument applies to any self-cost on a bounded $C^2$ domain (convex or not), since $M=I_d$ makes the chord term vanish identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:surface}]
Although the variable-coefficient kernel $K$ need not be globally positive semidefinite, we can still extract an $O(h^2)$ quadratic bound for the dual gain by exploiting the lower Gaussian bound in \eqref{eq:gaussian}. Put $l=\log(a/b_h)$ and differentiate the dual functional $\mathcal D$ along the segment $\log b_h+tl$ ($0\le t\le1$). Because all intermediate scalings are uniformly bounded away from zero, the negative second derivative dominates
\[
  c'\iint_{\Omega^2}h^{-d}e^{-L|x-y|^2/h^2}\big(l(x)+l(y)\big)^2\dd x\dd y
  \ge c''\norm l_2^2,
\]
where the cross term $2l(x)l(y)$ is nonnegative by positive semidefiniteness of the isotropic Gaussian kernel and the diagonal terms use the uniform lower volume bound $| \Omega\cap B_h(x)|\ge c'''h^d$. Meanwhile, the initial derivative at $t=0$ is bounded by $2\|b_h K b_h-f\|_2\|l\|_2$. Optimizing this concave quadratic bound gives $\mathcal D(\log a)-\mathcal D(\log b_h)=O(\|b_h K b_h-f\|_2^2)=O(h^2)$ by Lemma~\ref{lem:freeze}. Since the integrated defect $\int_\Omega(f-b_h K b_h)$ is also $O(h^2)$, \eqref{eq:highF} yields
\begin{equation}\label{eq:crosssurface}
  F_h(\mu,\nu)=2\int_\Omega f\log M_h\dd x+O(h^2)
             =2Ch\int_{\partial\Omega}f\sigma\dd S+O(h^2),
\end{equation}
using normal coordinates $x=p-t\,n(p)$ (with Jacobian $1+O(t)$) and $\int_0^\infty s|\log m(s)|\dd s<\infty$.

For each self-cost, $\sigma\equiv1$. On the target boundary $\partial\Lambda=T(\partial\Omega)$, the tangential Jacobian of $T$ equals $\det M\,|M^{-1}n|$ by the cofactor formula and symmetry of $M$, whence $\int_{\partial\Lambda}g\dd S=\int_{\partial\Omega}f|M^{-1}n|\dd S$. Subtracting the average of the two self-costs from \eqref{eq:crosssurface} and multiplying by $h^2$ yields \eqref{eq:surface}, with the nonnegativity and vanishing criterion established in Section~\ref{sec:main}.
\end{proof}

\subsection{The second-order curvature coefficient for affine transport}
We now specialize to affine transport $T(x)=Mx+b$, where $M$ is symmetric positive definite and $b\in\R^d$ is constant, which allows us to drop convexity of the domain and push the expansion to order $\e^2$. Let $U\subset\R^d$ ($d\ge2$) be a bounded domain with $C^3$ boundary, and let $\mu=f\,\mathrm dx$ on $U$, where $f$ is a probability density with a strictly positive minimum on $\overline U$ admitting a $C^2$ extension to an open neighborhood of $\overline U$ (extended by zero as a measure outside $U$). Write $H=\operatorname{tr}(Dn|_{T\partial U})$ for the sum of the principal curvatures (positive on a sphere), $\di f=-n\cdot\nabla f$, and define
\begin{align*}
  P(U,f)&=\int_{\partial U} f\dd S,\qquad
  J(U,f)=\int_{\partial U} H f\dd S,\\
  B(U,f)&=\frac1{16}\int_U\frac{|\nabla f|^2}{f}\dd x+
   2C_1\int_{\partial U}\di f\dd S+(\tfrac18-2C_1)J(U,f).
\end{align*}
For any symmetric positive definite matrix $A$, denote the pushed-forward density by $f_A(Ax)=f(x)/\det A$, and define the affine difference operator
\[
  \Delta_M Q=Q(M^{1/2}U,f_{M^{1/2}})-\tfrac12 Q(U,f)-\tfrac12 Q(MU,f_M).
\]
Notice the two competing mechanisms by which mean curvature $H$ enters $B(U,f)$: the tubular volume Jacobian $1-Hhs$ lowers the logarithmic integral by $-2C_1 J(U,f)$, while the quadratic bending of the boundary graph inside the row integral raises the mass defect by $+\frac18 J(U,f)$.

\begin{proposition}\label{prop:curvature}
Write $F_h[U,f]=F_h(\mu,\mu)$. Under the $C^3$ domain and $C^2$-extendable density assumptions above,
\begin{equation}\label{eq:curvature}
  F_h[U,f]=2ChP(U,f)+h^2B(U,f)+O(h^3).
\end{equation}
For $\nu=(M\,\cdot+b)_\#\mu$ with $M$ symmetric positive definite and $b\in\R^d$,
\[
  S_{h^2}-W_2^2=2Ch^3\Delta_M P+h^4\Delta_M B+O(h^5).
\]
For uniform laws (suppressing the density), $P(U)=|\partial U|/|U|$, $J(U)=|U|^{-1}\int_{\partial U}H\dd S$, and $B(U)=(\frac18-2C_1)J(U)$. In particular, for uniform planar laws ($d=2$) with $\det M=1$, the second-order coefficient vanishes identically: $\Delta_M B=0$.
\end{proposition}
\begin{proof}
\emph{Curvature in the row integral.} Let $K(x,y)=(h\sqrt\pi)^{-d}e^{-|x-y|^2/h^2}$, $\delta(x)=\operatorname{dist}(x,\partial U)$, $v(x)=m(\delta(x)/h)$, and $\ell=\log m$. Outside a fixed narrow collar of $\partial U$, \eqref{eq:decay} and the Gaussian tail give $vKv=1+O(e^{-c/h})$. Inside the collar, write $x=p-hs\,n(p)$ with $p\in\partial U$; we claim that
\begin{equation}\label{eq:curved-row}
  v(x)(Kv)(x)=1+\tfrac h4 H(p)\ell'(s)+O(h^2e^{-cs}).
\end{equation}

To see \eqref{eq:curved-row}, parametrize $y=x+h(t+zn(p))$ with $t\in T_p\partial U$, write $r=(t,z)$, and let $b_p(t)=\frac12 t\cdot Dn(p)\,t$ be the quadratic boundary-graph term at $p$. By compactness and $C^3$ regularity of the signed distance $\delta_{\mathrm s}$ in a tubular neighborhood (where the normal row and column of $D^2\delta_{\mathrm s}(p)$ vanish and its tangential block is $-Dn(p)|_{T_p\partial U}$), for small $h|r|$ and $hs$ we have the uniform expansions
\begin{align*}
  y\in U&\ \Longleftrightarrow\
  z<s-hb_p(t)+E_p(h,t),\qquad |E_p(h,t)|\lesssim h^2|t|^3,\\
  \delta_{\mathrm s}(y)/h&=s-z-hb_p(t)+O\big(h^2(s+|r|)^3\big).
\end{align*}
Set $a=s-z-hb_p(t)$. In the Gaussian integral for $(Kv)(x)$, replacing $\mathbf1_U(y)v(y)$ by $\mathbf1_{\{a\ge0\}}m(a)$ incurs an integrated error of $O(h^2e^{-cs})$: on $|r|\le s/2$ both rescaled distances are at least $s/4$ (in a sufficiently narrow collar) so \eqref{eq:decay} controls $m'$; on $|r|>s/2$ the Gaussian absorbs the polynomial distance error; the symmetric difference of indicators lies in $|r|>s/2$ with $z$-width $O(h^2|t|^3)$; and large $h|r|$ contributes $O(e^{-c'/h^2})$.

Define $A(u)=\int_0^\infty G(u-w)m(w)\dd w$ for $u\in\R$. Integrating the replacement in $z$ first yields $A(s-hb_p(t))$. For $u\ge0$, $A(u)=1/m(u)$ and $|A''(u)|\lesssim e^{-cu}$ (writing $m=1+(m-1)$ and using \eqref{eq:decay}), while $A''$ is globally bounded on $\R$. Expanding $A(s-hb_p(t))$ to second order at $s$—again splitting at $|t|=s/2$—and using that the tangential Gaussian has covariance $I_{d-1}/2$ (so $\int b_p(t)\dd\gamma_{d-1}=\frac14 H(p)$) gives
\[
  (Kv)(x)=A(s)-\tfrac h4 H(p)A'(s)+O(h^2e^{-cs}).
\]
Multiplying by $m(s)$ and noting $m(s)A'(s)=-\ell'(s)$ proves \eqref{eq:curved-row}.

\emph{Trial value for varying density.} Put $q=\sqrt f$ and $J_h(x,y)=v(x)K(x,y)v(y)$. Uniformly in $x\in U$, the moments of $r=(y-x)/h$ up to degree $2$ under $J_h(x,y)\dd y$ differ from those of the full Gaussian of covariance $I_d/2$ by $O(e^{-c\delta(x)/h})$ (split at $|r|=\delta(x)/(2h)$), while higher absolute moments are uniformly bounded. Because $q$ extends $C^2$ to a neighborhood of $\overline U$, its quadratic Taylor remainder is uniform on close pairs, and boundedness covers separated pairs; hence
\[
  (qv)K(qv)-f
  =f(vKv-1)+q(x)\int_U J_h(x,y)\big(q(y)-q(x)\big)\dd y
  =O\big(h^2+h e^{-c\delta(x)/h}\big).
\]
Thus $\norm{R_{qv}}_2^2=O(h^3)$. Since $K$ is positive semidefinite, Lemma~\ref{lem:trial} yields
\begin{align*}
  F_h[U,f]
  &=2\int_U f\log v\dd x+\int_U f(1-vKv)\dd x\\
  &\qquad+\tfrac12\iint_{U^2} J_h(x,y)\big(q(x)-q(y)\big)^2\dd x\dd y+O(h^3).
\end{align*}
By the moment estimate and Taylor expansion, the double integral, including its prefactor $1/2$, equals $\frac{h^2}4\int_U|\nabla q|^2\dd x+O(h^3)=\frac{h^2}{16}\int_U(|\nabla f|^2/f)\dd x+O(h^3)$. In tubular coordinates $x=p-hs\,n(p)$, the volume element expands as
\[
  f(x)\dd x=h\Big[f(p)+hs\big(\di f(p)-H(p)f(p)\big)+O(h^2s^2)\Big]\dd s\dd S(p),
\]
so the logarithmic integral contributes $2ChP(U,f)+2C_1h^2\int_{\partial U}(\di f-Hf)\dd S+O(h^3)$. Meanwhile, substituting \eqref{eq:curved-row} into $\int_U f(1-vKv)\dd x$ and integrating $-\ell'(s)$ over $s\in[0,\infty)$ gives $\frac{h^2}4 J(U,f)\ell(0)+O(h^3)=\frac{h^2}8 J(U,f)+O(h^3)$ since $\ell(0)=1/2$. Summing the three contributions proves \eqref{eq:curvature}.

\emph{Affine subtraction.} Because $|x-My-b|^2-|M^{1/2}(x-y)|^2$ is separable and $|M^{1/2}(x-y)|^2\ge0$ vanishes on the diagonal, the diagonal is an optimal unregularized coupling on any domain $U$. Changing both variables by $M^{1/2}$ preserves relative entropy and satisfies $\Ent(f_{M^{1/2}})=\frac12(\Ent(f)+\Ent(f_M))$ (since $\Ent(f_A)=\Ent(f)-\log\det A$), giving the exact identity $F_h(\mu,\nu)=F_h[M^{1/2}U,f_{M^{1/2}}]$. Subtraction immediately yields the affine expansion. Finally, for $d=2$, orienting each component of $\partial U$ by rotating the outward normal by $+\pi/2$ identifies $H$ with the arc-length derivative of the normal angle, so $\int_{\partial U}H\dd S$ is $2\pi$ times the sum of turning numbers of the boundary components. Since these integer winding numbers are invariant along the continuous deformation $U\mapsto((1-t)I_2+tM)U$ ($0\le t\le1$) and likewise for $M^{1/2}$, and $\det M=1$ preserves area, $\Delta_M J=0$ and hence $\Delta_M B=0$ even for multiply connected planar domains.
\end{proof}

\section{Second-order bias for non-affine transport via the Hessian metric}\label{sec:nonaffine}

In this section we prove Theorem~\ref{th:nonaffine}, establishing the complete $O(\e^2)$ expansion for general non-affine gradient transport maps $T=\nabla\Phi$ under the hypotheses of Theorem~\ref{th:surface} together with $f\in C^1(\overline\Omega)$ and a $C^3$ extension of $\Phi|_{\overline\Omega}$ to an open neighborhood of $\overline\Omega$. Throughout this section, we work in dimension $d\ge1$, write $h=\sqrt\e$, $M=DT$ on $\overline\Omega$ with $\lambda I_d\le M\le L I_d$, reserve $G=M$ for the Hessian Riemannian metric on $\Omega$ (distinct from the one-dimensional Gaussian kernel, denoted $K_1(r)=\pi^{-1/2}e^{-r^2}$ here), and set $\mathrm dV_G=\sqrt{\det M}\dd x$, $\rho=f/\sqrt{\det M}$, $A_{ijk}=\partial_k M_{ij}$, and $\tau_k=M^{ij}A_{ijk}=\partial_k\log\det M$. Generic constants are written $C',C''$ to avoid clashing with the universal boundary constant $C$. By the Jacobian identity $g(Tx)=f(x)/\det M(x)$ and $C^1$ regularity of $T^{-1}$ up to $\partial\Lambda$, $g$ is continuously differentiable up to $\partial\Lambda$ with differential $dg(Tx)\circ M(x)=d(f/\det M)(x)$. No derivatives of the zero extension outside $\overline\Omega$ or $\overline\Lambda$ are ever taken.

\subsection{Duality with an approximate trial plan}
Pulling the target coordinate back to $\Omega$ along $T$ gives two identical marginals $\mu=f\dd x$ on $\Omega$ and replaces $|x-T(y)|^2$ (up to a separable function integrating to $W_2^2(\mu,\nu)$) by the nonnegative Bregman transport gap $D(x,y)=2[\Phi(x)-\Phi(y)-T(y)\cdot(x-y)]=D_s(x,y)+D_a(x,y)$, where $D_s(x,y)=(x-y)\cdot(T(x)-T(y))$ and $D_a=D-D_s$. Because $T$ is a bijection between $\Omega$ and $\Lambda$, the pullback preserves relative entropy and identifies $E_{h^2}(\mu,\nu)-W_2^2(\mu,\nu)$ with the entropic infimum over $\Pi(\mu,\mu)$ for cost $D$.

Rather than solving the exact nonlinear scaling equation for $D_s$, we construct an explicit symmetric trial density $P$ relative to the probability product $\mu\otimes\mu$:
\begin{equation}\label{eq:na-trial}
  P(x,y)=\frac{v_h(x)v_h(y)e^{-D_s(x,y)/h^2}}{(h\sqrt\pi)^d\sqrt{\rho(x)\rho(y)}},\qquad
  V(x,y)=\frac{D_a(x,y)}{h^2}-\frac{\log\det M(y)-\log\det M(x)}{4},
\end{equation}
and set $K_{\mathrm{tilt}}=P e^{-V}$, where $v_h(x)=m(R(x)/h)$ uses the regularized boundary depth $R$ constructed in Section~\ref{sec:na-boundary}. Because $\rho=f/\sqrt{\det M}$ and $\Ent(g)=\Ent(f)-\int_\Omega f\log\det M\dd x$, we have $\int_\Omega\log\rho\dd\mu=\frac12(\Ent(f)+\Ent(g))$. Writing $\operatorname{klFun}(t)=t\log t+1-t\ge0$ and integrating against $\dd\mu^2=\dd(\mu\otimes\mu)$, the variational identity for any finite-entropy plan $Q\in\Pi(\mu,\mu)$ yields
\[\begin{aligned}
  &\frac{1}{h^2}\int D\dd Q+\KL(Q\mid\mu\otimes\mu)+d\log(h\sqrt\pi)+\frac{\Ent(f)+\Ent(g)}{2}\\
  &\qquad = \underline F_h+\iint_{\Omega^2} K_{\mathrm{tilt}}\operatorname{klFun}\!\left(\frac{\mathrm dQ}{\mathrm d(K_{\mathrm{tilt}}\mu^2)}\right)\dd\mu^2,
\end{aligned}\]
where the explicit lower bound is
\begin{equation}\label{eq:na-lower}
  \underline F_h=2\int_\Omega\log v_h\dd\mu+1-\iint_{\Omega^2} K_{\mathrm{tilt}}\dd\mu^2\le F_h(\mu,\nu).
\end{equation}
Moreover, for any feasible finite-entropy coupling $Q=(1+b)P\mu^2\in\Pi(\mu,\mu)$, substituting $\mathrm dQ/\mathrm d(K_{\mathrm{tilt}}\mu^2)=(1+b)e^V$ gives the exact gap identity
\begin{equation}\label{eq:na-gap}
  0\le F_h(\mu,\nu)-\underline F_h
  \le \iint_{\Omega^2} P\big[\operatorname{klFun}(1+b)+bV+e^{-V}-1+V\big]\dd\mu^2.
\end{equation}
In scaled displacement $r=(y-x)/h$, Lipschitz continuity of $M$ and $\log\det M$ gives $|V|\lesssim h(|r|+|r|^3)$, while ellipticity of $D_s$ and $D$ bounds both $P$ and $K_{\mathrm{tilt}}=Pe^{-V}$ by $C'h^{-d}e^{-c|r|^2}$. Since $P$ is symmetric and $V$ is antisymmetric, the linear term in $e^{-V}-1=-V+\frac12 V^2+O(|V|^3(1+e^{-V}))$ integrates to zero, yielding
\begin{equation}\label{eq:na-K}
  1-\iint_{\Omega^2} K_{\mathrm{tilt}}\dd\mu^2
  = 1-\iint_{\Omega^2} P\dd\mu^2-\frac12\iint_{\Omega^2} PV^2\dd\mu^2+O(h^3).
\end{equation}
Similarly, whenever $|b|\le 1/2$ uniformly, the elementary bounds $\operatorname{klFun}(1+b)\le\frac12 b^2+4|b|^3$ and $e^{-V}-1+V\le\frac12 V^2+4|V|^3(1+e^{-V})$ control the integrand of \eqref{eq:na-gap} by
\begin{equation}\label{eq:na-tilted}
  P\left[\tfrac12(b+V)^2+4|b|^3+4|V|^3(1+e^{-V})\right].
\end{equation}
Thus our task splits cleanly into three parts: evaluating $\underline F_h$ to $o(h^2)$ in the interior (Section~\ref{sec:na-bulk}) and near the boundary (Section~\ref{sec:na-boundary}), and proving in Section~\ref{sec:na-feasible} that for every tolerance $\delta>0$ there exist $C_\delta,h_\delta>0$ and, for each $0<h<h_\delta$, an admissible perturbation $b_{h,\delta}$ satisfying $\|b_{h,\delta}\|_\infty\le C_\delta h$ and $\limsup_{h\downarrow0}h^{-2}\iint P(b_{h,\delta}+V)^2\dd\mu^2\le\delta$. (Notice the order of limits is essential: because the limiting Wick cubic is unbounded, a single sequence $b_h$ cannot simultaneously satisfy $\|b_h\|_\infty=O(h)$ and $\iint P(b_h+V)^2\dd\mu^2=o(h^2)$ when $A\not\equiv0$.)

\subsection{Midpoint-frame change of variables and bulk cubic-tensor terms}\label{sec:na-bulk}
A direct Taylor expansion of $D_s(x,y)=(x-y)\cdot(T(x)-T(y))$ to fourth order would appear to require second derivatives of $M=DT$. The following exact change of variables eliminates all second derivatives of $M$ while isolating the cubic tensor $A_{ijk}=\partial_k M_{ij}$.

\begin{lemma}[Midpoint-frame transformation]\label{lem:midpoint}
Fix $x\in\overline\Omega$, set $S=M(x)^{1/2}$, and for $y\in\overline\Omega$ define
\[
  z=S(y-x),\qquad t_x=S^{-1}(T(y)-T(x)),\qquad
  w_x(y)=\frac{z+t_x}{2},\qquad k_x(y)=\frac{t_x-z}{2}.
\]
Then $w_x$ is a $C^1$ diffeomorphism from $\overline\Omega$ onto its image $\mathcal W_x=w_x(\overline\Omega)$ with $|w_x(y)-w_x(y')|\ge c|y-y'|$, and satisfies the exact identities
\begin{equation}\label{eq:midpoint-exact}
  D_s(x,y)=|w_x(y)|^2-|k_x(y)|^2,\qquad
  \mathrm dV_G(y)=J_x(y)\dd w,
\end{equation}
where $L_x(y)=S^{-1}M(y)S^{-1}$, $C_*(y)=(L_x(y)-I)(L_x(y)+I)^{-1}$, and
\[
  J_x(y)=\frac{\sqrt{\det L_x(y)}}{\det((I+L_x(y))/2)}=\sqrt{\det(I-C_*(y)^2)}.
\]
\end{lemma}
\begin{proof}
The quadratic identity $|w|^2-|k|^2=z\cdot t_x=(y-x)\cdot(T(y)-T(x))=D_s(x,y)$ is immediate. For any $y,y'\in\overline\Omega$, setting $\Delta z=S(y-y')$ and $\Delta t_x=S^{-1}(T(y)-T(y'))$, strong monotonicity of $T$ gives $\Delta z\cdot\Delta t_x\ge c_0|\Delta z|^2$, whence $|\Delta w|^2=\frac14(|\Delta z|^2+|\Delta t_x|^2+2\Delta z\cdot\Delta t_x)\ge c'|y-y'|^2$, proving global injectivity and the lower Lipschitz bound. Differentiating $w_x(y)$ in $y$ gives $D_y w_x=\frac12(S+S^{-1}M(y))=\frac12(I+L_x(y))S$, so $\det(D_y w_x)=\det((I+L_x)/2)\det(S)$. Dividing $\sqrt{\det M(y)}=\det(S)\sqrt{\det L_x(y)}$ by $\det(D_y w_x)$ gives $J_x(y)$. Finally, since $L_x$ is symmetric positive definite, $I-C_*^2=(I+L_x)^{-1}[(I+L_x)^2-(L_x-I)^2](I+L_x)^{-1}=4L_x(I+L_x)^{-2}$, whose square-root determinant is $J_x$.
\end{proof}

In the $S^{-1}$-orthonormal frame at $x$, denote the orthonormal components of the cubic tensor and its trace by $\widehat A_x$ and $\widehat\tau_x$ (so $|\widehat A_x|=|A_x|_G$ and $|\widehat\tau_x|=|\tau_x|_G$). Then $D_y L_x|_{y=x}$ is represented by $\widehat A_x$, $C_*(x)=0$, and $D_y C_*|_{y=x}=\frac12\widehat A_x$. Since $w_x(y)=S(y-x)+O(|y-x|^2)$, Taylor expansion at $y=x$ yields uniformly for small $w=w_x(y)$:
\[
  k_x(y)=\tfrac14\widehat A_x(w,w,\cdot)+o(|w|^2),\qquad
  J_x(y)=1-\tfrac18|\widehat A_x(w,\cdot,\cdot)|^2+o(|w|^2).
\]
To extract the bulk terms of $1-\iint P\dd\mu^2$, set $q=\sqrt\rho$ (distinct from the scaling prefactor of Section~\ref{sec:surface}, which differs by a determinant factor) so that $\dd\mu(x)=q(x)^2\dd V_G(x)$ and
\begin{equation}\label{eq:na-defect-split}
\begin{aligned}
  1-\iint_{\Omega^2} P\dd\mu^2
  &=\frac12\iint_{\Omega^2}\big(q(x)-q(y)\big)^2\frac{v_h(x)v_h(y)e^{-D_s/h^2}}{(h\sqrt\pi)^d}\dd V_G(x)\dd V_G(y)\\
  &\qquad+\int_\Omega \big(1-I_h(x)\big)\dd\mu(x),
\end{aligned}
\end{equation}
where $I_h(x)=v_h(x)\int_\Omega v_h(y)(h\sqrt\pi)^{-d}e^{-D_s(x,y)/h^2}\dd V_G(y)$.

For the Dirichlet term in \eqref{eq:na-defect-split}, substituting $y=x+hu$ and using $f\in C^1(\overline\Omega)$, $M\in C^1(\overline\Omega)$ (hence $q\in C^1(\overline\Omega)$), $v_h\to 1$ in the interior, and dominated convergence gives
\[\begin{aligned}
  &\frac{1}{2h^2}\iint_{\Omega^2}\big(q(x)-q(y)\big)^2\frac{v_h(x)v_h(y)e^{-D_s/h^2}}{(h\sqrt\pi)^d}\dd V_G(x)\dd V_G(y)\\
  &\qquad\longrightarrow \frac14\int_\Omega |dq|_G^2\dd V_G
  =\frac1{16}\int_\Omega \rho\,|d\log\rho|_G^2\dd V_G.
\end{aligned}\]
For the row defect $1-I_h(x)$, apply Lemma~\ref{lem:midpoint} with $\xi=w_x(y)/h$ on the transformed domain $U_{x,h}=h^{-1}w_x(\overline\Omega)$ and write $\gamma(\dd\xi)=\pi^{-d/2}e^{-|\xi|^2}\dd\xi$:
\[
  1-I_h(x)=e_{\mathrm{chart}}(x)-v_h(x)\int_{U_{x,h}} v_h(y(\xi))\big(J_x(y(\xi))e^{|k_x(y(\xi))|^2/h^2}-1\big)\dd\gamma(\xi),
\]
where the pure boundary-chart defect is
\begin{equation}\label{eq:echart}
  e_{\mathrm{chart}}(x)=1-m\!\left(\frac{R(x)}{h}\right)\int_{U_{x,h}} m\!\left(\frac{R(y(\xi))}{h}\right)\dd\gamma(\xi).
\end{equation}
Because $|k_x|\lesssim |w|^2$, $|J_x-1|\lesssim |w|^2$, and $|\xi|^2-|k_x|^2/h^2=D_s(x,y)/h^2\ge c|\xi|^2$, the Lebesgue $\dd\xi$-integrand $\pi^{-d/2}e^{-|\xi|^2}\big(J_x e^{|k_x|^2/h^2}-1\big)/h^2$ is dominated on $U_{x,h}$ by $C'(|\xi|^4+|\xi|^2)e^{-c'|\xi|^2}$, while $\big(J_x e^{|k_x|^2/h^2}-1\big)/h^2$ converges at every interior point $(x,\xi)$ to $\frac1{16}|\widehat A_x(\xi,\xi,\cdot)|^2-\frac18|\widehat A_x(\xi,\cdot,\cdot)|^2$. Under the Gaussian $\gamma$ of covariance $I_d/2$, Wick pairing gives
\[
  \int_{\R^d}|\widehat A_x(\xi,\xi,\cdot)|^2\dd\gamma(\xi)=\frac{2|A_x|_G^2+|\tau_x|_G^2}{4},\qquad
  \int_{\R^d}|\widehat A_x(\xi,\cdot,\cdot)|^2\dd\gamma(\xi)=\frac{|A_x|_G^2}{2}.
\]
Consequently, multiplying by $-1$ and integrating against $\dd\mu=\rho\dd V_G$, the bulk part of $\int(1-I_h)\dd\mu$ divided by $h^2$ converges to
\[
  \int_\Omega \rho\left(\frac{|A|_G^2}{32}-\frac{|\tau|_G^2}{64}\right)\mathrm dV_G.
\]
Finally, for the skew term $-\frac12\iint PV^2\dd\mu^2$ in \eqref{eq:na-K}, integrating along the chord $u=y-x$ gives the exact representation $D_a(x,y)=\int_0^1 (2s-1)M(x+su)[u,u]\dd s$. Expanding $M(x+su)=M(x)+sA_x(u,\cdot,\cdot)+o(|u|)$ and using $\int_0^1(2s-1)s\dd s=1/6$, we obtain at every interior point $x$, in the $S^{-1}$-orthonormal scaled displacement $\tilde r=S(y-x)/h$,
\begin{equation}\label{eq:wick-cubic}
  \frac{V(x,y)}{h}\longrightarrow W_x^{(3)}(\tilde r):=\frac16\Big(\widehat A_x(\tilde r,\tilde r,\tilde r)-\tfrac32\widehat\tau_x(\tilde r)\Big).
\end{equation}
Under $\gamma$, of the $15$ Wick pairings of $\widehat A_x(\tilde r,\tilde r,\tilde r)^2$, six cross all three slots (yielding $6\cdot 2^{-3}|A_x|_G^2=\frac34|A_x|_G^2$) and nine contract two indices within each factor (yielding $\frac98|\tau_x|_G^2$); the linear subtraction $-\frac32\widehat\tau_x(\tilde r)$ cancels the nine contractions identically, leaving $\int_{\R^d} W_x^{(3)}(\tilde r)^2\dd\gamma(\tilde r)=|A_x|_G^2/48$. Hence $-\frac1{2h^2}\iint PV^2\dd\mu^2\to -\int_\Omega\rho\frac{|A|_G^2}{96}\dd V_G$. Adding this to $\frac{|A|_G^2}{32}-\frac{|\tau|_G^2}{64}$ yields the exact interior integrand of $\mathcal B(M,\rho)$ in \eqref{eq:B-hessian}:
\[
  \int_\Omega \rho\left(\frac{|d\log\rho|_G^2}{16}+\frac{|A|_G^2}{48}-\frac{|\tau|_G^2}{64}\right)\mathrm dV_G.
\]

\subsection{Moving boundary edge and reduction to Hessian mean curvature}\label{sec:na-boundary}
It remains to evaluate the boundary contribution
\begin{equation}\label{eq:na-bdy-total}
  2\int_\Omega \ell\!\left(\frac{R(x)}{h}\right)\dd\mu(x)+\int_\Omega e_{\mathrm{chart}}(x)\dd\mu(x),
  \qquad \ell=\log m.
\end{equation}
Choose a $C^2$ defining function $F$ on a neighborhood of $\overline\Omega$ that equals the inward signed Euclidean distance near $\partial\Omega$, is strictly positive on $\Omega$, vanishes on $\partial\Omega$, and is smoothly capped to a positive constant well inside $\Omega$. Define
\begin{equation}\label{eq:depth-def}
  J_F=M^{-1}\nabla F,\qquad D_F=\big(F^2+dF(J_F)\big)^{1/2},\qquad
  R=\frac{F}{D_F},\qquad N=-\frac{J_F}{D_F}.
\end{equation}
Because $F=0$ on $\partial\Omega$ and $F>0$ inside, $D_F>0$ throughout $\overline\Omega$ and equals $|\nabla F|\sigma$ on $\partial\Omega$, while $N$ extends the $G$-unit outward normal $M^{-1}n/\sigma$ to $\overline\Omega$ with squared $G$-norm $G(N,N)=dF(J_F)/D_F^2=1-R^2$. Differentiating $G(N,N)=1-R^2$ along $N$ on $\partial\Omega$ shows that $G(\nabla^G_N N,N)=0$, so the tangential trace $H_G=\operatorname{tr}_{T\partial\Omega}(\nabla^G N)$ coincides on $\partial\Omega$ with the full covariant divergence
\[
  H_G=\operatorname{div}_G N=\operatorname{div} N+\tfrac12 d\log\det M(N).
\]

\begin{lemma}[Chart decay and quadratic edge expansion]\label{lem:chart-decay}
For $x\in\Omega$, set $s=R(x)/h$, $t(\xi)=R(y(\xi))/h$ on $U_{x,h}$, and $z=n_x\cdot\xi$, where $n_x=-S_x^{-\top}\nabla F(x)/|S_x^{-\top}\nabla F(x)|$ near $\partial\Omega$ (and any unit vector deep inside). Then uniformly over $x\in\Omega$ and small $h>0$:
\begin{equation}\label{eq:chart-est}
  |t(\xi)-(s-z)|\le C'h(s+|\xi|)^2\quad(\xi\in U_{x,h}),\qquad
  |e_{\mathrm{chart}}(x)|\le C''he^{-c's}.
\end{equation}
Moreover, fix an interior point $x_0\in\Omega$ and parametrize $\overline\Omega$ by rays $X(u)=p+u v_c$ ($0\le u\le 1$) from boundary points $p=x_0+r(\theta)\theta\in\partial\Omega$ with $v_c=x_0-p$. Uniformly in $\theta$, $R(X(u))\ge c_0 u$ and $|R(X(u))-au|\le C_0 u^2$, where $a=dF(v_c)/D_F(p)>0$. For any fixed $\tau>0$, as $h\downarrow0$ we have $x_h=X(h\tau)\in\Omega$ with $s_h=R(x_h)/h\to s=a\tau>0$, and
\begin{equation}\label{eq:Bs-limit}
  \frac{s_h-n_{x_h}\cdot\xi_h-R(y_h)/h}{h}\longrightarrow B_s(\xi)
  :=P_p(w_T,w_T)+2sP_p(N,w_T)+p_0(2sz-z^2),
\end{equation}
whenever $\xi_h=w_{x_h}(y_h)/h\to\xi$ with $y_h\in\overline\Omega$, where $w=S_p^{-1}\xi=w_T+zN(p)$ ($w_T\in T_p\partial\Omega$), $P_p(u_1,u_2)=(-D^2F[u_1,u_2]+dF(\Gamma(u_1,u_2)))/(2D_F(p))$, and $p_0=P_p(N,N)$.
\end{lemma}
\begin{proof}
Because $D_F-|S_x^{-\top}\nabla F(x)|=O(F(x)^2)$ near $\partial\Omega$, second-order Taylor expansion of $F$ and $T$ at $x$ combined with first-order Lipschitz control of $D_F$ and $S_x(y-x)=h\xi-k_x(y)$ yields the first bound in \eqref{eq:chart-est}. To obtain the exponential chart decay, compare $e_{\mathrm{chart}}(x)$ with the flat half-space identity $m(s)\int_{z<s}m(s-z)\dd\gamma(\xi)=1$, and split the zero extension of $m$ into the step $m(0)\mathbf1_{[0,\infty)}$ plus the continuous function $(m-m(0))\mathbf1_{[0,\infty)}$. For the continuous part, the exponential bound on $m'$ in \eqref{eq:decay} handles $|\xi|\le s/2$ while the Gaussian tail handles $|\xi|>s/2$. For the step, if an exterior point $\xi\notin U_{x,h}$ disagrees with the half-space $\{z<s\}$, stop the segment from $0$ to $\xi$ at its first exit from $U_{x,h}$, where $t=0$; applying the first inequality of \eqref{eq:chart-est} at the exit point confines all indicator disagreements to $|z-s|\le C'h(s+|\xi|)^2$. For small $hs$, separating the Gaussian tail $|\xi|\gtrsim h^{-1}$ leaves a disagreement strip whose normal width is bounded by $O(h(s^2+|\xi_T|^2))$ (where $\xi_T=\xi-zn_x$), which integrates against $\gamma$ to $O(he^{-c's})$; when $hs$ is bounded below, an inscribed ball inside $U_{x,h}$ and the decay of $m-1$ give the same bound. Uniformity of $a>0$ and the ray bounds $R(X(u))\ge c_0u$, $|R(X(u))-au|\le C_0u^2$ follow from convexity of $\Omega$ and $C^1$ regularity of $D_F$.

For the exact limit \eqref{eq:Bs-limit}, expand $F(y_h)$ to second order using $S_{x_h}(y_h-x_h)=h\xi_h-\frac14 h^2 S_p^{-1}\widehat A_p(w,w,\cdot)+o(h^2)$ and expand $D_F(y_h)$ to first order at $x_h$:
\[
  B_s(\xi)=-\frac{D^2F[w,w]}{2D_F}-\frac14 n_*\cdot S_p^{-\top}D^2T[w,w]+\frac{dD_F(w)}{D_F}(s-z),
\]
where $n_*=-S_p^{-\top}\nabla F/D_F=S_p N$. Since $\Gamma(w,w)=\frac12 M^{-1}D^2T[w,w]$ and $n_*\cdot S_p^{-\top}D^2T[w,w]=-2dF(\Gamma(w,w))/D_F$, the first two terms equal $P_p(w,w)$. Differentiating $D_F^2=F^2+G^{-1}(\nabla F,\nabla F)$ at $p\in\partial\Omega$ gives $dD_F(w)/D_F=2P_p(N,w)$. Decomposing $w=w_T+zN$ immediately yields \eqref{eq:Bs-limit}.
\end{proof}

To pass to the limit in $e_{\mathrm{chart}}(X(h\tau))/h$ at fixed $\tau>0$ ($s=a\tau>0$), we track the moving boundary in the moving orthogonal coordinates $z_h=n_{x_h}\cdot\xi_h=s_h+h\eta$ (with $\xi_{h,T}=\xi_h-z_h n_{x_h}$). For an exterior point $\xi_h\notin U_{x_h,h}$, stop the ray from $0$ to $\xi_h$ at its first exit $\lambda_h\xi_h\in\partial U_{x_h,h}$ ($0<\lambda_h<1$), where $R=0$. The height bound \eqref{eq:chart-est} forces $\lambda_h\to1$ at fixed $s>0$, so applying \eqref{eq:Bs-limit} at the exit point $\lambda_h\xi_h$ yields
\[
  \frac{(1-\lambda_h)s_h}{h}=\frac{s_h-n_{x_h}\cdot(\lambda_h\xi_h)-0}{h}-\lambda_h\eta
  \longrightarrow B_s(\xi)-\eta\qquad(\xi=\xi_T+sn_*),
\]
and the same expansion on interior points shows that, off the null threshold $\eta=-B_s(\xi)$, eventual membership $\xi_h\in U_{x_h,h}$ is equivalent to $\eta<-B_s(\xi)$. On the rescaled strip, the indicator difference is dominated by the integrable majorant $C'e^{-cs}e^{-|\xi_T|^2/2}(1+\eta^2)^{-1}$, and the signed step difference integrates in $\eta$ to
\[
  \int_{\R}\big(\mathbf1_{\eta<0}-\mathbf1_{\eta<-B_s(\xi)}\big)\dd\eta=B_s(\xi).
\]
Multiplying by $m(0)$ and combining with the continuous $m'$ part yields
\[\begin{aligned}
  \lim_{h\downarrow0}\frac{e_{\mathrm{chart}}(X(h\tau))}{h}
  &=\mathcal V_p(s)\\
  &:=m(s)\left[\mathbb E\big[\mathbf1_{Z<s}B_s(\Xi)m'(s-Z)\big]
    +m(0)\frac{e^{-s^2}}{\sqrt\pi}\mathbb E\big[B_s(\Xi_T+sn_*)\big]\right],
\end{aligned}\]
where $\Xi\sim\gamma$, $Z=n_*\cdot\Xi$, and $\Xi_T=\Xi-Zn_*$. Notice that the jump term is essential even for constant densities.

Define the truncated profile function $m_+(u)=m(u)\mathbf1_{[0,\infty)}(u)$ and its Stieltjes/distributional derivative measure $\mathrm dm_+(u)=m'(u)\mathbf1_{(0,\infty)}(u)\dd u+m(0)\delta_0(\mathrm du)$ on $[0,\infty)$, so that $K_1*m_+=1/m$ on $[0,\infty)$ by \eqref{eq:half} and $K_1*\mathrm dm_+=(K_1*m_+)'=(1/m)'=-\ell'/m$. In $B_s(\Xi)$, the cross term $2sP_p(N,w_T)$ has zero tangential mean; under $\Xi_T\sim\mathcal N(0,\frac12 I_{d-1})$, the tangential quadratic form $P_p(w_T,w_T)$ has mean $\frac12\operatorname{tr}_{T\partial\Omega,G}(P_p)=\frac14\operatorname{tr}_{T\partial\Omega,G}(2P_p)=\frac14 H_G(p)$ (since $2P_p=\mathrm{II}_G$ on $T_p\partial\Omega$); and the normal term has $2sz-z^2=s^2-u^2$ with $u=s-z$. Integrating $\mathcal V_p(s)$ over $s\in[0,\infty)$ therefore yields
\begin{align*}
  \int_0^\infty \mathcal V_p(s)\dd s
  &=-\frac{H_G(p)}{4}\int_0^\infty\ell'(s)\dd s
   +p_0\int_0^\infty m(s)\int_{[0,\infty)} K_1(s-u)(s^2-u^2)\dd m_+(u)\dd s\\
  &=\frac{H_G(p)}{8}+4C_1 p_0,
\end{align*}
where the first term uses $\ell(0)=1/2$; in the second, the $s^2$ term evaluates via $K_1*\mathrm dm_+=-\ell'/m$ to $-\int_0^\infty s^2\ell'(s)\dd s=2C_1$, while in the $-u^2$ term the $\delta_0$ atom vanishes against $u^2$, so Fubini's theorem and $\int_0^\infty m(s)K_1(s-u)\dd s=1/m(u)$ give $-\int_0^\infty u^2\ell'(u)\dd u=2C_1$.

Now expand \eqref{eq:na-bdy-total} in the ray coordinates $X(u)=p+uv_c$ ($u=h\tau$), where $\dd x=r(\theta)^d(1-u)^{d-1}\dd u\dd\theta$ ($\dd\theta$ normalized with total mass $d|B_1|$). At $p\in\partial\Omega$, set $l=dF(v_c)>0$, $a=l/D_F$, $b=(D^2F[v_c,v_c]/2-a\,dD_F(v_c))/D_F$ (so $R(X(u))=au+bu^2+o(u^2)$), and $j_1=df(v_c)-(d-1)f$ (the linear coefficient of $(1-u)^{d-1}f(X(u))$). By the uniform ray bounds of Lemma~\ref{lem:chart-decay} and the exponential decay of $\ell,\ell'$, the normalized difference quotient for \eqref{eq:na-bdy-total} in $\tau$ is uniformly dominated by $C'(1+\tau+\tau^2)e^{-c_1\tau}$ (also beyond $h\tau\ge 1$), justifying dominated convergence in both $\tau$ and $\theta$. Expanding $2\int\ell(R/h)\dd\mu$ to order $h^2$ using $\int_0^\infty s^2\ell'(s)\dd s=-2C_1$ and combining with $\int_0^\infty\mathcal V_p(a\tau)\dd\tau=\frac1a(\frac{H_G}{8}+4C_1p_0)$ gives:
\begin{itemize}
  \item At order $h$: $2C\int r(\theta)^d\frac{f(p)}{a(p)}\dd\theta=2C\int_{\partial\Omega} f\sigma\dd S$, since $r^d|\nabla F|\dd\theta/l=\dd S$ and $D_F/|\nabla F|=\sigma$.
  \item At order $h^2$: the boundary integral
  \begin{equation}\label{eq:ray-bdy}
    \int r(\theta)^d\left[2C_1\left(\frac{j_1}{a^2}-\frac{2fb}{a^3}\right)
      +\frac{f}{a}\left(\frac{H_G}{8}+4C_1 p_0\right)\right]\dd\theta.
  \end{equation}
\end{itemize}
To eliminate the ray-coordinate artifacts $(x_0,v_c,a,b,j_1)$ without differentiating a boundary parametrization, we invoke an exact Euclidean divergence identity. Put $v_c(x)=x_0-x$, $l(x)=dF(v_c(x))$, and define the $C^1$ tangential vector field on $\overline\Omega$:
\[
  W_{\mathrm{tan}}=f\,\frac{l}{l^2+F^2}\Big[(D_F^2-F^2)v_c-lJ_F\Big].
\]
Because $dF(J_F)=D_F^2-F^2$, we have $dF(W_{\mathrm{tan}})\equiv0$ throughout $\overline\Omega$, while $l^2+F^2>0$ everywhere on $\overline\Omega$ (as $F>0$ inside and $l>0$ on $\partial\Omega$ by convexity). Direct computation on $\partial\Omega$ using $\operatorname{div}v_c=-d$ and $dl(v_c)=D^2F[v_c,v_c]-l$ yields the exact pointwise identity
\begin{equation}\label{eq:div-id}
  \frac{j_1}{a^2}-\frac{2fb}{a^3}=\frac{\operatorname{div}W_{\mathrm{tan}}+\operatorname{div}(fJ_F)}{l}.
\end{equation}
For any smooth bump $\beta\in C_c^\infty((0,1))$ with $\int_0^1\beta=1$, the field $\beta(F/h)W_{\mathrm{tan}}$ is compactly supported and $C^1$ in $\Omega$, and its divergence equals $\beta(F/h)\operatorname{div}W_{\mathrm{tan}}$ because $dF(W_{\mathrm{tan}})=0$. Integrating over $\Omega$ gives zero; dividing by $h$ and taking the thin-layer limit $h\downarrow0$ along the rays proves $\int r^d(\operatorname{div}W_{\mathrm{tan}}/l)\dd\theta=0$. For the remaining term in \eqref{eq:div-id}, substituting $J_F=-D_F N$ and $dD_F(N)=2D_F p_0$ gives
\[
  \operatorname{div}(fJ_F)=-D_F\big[df(N)+f\operatorname{div}N+2fp_0\big].
\]
Since $D_F/l=1/a$, the term $-4C_1 f p_0/a$ cancels $+4C_1 f p_0/a$ in \eqref{eq:ray-bdy} identically! Finally, writing $\rho=f e^{-\omega}$ with $\omega=\frac12\log\det M$ and $H_G=\operatorname{div}N+d\omega(N)$, we obtain
\[
  -\big(df(N)+f\operatorname{div}N\big)
  =-e^\omega\big(d\rho(N)+H_G\rho\big),
\]
and multiplying by $\frac{D_F}{l}r^d\dd\theta=\frac{D_F}{|\nabla F|}\dd S=\sigma\dd S$ (so $e^\omega\sigma\dd S=\mathrm dS_G$) turns \eqref{eq:ray-bdy} into the exact boundary integral of $\mathcal B(M,\rho)$ in \eqref{eq:B-hessian}:
\[
  \int_{\partial\Omega}\left[-2C_1\,d\rho(N)+\big(\tfrac18-2C_1\big)H_G\rho\right]\mathrm dS_G.
\]

\paragraph{The target self-cost on possibly nonconvex $\Lambda$.}
To expand $F_h(\nu,\nu)$ without assuming convexity of $\Lambda$, we pull both coordinates back to the convex label set $\overline\Omega$ via $T$ and use the exact target chart and trial data
\[
  w_x^Y(y)=T(y)-T(x),\qquad \mathrm dV_Y=\det M\dd x,\qquad
  \rho_Y=\frac{f}{\det M}=g\circ T,\qquad V_Y\equiv0.
\]
The pulled-back metric on $\Omega$ is $M^2$ with connection $\Gamma_Y=M^{-1}D^2T$ on constant vectors. Because $w_x^Y$ is exact, its Jacobian relative to $\mathrm dV_Y$ is identically $1$, there is no chord correction ($k_x^Y\equiv0$), and there is no skew potential ($V_Y\equiv0$), while the lower Lipschitz bound for $T$ supplies Gaussian domination and the row repair remains on the convex source labels. Thus the bulk integral yields purely the target Fisher information $\frac1{16}\int_\Lambda(|dg|^2/g)\dd y$. Replacing $M$ by $M^2$ in \eqref{eq:depth-def} and $\Gamma$ by $\Gamma_Y$ in $P_p$, the identical ray-and-divergence reduction maps $N$ under $M$ to the outward unit normal $n_\Lambda(Tx)$, maps the traced shape to the Euclidean mean curvature $H_\Lambda(Tx)$ (independent of the smooth extension of $n_\Lambda$), and multiplies surface area by $\det M\,|M^{-1}n|$, recovering $\mathcal B(I,g)$ on $\Lambda$ exactly.

\subsection{Marginal-preserving feasibility without spectral hypotheses}\label{sec:na-feasible}
We now close the upper bound in \eqref{eq:na-gap} without requiring global positive semidefiniteness of the unfrozen kernel $P$, by constructing for each $\delta>0$ a family of admissible perturbations $b_{h,\delta}=(R_e+J_{h,\delta})/P$ satisfying $\|b_{h,\delta}\|_\infty\le C_\delta h$ and $\limsup_{h\downarrow0}h^{-2}\iint P(b_{h,\delta}+V)^2\dd\mu^2\le\delta$.

\paragraph{Symmetric row repair.}
Let $e(x)=1-\int_\Omega P(x,y)\dd\mu(y)$ be the row defect of $P$. The estimates of Sections~\ref{sec:na-bulk}--\ref{sec:na-boundary} yield $\|e\|_\infty=O(h)$ and $\|e\|_2=o(h)$: the extra factor $q(y)/q(x)-1$ is $O(h|r|)$ and, divided by $h$, integrates to zero at every interior differentiability point by oddness, while the boundary layer has width $O(h)$. Choose a nonnegative continuous averaging kernel $k(x,y)$ supported on $\{|x-y|\le h\}$ with $\int_\Omega k(x,y)\dd\mu(y)=1$ and $k\le C'h^{-d}$ (obtained by normalizing $(1-|x-y|/h)_+$, using interior cones and $f>0$ for the denominator bound), and set
\[
  R_e(x,y)=e(x)k(x,y)+e(y)k(y,x)-\int_\Omega e(z)k(z,x)k(z,y)\dd\mu(z).
\]
By Fubini's theorem, $R_e$ is symmetric and has exact row integral $e(x)$. Its support lies in $\{|x-y|\le 2h\}$, where $P\ge c_1 h^{-d}$, and the column integrals of $k$ are uniformly bounded. Hence $|R_e/P|\le C'\|e\|_\infty=O(h)$ and, applying weighted Cauchy--Schwarz with weight $k(z,x)k(z,y)$ to the third term,
\[
  \iint_{\Omega^2}\frac{R_e^2}{P}\dd\mu^2\le C'\|e\|_2^2=o(h^2).
\]

\paragraph{Localized mixed-derivative skew correction.}
In original affine coordinates $r=(y-x)/h$, the desired first-order antisymmetric density relative to $\dd x\dd y$ (with $h^{1-d}$ factored out) is
\[
  F_{\mathrm{skew}}(x,r)=-f(x)\sqrt{\det M_x}\,\pi^{-d/2}e^{-M_x[r,r]}
  \frac{A_x[r,r,r]-\frac32\tau_x(r)}{6}.
\]
Fix a localization parameter $\delta_0\in(0,1]$ and let $K_M$ be a Lipschitz constant for $M$ on $\overline\Omega$. Cover $\overline\Omega$ by finitely many balls $B(z_i,a/2)$ with centers $z_i\in\overline\Omega$ and radius $a=\delta_0\lambda/(2(K_M+1))$, choose smooth bumps $\beta_i\equiv 1$ on $B(z_i,a/2)$ supported in $B(z_i,a)$, and pick a $C^1$ function $u_0$ positive on $\Omega$ and vanishing outside $\Omega$. Set
\[
  \eta_i=\frac{u_0\beta_i}{\big(a+\sum_j u_0^2\beta_j^2\big)^{1/2}},\qquad
  B_i=(1+\delta_0)M_{z_i}.
\]
Then $\sum_i\eta_i^2\in[u_0^2/(a+u_0^2),1]$ tends to $1$ pointwise in $\Omega$ as $\delta_0\downarrow0$, and whenever $x,y\in\overline\Omega\cap B(z_i,a)$, their chord lies in $\overline\Omega\cap B(z_i,a)$ (by convexity) and satisfies the strict quadratic gap
\[
  B_i-\overline M_{xy}\ge\tfrac12\delta_0\lambda I_d,
  \qquad \overline M_{xy}=\int_0^1 M\big(x+\theta(y-x)\big)\dd\theta.
\]
On each ball $B(z_i,a)$, freeze the symmetric cubic tensor $-f(z_i)\sqrt{\det M(z_i)}\,\pi^{-d/2}A_{z_i}/6$, decompose it by polarization into a finite linear combination of cubes of linear forms $\sum_m \alpha_{i,m}(B_i u_{i,m}\cdot r)^3$, and subtract the corresponding $B_i^{-1}$-contraction $\frac32 B_i[u_{i,m},u_{i,m}](B_i u_{i,m}\cdot r)$. By continuity of $(f,M,A)$ on $\overline\Omega$, $\sum_i\eta_i^2\to1$, and a uniform Gaussian majorant for the weighted squared error, for any prescribed tolerance $\delta>0$ choosing $\delta_0$ sufficiently small yields a finite sum $F_{\mathrm{approx}}$ of elementary atoms
\begin{equation}\label{eq:na-atom}
  \alpha_{i,m}\,\eta_i(x)^2\Big[(B_i u_{i,m}\cdot r)^3-\tfrac32 B_i[u_{i,m},u_{i,m}](B_i u_{i,m}\cdot r)\Big]e^{-B_i[r,r]}
\end{equation}
whose weighted $L^2$-error against $F_{\mathrm{skew}}$ is at most $\delta$. For each atom, form the antisymmetric density given by minus the mixed directional derivative in directions $(u_{i,m},u_{i,m})$ (one in $x$, one in $y$) of
\[
  \alpha_{i,m}\,h^{3-d}\eta_i(x)\eta_i(y)\psi_{i,m}\!\left(\frac{y-x}{h}\right),\qquad
  \psi_{i,m}(r)=\frac14(B_i u_{i,m}\cdot r)e^{-B_i[r,r]}.
\]
Because $\eta_i$ and its gradient vanish outside $\overline\Omega$, both marginals vanish identically by integration by parts. The second directional derivative of $\psi_{i,m}$ along $u_{i,m}$ reproduces the polynomial-Gaussian factor in \eqref{eq:na-atom}, and the chord gap $B_i-\overline M_{xy}\ge\frac12\delta_0\lambda I_d$ provides a strict Gaussian envelope whenever $\eta_i(x)\eta_i(y)$ or its derivatives are nonzero. Dividing the finite sum by $f(x)f(y)$ yields an antisymmetric zero-margin density $J_{h,\delta}$ relative to $\dd\mu^2$ with $\|J_{h,\delta}/P\|_\infty\le C_\delta h$ and
\[
  \lim_{h\downarrow0}\frac{1}{h^2}\iint_{\Omega^2} P\left(\frac{J_{h,\delta}}{P}+V\right)^2\dd\mu^2
  =\iint_{\Omega\times\R^d}\frac{|F_{\mathrm{approx}}(x,r)-F_{\mathrm{skew}}(x,r)|^2}
    {f(x)\sqrt{\det M_x}\,\pi^{-d/2}e^{-M_x[r,r]}}\dd x\dd r\le\delta.
\]
Setting $b_{h,\delta}=(R_e+J_{h,\delta})/P$, we obtain a valid positive coupling $Q=(1+b_{h,\delta})P\mu^2\in\Pi(\mu,\mu)$ for $0<h<h_\delta$ (since $\|b_{h,\delta}\|_\infty\le C_\delta h$) with $\limsup_{h\downarrow0}h^{-2}\iint P(b_{h,\delta}+V)^2\dd\mu^2\le\delta$. Substituting into \eqref{eq:na-gap}--\eqref{eq:na-tilted}, dividing by $h^2$, taking $\limsup_{h\downarrow0}$ at fixed $\delta$, and finally sending $\delta\downarrow0$ yields $F_h(\mu,\nu)-\underline F_h=o(h^2)$.

\subsection{Proof of Theorem~\ref{th:nonaffine}, consistency, and boundary cancellation}
\begin{proof}[Proof of Theorem~\ref{th:nonaffine}]
Combining the bulk evaluation of Section~\ref{sec:na-bulk}, the boundary reduction of Section~\ref{sec:na-boundary}, and the $o(h^2)$ feasibility bound of Section~\ref{sec:na-feasible} establishes
\[
  F_h(\mu,\nu)=2Ch\int_{\partial\Omega} f\sigma\dd S+h^2\mathcal B(M,\rho)+o(h^2),
\]
together with the Euclidean expansions $F_h(\mu,\mu)=2Ch\int_{\partial\Omega}f\dd S+h^2\mathcal B(I,f)+o(h^2)$ and $F_h(\nu,\nu)=2Ch\int_{\partial\Lambda}g\dd S+h^2\mathcal B(I,g)+o(h^2)$. Subtracting half of each self-cost and multiplying by $h^2=\e$ proves \eqref{eq:nonaffine}.

To prove the automatic boundary cancellation \eqref{eq:matched-limit}, suppose $L_\partial=0$. By Theorem~\ref{th:surface}, $M(x)n(x)=n(x)$ at every $x\in\partial\Omega$. Define the three families ($i=0,1,2$, corresponding to the source self, cross, and target self terms)
\[
  J_i=M^{-i}\nabla F,\qquad D_i=\big(F^2+dF(J_i)\big)^{1/2},\qquad
  N_i=-\frac{J_i}{D_i},\qquad \omega_i=\frac{i}{2}\log\det M.
\]
At every point of $\partial\Omega$, $M^{-1}n=n$ implies $J_0=J_1=J_2=\nabla F$, $D_0=D_1=D_2=|\nabla F|$, and $N_0=N_1=N_2=n$. By symmetry of $M^{-1}$,
\[
  dF(J_0+J_2-2J_1)=D_0^2+D_2^2-2D_1^2=|J_1-J_0|^2.
\]
Because $J_1-J_0$ vanishes on $\partial\Omega$, the right-hand side vanishes to second order on $\partial\Omega$ (so its first differential vanishes there), whence $dD_0+dD_2=2dD_1$ on $\partial\Omega$. Furthermore, $J_0+J_2-2J_1$ vanishes identically along $\partial\Omega$, so its derivative kills all tangent vectors; differentiating $dF(J_0+J_2-2J_1)=|J_1-J_0|^2$ in the normal direction shows that its normal diagonal derivative vanishes as well. Taking traces in $J_i=-D_i N_i$ therefore gives
\[
  \operatorname{div}N_0+\operatorname{div}N_2=2\operatorname{div}N_1\qquad\text{on }\partial\Omega.
\]
Since $N_0=N_1=N_2=n$ and $\omega_0+\omega_2=2\omega_1$, the same second-difference cancellation holds for $H_i=\operatorname{div}N_i+d\omega_i(N_i)$. Written relative to source surface measure $\dd S$, the $i$-th boundary density is
\[
  -2C_1\big(df(n)+f\operatorname{div}N_i\big)+\tfrac18 H_i f,
\]
whose combination $\text{cross}-\frac12(\text{source}+\text{target})$ vanishes pointwise on $\partial\Omega$. Transferring the target boundary integral back to $\partial\Lambda$ leaves purely the bulk integral \eqref{eq:matched-limit}.
\end{proof}

\begin{remark}[Consistency and reciprocity]
Theorem~\ref{th:nonaffine} is consistent with every special case established earlier:
\begin{enumerate}
  \item \emph{Affine transport.} When $M$ is constant, $A=0$ and $\tau=0$, and the isometry $x\mapsto M^{1/2}x$ pushes $\rho\dd V_G$ to $f_{M^{1/2}}\dd x$, reducing \eqref{eq:nonaffine} identically to the affine difference $\Delta_M B$ of Proposition~\ref{prop:curvature} (on convex $C^2$ domains; note that Proposition~\ref{prop:curvature} still provides the sharper $O(h^5)$ remainder and drops convexity under $C^3$ boundary regularity).
  \item \emph{Dimension one.} At $d=1$ ($\Omega,\Lambda$ open intervals, $\dd S$ counting measure on the two endpoints, and $H_G=0$), writing $u=1/X'$ and $v=1/Y'$ gives $M=u/v$, $\rho=\sqrt{uv}=w$, $\dd V_G=\dd s/w$, and $|A|_G^2=|\tau|_G^2=w^2(u'/u-v'/v)^2$. The bulk integrand per $\dd s$ is $w'^2/16+w^2(u'/u-v'/v)^2/192$; subtracting $(u'^2+v'^2)/32$ reproduces \eqref{eq:B} of Theorem~\ref{th:interval}, while the normal term reduces to $-C_1(u-v)\di(u-v)$ at each endpoint.
  \item \emph{Marginal reciprocity.} Swapping the coordinates of every coupling leaves $E_\e(\mu,\nu)=E_\e(\nu,\mu)$ invariant; consequently, whenever the hypotheses of Theorem~\ref{th:nonaffine} hold in both directions, both $L_\partial$ and $\mathcal B(M,\rho)$ are invariant under exchanging $(\Omega,f,T)$ with $(\Lambda,g,T^{-1})$.
\end{enumerate}
\end{remark}

\section{Lipschitz obstruction, cluster intervals, and finite-sum criteria}\label{sec:obstruction}

We now return to the weaker Lipschitz hypotheses of Theorem~\ref{th:surface} and prove Theorems~\ref{th:obstruction} and~\ref{th:cauchy}.

\subsection{An explicit radial Lipschitz counterexample}\label{sec:counterexample}
Before evaluating the radial example, we isolate the fact that the bulk and feasibility reductions of Section~\ref{sec:nonaffine} do not require $f\in C^1(\overline\Omega)$ when the transport map is smooth.

\begin{lemma}[Bulk and feasibility reduction for positive Lipschitz densities]\label{lem:lipschitz-bulk}
Assume the hypotheses of Theorem~\ref{th:surface} together with a $C^3$ neighborhood extension of $\Phi|_{\overline\Omega}$, but assume only that $f$ is strictly positive and Lipschitz on $\overline\Omega$ (not necessarily $C^1$ up to $\partial\Omega$). Then the centered cross-cost satisfies
\[
  F_h(\mu,\nu)=2\int_\Omega \ell\!\left(\frac{R(x)}{h}\right)\dd\mu(x)
  +\int_\Omega e_{\mathrm{chart}}(x)\dd\mu(x)
  +h^2 B_{\mathrm{bulk}}(\mu,\nu)+o(h^2),
\]
where $B_{\mathrm{bulk}}(\mu,\nu)=\int_\Omega \rho\big(\frac{|d\log\rho|_G^2}{16}+\frac{|A|_G^2}{48}-\frac{|\tau|_G^2}{64}\big)\dd V_G$ is evaluated using the a.e.\ gradient of $f$, and the analogous expansions hold for $F_h(\mu,\mu)$ and $F_h(\nu,\nu)$ with $A=0$, $\tau=0$.
\end{lemma}
\begin{proof}
Because $f$ is strictly positive and Lipschitz on $\overline\Omega$ and $M\in C^1(\overline\Omega)$, $q=\sqrt\rho$ is Lipschitz on $\overline\Omega$ and therefore differentiable almost everywhere in $\Omega$ with uniformly bounded gradient by Rademacher's theorem. Hence dominated convergence still yields the Dirichlet limit $\frac14\int_\Omega |dq|_G^2\dd V_G$ in Section~\ref{sec:na-bulk}, and the cubic-tensor and skew bulk limits require only continuity of $f$. For feasibility in Section~\ref{sec:na-feasible}, the first-order row correction $q(y)/q(x)-1$ vanishes after dividing by $h$ at every interior differentiability point of $q$ by Gaussian oddness, giving $\|e\|_2=o(h)$ and $\|e\|_\infty=O(h)$, while the symmetric repair $R_e$ and localized skew approximation $J_{h,\delta}$ use only continuity and uniform positivity of $f$. At no point in Sections~\ref{sec:na-bulk} or~\ref{sec:na-feasible} is a boundary derivative of $f$ invoked.
\end{proof}

Fix any dimension $d\ge2$ and let $U=\{x\in\R^d:|x|<1\}$ be the open unit ball. Define the smooth strictly convex quartic potential and radial polynomial diffeomorphism
\[
  \Phi(x)=\frac{3}{16}|x|^2+\frac{5}{32}|x|^4,\qquad
  T(x)=\nabla\Phi(x)=\left(\frac38+\frac58|x|^2\right)x.
\]
The Hessian $M(x)=DT(x)$ has radial eigenvalue $\frac38+\frac{15}{8}|x|^2\in[\frac38,\frac94]$ and tangential eigenvalue $\frac38+\frac58|x|^2\in[\frac38,1]$. Thus $T$ maps $U$ diffeomorphically onto itself, fixes $\partial U$ pointwise, is non-affine, and has outward normal stretch $M(x)n(x)=\frac94 n(x)$ on $\partial U$ (hence $\sigma=2/3$, $|M^{-1}n|=4/9$, and the surface bracket $1+|M^{-1}n|-2\sigma=1/9>0$).

Set $t=1-|x|$ on $U$, put $\chi(t)=\sin(\log(1+|\log t|))$ for $t>0$, and for $\alpha\in\{0,1/2\}$ define
\[
  r_\alpha(x)=1+\alpha t\chi(t)\quad(x\in U),\qquad
  Z_\alpha=\int_U r_\alpha\dd x,\qquad
  f_\alpha=\frac{r_\alpha}{Z_\alpha},\qquad
  g_\alpha(Tx)=\frac{f_\alpha(x)}{\det M(x)},
\]
with $t\chi(t)$ extended continuously by $0$ on $\partial U$. Because $t\mapsto t\chi(t)$ has Lipschitz constant at most $2$ on $[0,1]$, the raw densities $r_\alpha$ take values in $[1/2,3/2]$ and are globally Lipschitz on $\overline U$ (smooth on $0<|x|<1$, with a benign cusp at $x=0$); the normalized densities $f_\alpha$ and transported densities $g_\alpha$ inherit strict positivity and Lipschitz continuity on $\overline U$. Thus both $\alpha=0$ (the flat control) and $\alpha=1/2$ (the oscillating pair) satisfy every hypothesis of Theorem~\ref{th:surface} and Lemma~\ref{lem:lipschitz-bulk}, with leading surface coefficient $L_\alpha=-C|\partial U|/(9Z_\alpha)<0$.

\begin{proof}[Proof of Theorem~\ref{th:obstruction}(1)]
Write $\Delta_\alpha(\e)=S_\e(\mu_\alpha,\nu_\alpha)-W_2^2(\mu_\alpha,\nu_\alpha)$ and compare $Z_{1/2}\Delta_{1/2}(h^2)$ with $Z_0\Delta_0(h^2)$ in common source coordinates, where the raw densities $r_{1/2}$ and $r_0\equiv1$ have identical boundary traces $1$ on $\partial U$.

Applying Lemma~\ref{lem:lipschitz-bulk} to all three entropic costs (cross, source self, target self) for both $\alpha=1/2$ and $\alpha=0$ defines the finite bulk difference
\[
  B_{\mathrm{fixed}}:=Z_{1/2}B_{\mathrm{bulk},1/2}-Z_0 B_{\mathrm{bulk},0},
\]
where each $B_{\mathrm{bulk},\alpha}$ combines the cross bulk integral minus half of each self bulk integral. Meanwhile, the chart error $e_{\mathrm{chart}}(x)=O(he^{-ct/h})$ is identical for $\alpha=1/2$ and $\alpha=0$, so its integral against $(r_{1/2}-r_0)\dd x=O(t)\dd x$ is $O(h^3)=o(h^2)$ in centered units.

For the three regularized depths $R_i$ (cross, source self, target self), Taylor expansion in $t=1-|x|$ near $\partial U$ gives $R_i=c_i t+O(t^2)$ with $(c_{\mathrm{cross}},c_{\mathrm{src}},c_{\mathrm{tgt}})=(3/2,1,9/4)$. Replacing $R_i$ by $c_i t$ inside $2\int_U(r_{1/2}-r_0)\ell(R_i/h)\dd x$ incurs an error bounded by $C'h^{-1}\int_0^1 t^3 e^{-c't/h}\dd t=O(h^3)$ by exponential decay of $\ell'$, and replacing the polar volume Jacobian $(1-t)^{d-1}$ by $1$ likewise costs $O(h^3)$. Changing variables to $t=bhs$ (with $b=1/c_i$) yields
\[
  \frac{1}{h^2}\int_0^1 t\chi(t)\ell\!\left(\frac{t}{bh}\right)\dd t
  =b^2\int_0^{1/(bh)} s\chi(bhs)\ell(s)\dd s.
\]
For every fixed $b>0$ and $s>0$, the slow phase satisfies $\chi(bhs)-\chi(h)\to0$ as $h\downarrow0$. Combining the three terms with weights $+1$, $-1/2$, $-1/2$ for $b=2/3, 1, 4/9$ gives the exact signed coefficient
\[
  \left(\frac23\right)^2-\frac12\cdot 1^2-\frac12\left(\frac49\right)^2
  =\frac49-\frac12-\frac{8}{81}=-\frac{25}{162}.
\]
By dominated convergence (using $|\chi|\le 1$ and $\int_0^\infty s|\ell(s)|\dd s<\infty$), we obtain
\[
  \frac{Z_{1/2}\Delta_{1/2}(h^2)-Z_0\Delta_0(h^2)}{h^4}
  =B_{\mathrm{fixed}}-\frac{25}{162}|\partial U|C_1\chi(h)+o(1)\qquad(h\downarrow0).
\]
For the flat control $\alpha=0$, $f_0$ is constant ($C^1$) and $\Phi$ is polynomial ($C^3$), so Theorem~\ref{th:nonaffine} gives $\Delta_0(h^2)=L_0 h^3+B_0 h^4+o(h^4)$. Since $Z_{1/2}L_{1/2}=Z_0 L_0=-C|\partial U|/9$, dividing by $Z_{1/2}$ yields \eqref{eq:wave-drift} with
\[
  b_*=\frac{B_{\mathrm{fixed}}+Z_0 B_0}{Z_{1/2}},\qquad
  a_{\mathrm{osc}}=\frac{25|\partial U|C_1}{162 Z_{1/2}}>0
\]
(using $C_1>1/32>0$ from Proposition~\ref{prop:m}). Because $\chi(h)$ oscillates continuously between $-1$ and $+1$ as $h\downarrow0$ (attaining $\sin\theta$ along $h_n=\exp(1-\exp(2\pi n+\theta))$), the cluster set of $(\Delta_{1/2}(\e)-L_{1/2}\e^{3/2})/\e^2$ is precisely $[b_*-a_{\mathrm{osc}},b_*+a_{\mathrm{osc}}]$. Subtracting any other leading constant $A\ne L_{1/2}$ adds $(L_{1/2}-A)/\sqrt\e$, ruling out any finite limit.
\end{proof}

\subsection{Cluster-interval structure and fixed-mesh discretization}
We now prove Theorem~\ref{th:obstruction}(2). Under the hypotheses of Theorem~\ref{th:surface}, write $W=W_2^2(\mu,\nu)$, $a=L_\partial$, $\Delta(t)=S_t(\mu,\nu)-W$, and
\[
  q(t)=\frac{\Delta(t)-a t^{3/2}}{t^2}\qquad(t>0).
\]
By Theorem~\ref{th:surface}, $q(t)$ is bounded near $0$. For any of the three entropic costs $E_t$ (which are finite for all $t>0$ by the independent coupling on compact supports), comparing each coupling's objective $\int|x-y|^2\dd\gamma+t\,\KL(\gamma)$ at scales $0<s\le t$ gives the elementary monotonicity inequality
\begin{equation}\label{eq:cost-mono}
  E_s\le E_t\le\frac{t}{s}E_s\qquad(0<s\le t).
\end{equation}
In particular, $E_t$ is continuous on $(0,\infty)$, so $q$ is continuous on $(0,\infty)$ and bounded near $0$. By the intermediate value theorem, its set of subsequential limits as $t\downarrow0$ is precisely the nonempty compact interval $[\liminf_{t\downarrow0}q(t),\limsup_{t\downarrow0}q(t)]$, which degenerates to a singleton if and only if $\lim_{t\downarrow0}q(t)$ exists.

To discretize to the fixed mesh $s_n=(n+1)^{-1/4}$ ($n\ge0$), for any $t\in(0,1]$ let $k=\lfloor t^{-4}\rfloor\ge 1$, so $s=s_k\le t$ and $1\le (t/s)^2\le 1+t^4$. For each entropic cost $E$, \eqref{eq:cost-mono} gives
\[
  0\le \frac{E_s}{s^2}-\frac{E_t}{t^2}
  =\frac{t^2 E_s-s^2 E_t}{s^2 t^2}
  \le \frac{(t^2-s^2)E_s}{s^2 t^2}
  \le E_s t^2\le E_1 t^2.
\]
The same bound applies to the constant $W$ and to $t^{3/2}$ (since $(t/s)^{3/2}\le (t/s)^2$), yielding
\[
  |q(s_k)-q(t)|\le C_{\mathrm{mesh}}t^2,
  \qquad C_{\mathrm{mesh}}:=E_1(\mu,\nu)+\tfrac12 E_1(\mu,\mu)+\tfrac12 E_1(\nu,\nu)+W+|a|.
\]
Rounding any vanishing sequence $t_m\downarrow0$ to $s_{k_m}$ and passing to a strictly increasing subsequence of indices proves that $(q(s_n))_{n\ge0}$ has the exact same cluster set as $q(t)$ ($t\downarrow0$), completing the proof of Theorem~\ref{th:obstruction}(2).

\subsection{Finite-round kernel normalization and finite-sum approximation}
To prove Theorem~\ref{th:cauchy}, we first establish a self-contained $O(1/n)$ dual convergence rate for alternating Sinkhorn kernel normalizations on an arbitrary compact metric probability space, and then discretize all integrals to finite sums.

\begin{lemma}[Sinkhorn iteration rate on compact metric spaces]\label{lem:sinkhorn-rate}
Let $(X,\lambda)$ be a compact metric probability space, let $c:X^2\to[0,A]$ be continuous (not necessarily symmetric), fix $t>0$, and set $R=A/t$. Let $E_t$ be the entropic cost with both marginals $\lambda$. For a continuous potential $v\in C(X)$, define the alternating updates
\[
  u(x)=-\log\int_X e^{v(y)-c(x,y)/t}\dd\lambda(y),\qquad
  v^+(y)=-\log\int_X e^{u(x)-c(x,y)/t}\dd\lambda(x),
\]
the dual score $\sigma(v)=\int u\dd\lambda+\int v\dd\lambda$, the row-normalized density $P(x,y)=e^{u(x)+v(y)-c(x,y)/t}$, the column marginal $r(y)=\int P(x,y)\dd\lambda(x)=e^{v(y)-v^+(y)}$, and the column defect $d(v)=\int |1-r|\dd\lambda$. Then:
\begin{enumerate}
  \item $\operatorname{osc}(u)\le R$, $\operatorname{osc}(v^+)\le R$, and $d(v)^2\le 4\big(\sigma(v^+)-\sigma(v)\big)$.
  \item Whenever $\operatorname{osc}(v)\le R$, $0\le E_t/t-\sigma(v)\le 2R\,d(v)$.
  \item Starting from $v_0\equiv0$ and setting $v_{n+1}=v_n^+$, for $N(t)=\lceil t^{-4}\rceil$ we have
  \[
    0\le E_t-t\sigma(v_{N(t)})\le 16 A^2 t^3.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Comparing $c(x,y)\in[0,A]$ at any two points gives $\operatorname{osc}(u)\le R$ and $\operatorname{osc}(v^+)\le R$. Since $\int r\dd\lambda=1$, integrating the scalar inequality $z|1-e^s|\le e^s-1-s+\frac12 z^2(1+e^s)$ at $s=\log r=v-v^+$ and $z=d(v)/2$ gives $d(v)^2/2\le \int(v^+-v)\dd\lambda+d(v)^2/4$, i.e., $d(v)^2\le 4(\sigma(v^+)-\sigma(v))$ because the next row update from $v^+$ also has nonnegative gain (by Jensen's inequality).

(2) Weak duality gives $\sigma(v)\le E_t/t$. For any $w\in C(X)$ with row update $u_w$, integrating $e^z\ge 1+z$ with $z=(u_w(x)-u(x))+(w(y)-v(y))$ against the row-normalized measure $P(x,y)\dd\lambda(y)$ (where $P(x,y)e^z$ has row integral $1$) gives $\sigma(w)-\sigma(v)\le \int(w-v)(1-r)\dd\lambda$; subtracting a constant from $w-v$ yields $\sigma(w)-\sigma(v)\le 2R\,d(v)$ whenever $\operatorname{osc}(v),\operatorname{osc}(w)\le R$. Applying one complete normalization $w\mapsto w^+$ to an arbitrary near-maximizer of $\sigma$ increases $\sigma$ while ensuring $\operatorname{osc}(w)\le R$; thus we may choose $w\in C(X)$ with $\operatorname{osc}(w)\le R$ arbitrarily close to $\sup\sigma$, so that $d(w)$ is arbitrarily small by (1). Form the column-exact plan $Q(x,y)=P_w(x,y)/r_w(y)$ with row error $e(x)=1-\int Q(x,y)\dd\lambda(y)$. Since $e^{-2R}\le Q\le e^{2R}$, we have $|e(x)|\le e^{2R}d(w)$. Taking $d(w)$ small enough that $e^{2R}d(w)\le\delta<e^{-2R}$, the plan $Q+e(x)$ is strictly positive with both marginals equal to $\lambda$ (as $\int e\dd\lambda=0$), and its relative entropy against $Q$ is at most $\iint e(x)^2/Q\le\delta$ (using $\log z\le z-1$). This yields $E_t/t\le \int u_w\dd\lambda+\int w^+\dd\lambda+\delta\le \sigma(w^+)+\delta$ after one further nonnegative row gain. Combining with the tangent bound $\sigma(w^+)-\sigma(v)\le 2R\,d(v)$ and letting $\delta\downarrow0$ proves (2).

(3) Put $A_0=16R^2$ and $x_n=E_t/t-\sigma(v_n)\ge0$. By (1)--(2), $x_n^2\le 4R^2 d(v_n)^2\le A_0(x_n-x_{n+1})$. We prove $nx_n\le A_0$ by induction on $n\ge0$ (trivial at $n=0$). If $nx_n\le A_0$, then
\[
  (n+1)x_n x_{n+1}\le A_0 x_{n+1}+x_n x_{n+1}\le A_0 x_{n+1}+x_n^2\le A_0 x_n,
\]
using $x_{n+1}\le x_n$ and $x_n^2\le A_0(x_n-x_{n+1})$. Dividing by $x_n$ when $x_n>0$ gives $(n+1)x_{n+1}\le A_0$, while if $x_n=0$ then monotonicity gives $x_{n+1}=0$. Multiplying by $t$ and setting $n=N(t)=\lceil t^{-4}\rceil$ gives $E_t-t\sigma(v_{N(t)})\le 16A^2 t^3$.
\end{proof}

Apply the same $N(t)$-round alternating normalization (with $\nu$ in the row integral and $\mu$ in the column integral, plus one final row update) to the cross cost $E_t(\mu,\nu)$ and the two self-costs $E_t(\mu,\mu)$ and $E_t(\nu,\nu)$ on $K=\overline\Omega\cup\overline\Lambda$ (diameter $d_K$, so $A=d_K^2$), and subtract half of each self value. Pulling the cross iterates back to $\overline\Omega$ via $(x,y)\mapsto(x,T(y))$ shows that Lemma~\ref{lem:sinkhorn-rate}(3) applies identically to $E_t(\mu,\nu)$ (as symmetry of $c$ is not required). Because each of the three continuous cost errors lies one-sidedly in $[0,16d_K^4 t^3]$, their debiased combination $J_0(t)$ satisfies $|S_t(\mu,\nu)-J_0(t)|\le 16d_K^4 t^3$.

Now replace every integral by a finite sum. Admissible finite partitions $P_t:K\to K$ with $\sup_{x\in K}|P_t(x)-x|\le\rho_t=t^3/(4N(t)+1)$ always exist (for instance, by covering the compact set $K$ with finitely many balls of radius $\rho_t$ centered in $K$ and assigning each $x\in K$ measurably to the center of the first ball containing it). Conversely, for \emph{any} admissible $P_t$ with finite range $\{x_1,\dots,x_M\}$ and exact cell weights $p_i=\mu(P_t^{-1}\{x_i\})$, $r_j=\nu(P_t^{-1}\{x_j\})$, initialize $v^{(0)}\equiv0$ and for $0\le n<N(t)$ define
\[
  u_i^{(n+1)}=-\log\sum_{j=1}^M r_j\,e^{v_j^{(n)}-|x_i-x_j|^2/t},\qquad
  v_j^{(n+1)}=-\log\sum_{i=1}^M p_i\,e^{u_i^{(n+1)}-|x_i-x_j|^2/t},
\]
followed by one final row update $u_i^{(N(t)+1)}$ and the dual score $F_t(p,r)=t\big(\sum_i p_i u_i^{(N(t)+1)}+\sum_j r_j v_j^{(N(t))}\big)$; set $J(t)=F_t(p,r)-\frac12 F_t(p,p)-\frac12 F_t(r,r)$. Replacing each continuous integral by its cell sum replaces $|x-y|^2$ by $|P_t(x)-P_t(y)|^2$, altering the cost by at most $\delta=4d_K\rho_t$. Each logarithmic normalization step increases the uniform potential discrepancy by at most $\delta/t$, so after $N(t)$ rounds and the final row update, each of the three rescaled dual values changes by at most $(4N(t)+1)\delta=4d_K t^3$. Combining the three terms (weights $1,-1/2,-1/2$) with $|S_t-J_0(t)|\le 16d_K^4 t^3$ yields the uniform finite-sum error bound \eqref{eq:grid-error}:
\[
  |S_t(\mu,\nu)-J(t)|\le(16d_K^4+8d_K)t^3\qquad(t>0).
\]

\subsection{Discrete Cauchy criterion and oscillation recovery}
\begin{proof}[Proof of Theorem~\ref{th:cauchy}]
Write $H=16d_K^4+8d_K$ and $r(t)=(J(t)-W-at^{3/2})/t^2$, so that $|r(t)-q(t)|\le Ht$ by \eqref{eq:grid-error}. On the mesh $s_n=(n+1)^{-1/4}$, let $j(n)=256n+255$, so that $s_{j(n)}=s_n/4$ and $s_{j(j(n))}=s_n/16$. Setting $r_n=r(s_n)$, direct substitution cancels both $W$ and $a$ in $Z_n$ and yields the exact identity
\[
  15 Z_n=32 r_n-18 r_{j(n)}+r_{j(j(n))}.
\]
Clearly, if $q(t)\to b$ then $r_n\to b$ and $Z_n\to b$. Conversely, suppose $(Z_n)$ is Cauchy, hence convergent to some $b\in\R$. Given $\eta>0$, pick $m$ so that $|Z_n-b|\le\eta$ for all $n\ge m$. Because $(r_n)$ is bounded and $j(n)\ge n$, the tail supremum $R_m=\sup_{n\ge m}|r_n-b|$ is finite and satisfies
\[
  32|r_n-b|\le 15|Z_n-b|+18|r_{j(n)}-b|+|r_{j(j(n))}-b|\le 15\eta+19 R_m
  \qquad(n\ge m).
\]
Taking the supremum over $n\ge m$ gives $13 R_m\le 15\eta$, whence $r_n\to b$. Since $|r_n-q(s_n)|\le H s_n\to0$, Theorem~\ref{th:obstruction}(2) forces $q(t)\to b$ as $t\downarrow0$, proving (1).

For (2), substituting $J(t)=W+at^{3/2}+r(t)t^2$ into $W_J(t)=(8J(t)-J(4t))/7$ and $A_J(t)=(J(4t)-J(t))/(7t^{3/2})$ gives $W_J(t)-W=O(t^2)$ and $A_J(t)-a=O(\sqrt t)$, and hence
\[
  B_J(t)=\frac{J(t)-W_J(t^3)-A_J(t^3)t^{3/2}}{t^2}
  =r(t)+\frac{t}{7}\Big[(1-8t^3)r(t^3)+16(t^3-1)r(4t^3)\Big]
  =q(t)+O(t).
\]
Consequently, $S_t-W_2^2=L_\partial t^{3/2}+B_J(t)t^2+O(t^3)$ as $t\downarrow0$, and the subsequential limits of $(B_J(s_n))$ coincide identically with those of $(q(s_n))$, and therefore with the entire cluster interval of $q(\e)$ by Theorem~\ref{th:obstruction}(2). In particular, for the radial counterexample of Section~\ref{sec:counterexample}, $(Z_n)$ fails the Cauchy condition while $(B_J(s_n))$ has cluster set $[b_*-a_{\mathrm{osc}},b_*+a_{\mathrm{osc}}]$.
\end{proof}

\section{Cancellation, the third-order coefficient, and extrapolation}\label{sec:sign}

\begin{corollary}\label{cor:sign}
Even when all four endpoint densities equal $1$, the bias $S_\e-W_2^2$ can have either strict sign for all sufficiently small $\e$. Moreover, there exist non-translate smooth pairs for which $S_\e-W_2^2=O(\e^{5/2})$.
\end{corollary}
\begin{proof}
Take $X(s)=s$ and define $Y$ by $Y(0)=0$ and $Y'(s)=k(s)^{-2}$, where $k(s)=1-4as(1-s)$ with $0<a<1$. Then $u\equiv1$ and $v=k^2$ both equal $1$ at $s=0,1$, and \eqref{eq:B} evaluates to
\begin{equation}\label{eq:sign}
  B=\tfrac1{16}\int_0^1(\tfrac43-2k^2)k'^2\dd s
   =\frac{a^2}3\left(-\frac23+\frac{8a}5-\frac{16a^2}{35}\right),
\end{equation}
as seen by substituting $t=2s-1$ ($k=1-a+at^2$, $k'=4at$). Evaluating at $a=1/4$ and $a=3/4$ gives $B=-31/5040<0$ and $B=29/560>0$, respectively. At the unique intermediate root $a_*=(21-\sqrt{231})/12\in(0,1)$, both the $\e^{3/2}$ and $\e^2$ coefficients vanish even though $Y'$ is nonconstant.
\end{proof}

\subsection{The third coefficient and resolution of the double zero}\label{sec:fifth}
We now resolve the behavior at $a=a_*$ by extracting the complete $\e^{5/2}$ coefficient under the same $C^2$ positive-density hypotheses as Theorem~\ref{th:interval}. Conceptually, whereas the $O(h^3)$ and $O(h^4)$ terms in $S_{h^2}-W_2^2$ required only the leading boundary profile $M_h$ and bulk skew variation, at order $O(h^5)$ both the $O(h^3)$ dual gain in the self-cost and the $O(h^3)$ constrained skew energy localize in boundary strips of width $h$ and reduce to two decoupled half-line Hilbert-space variational problems.

Throughout this subsection, derivatives inside endpoint sums in physical coordinates refer to the indicated density's own interval. For each such density $a_0$, define
\[
  \mathcal T(a_0)=\sum_{\mathrm{ends}}
  \left[C_2 a_0''+D\big((\sqrt{a_0})'\big)^2\right],
  \qquad C_2=\int_0^\infty s^2\log m(s)\dd s,
\]
and recall $\rho$ and $p$ from \eqref{eq:coords}. The constants $D$ and $E$ defined below are local to this subsection.

\begin{theorem}[Third-order interval coefficient]\label{th:fifth}
Under the hypotheses of Theorem~\ref{th:interval}, the remainder in \eqref{eq:main} refines to $h^5 T_5+o(h^5)$, where
\begin{equation}\label{eq:third}
  T_5=\mathcal T(\rho)-\tfrac12\mathcal T(f)-\tfrac12\mathcal T(g)
                 +E\sum_{\mathrm{ends}}\rho(p')^2.
\end{equation}
Whenever the endpoint traces match ($u(e)=v(e)$ for $e\in\{0,1\}$), this simplifies to
\begin{equation}\label{eq:matched}
  T_5=\mathcal K\sum_{e\in\{0,1\}} u(e)\big(u'(e)-v'(e)\big)^2,\qquad
  \mathcal K=-C_2/2-D/16+E/4<-10^{-3}.
\end{equation}
In particular, at the double-vanishing root $a_*=(21-\sqrt{231})/12$ of Corollary~\ref{cor:sign},
\[
  S_\e-W_2^2=128a_*^2\mathcal K\,\e^{5/2}+o(\e^{5/2}),
\]
which is strictly negative for all sufficiently small $\e$. Only the strict inequality $\mathcal K<-10^{-3}$ relies on the rational certificates of Appendix~\ref{sec:cert}--\ref{sec:sign-cert}.
\end{theorem}

\paragraph{Two half-line variational problems.}
Let $P(s,t)=m(s)G(s-t)m(t)$ denote both the half-line kernel and its integral operator on $L^2(\R_+)$, and set $\ell=\log m$. By Gaussian positive semidefiniteness and unit marginals, $0\le P\le I$ as a bounded self-adjoint operator on $L^2(\R_+)$. Write $r=s-t$ and define
\[
  j(s)=\int_0^\infty rP(s,t)\dd t=\frac{\ell'(s)}{2},\qquad
  R(r)=\frac{r^4}{12}-\frac{H(r)^2}{2},\qquad H(r)=\frac{r^3}{3}-\frac{r}{2}.
\]
For any even polynomial $U$, define its half-line moment defect by
\[
  J_U=\int_0^\infty\left[\int_0^\infty U(s-t)P(s,t)\dd t
                   -\int_\R U(r)G(r)\dd r\right]\dd s,\qquad J_2=J_{r^2}.
\]
The integrand decays exponentially in $s$ by the split in \eqref{eq:moment-bound}. In fact $J_2=-C$: by symmetry, \eqref{eq:virial}, $\int_0^\infty(s-t)G(s-t)\dd t=-G(s)/2$, and exponential decay (which justifies exchanging the weighted integrals),
\[
  \iint_{\R_+^2}(s-t)^2(P-G)\dd s\dd t
  =\int_0^\infty s\big(\ell'(s)+G(s)\big)\dd s
  =-C+\frac{1}{2\sqrt\pi},
\]
while the missing part of the full second moment integrates to $\int_0^\infty r^3G(r)\dd r=1/(2\sqrt\pi)$. For the symmetric self-cost problem, define
\[
  D_+=\langle j,(I+P)^{-1}j\rangle,\qquad D=\frac{J_2}{2}+D_+.
\]

For the skew problem, work in the Hilbert space $L^2_{\mathrm{anti}}(P)$ of antisymmetric functions on $\R_+^2$ with norm $\|F\|_P^2=\iint_{\R_+^2}F^2P$. Write $(\nabla l)(s,t)=l(s)-l(t)$, and let $\mathcal V\subset L^2_{\mathrm{anti}}(P)$ be the closed span of gradients $\nabla l$ of bounded compactly supported functions $l$ on $\R_+$. Because $H(s-t)$ itself does not belong to $L^2(P)$ on the whole quadrant, we subtract an antisymmetric reference flux $B_0$ that has zero row integrals, is absolutely integrable on strips where one variable is bounded, and satisfies $H-B_0/P\in L^2(P)$. Set
\begin{equation}\label{eq:projection}
  D_-=\tfrac12\big\|\operatorname{proj}_{\mathcal V}(H-B_0/P)\big\|_P^2,\qquad
  E=J_R+D_-.
\end{equation}
The zero-margin property of $B_0$ ensures that $\operatorname{proj}_{\mathcal V}(H-B_0/P)$ is independent of the choice of reference flux. A concrete reference compatible with \eqref{eq:stream} is obtained by fixing a smooth cutoff $\eta:\R_+\to[0,1]$ equal to $0$ on $[0,1]$ and $1$ on $[2,\infty)$, and setting
\[
  B_0(s,t)=-\partial_s\partial_t\big\{\eta(s)\eta(t)\psi(s-t)\big\},
  \qquad \psi(r)=rG(r)/12.
\]
Both row and column integrals vanish by the fundamental theorem of calculus. On $\{s,t\ge2\}$ we have $B_0=HG$, so \eqref{eq:decay} yields $H-B_0/P\in L^2(P)$ there, while Gaussian decay in $s-t$ controls the boundary strips.

\paragraph{Density of zero-margin fluxes.}
Let $\mathcal W\subset L^2_{\mathrm{anti}}(P)$ consist of ratios $B/P$ where $B$ is bounded, compactly supported, antisymmetric, and has zero row integrals almost everywhere. We claim that $\overline{\mathcal W}=\mathcal V^\perp$. The inclusion $\mathcal W\subset\mathcal V^\perp$ is immediate by integration. Conversely, suppose $F\in L^2_{\mathrm{anti}}(P)$ satisfies $F\perp\mathcal W$. Testing on each square $[0,N]^2$ against $B(s,t)=a(s)b(t)-b(s)a(t)$ for bounded mean-zero functions $a,b$ on $[0,N]$ (extended by zero) shows that after subtracting its row and column means on $[0,N]^2$, $F$ is orthogonal to all products of mean-zero functions and hence vanishes; thus $F(s,t)=l_N(s)-l_N(t)$ on $[0,N]^2$. Matching additive constants across nested squares yields $F=\nabla l$ for a locally square-integrable $l$ on $\R_+$. Truncating $l$ in amplitude converges to $F$ in $L^2(P)$ by domination by $|F|$. For bounded $l$, multiplying by a cutoff equal to $1$ on $[0,N]$ and $0$ beyond $2N$ with Lipschitz constant $2/N$ produces a cutoff-difference term in $\nabla$ whose squared $L^2(P)$ norm is $O(\|l\|_\infty^2/N)$ (using the second Gaussian moment and $\min(s,t)\le 2N$), while the remaining term converges by domination. Hence $F\in\mathcal V$, proving $\overline{\mathcal W}=\mathcal V^\perp$.

\paragraph{Self-cost to third order.}
We first refine Proposition~\ref{prop:self}. For any even polynomial $U$ and continuous $F$ on $[0,L]$, shifting to inward endpoint coordinates $hs$ and applying \eqref{eq:moment-bound} with dominated convergence yields
\begin{align}
  \iint_{[0,L]^2} F(z)J_h(z,w)U((z-w)/h)\dd z\dd w
  &=\int_0^L F\dd z\int_\R UG\dd r
        +hJ_U\sum_{\mathrm{ends}}F+o(h),\label{eq:defect}
\end{align}
where evenness of $U$ handles the right endpoint. Taking $q=\sqrt\rho$ and $b=qM_h$ as in Section~\ref{sec:self}, Taylor expansion of $\rho$ at each endpoint adds $h^3C_2\sum\rho''$ to $2\int\rho\log M_h$. For the mass defect, $C^2$ regularity gives $(q(z)-q(w))^2=\frac12(z-w)^2(q'(z)^2+q'(w)^2)+o(|z-w|^3)$ uniformly, so \eqref{eq:defect} contributes the new term $h^3(J_2/2)\sum q'^2$.

To evaluate the $O(h^3)$ dual gain $\mathcal D(\log a)-\mathcal D(\log b)$, perturb $\log b$ by $l_h$, defined near each endpoint $e$ as $h(\di q(e)/q(e))l(s)$ (with $s$ the scaled inward distance and $l$ bounded, compactly supported), and summed over both ends. For any trial $v$ write $vK_hv-\rho=vR_v$. In inward coordinates, the unperturbed row error divided by $h$ is bounded by $O(h+e^{-cs})$ on $[0,L/(2h)]$ and converges in $L^2(\dd s)$ (extended by zero on each half) to $-q(e)\di q(e)j(s)$ by first-order expansion of $q(w)$, while the perturbed row error divided by $h$ converges in $L^2(\dd s)$ to
\[
  q(e)\di q(e)\big[(I+P)l-j\big](s),
\]
because the $O(h)$ bulk part of the residual has vanishing $L^2$ norm on $[0,L/(2h)]$ and the perturbation is bounded on its compact support with a Gaussian tail outside. Expanding $\mathcal D$ to second order—where the quadratic variation comes from $-\frac12\iint bK_hb\,(l_h(z)+l_h(w))^2$—shows that the gain $\mathcal D(\log b+l_h)-\mathcal D(\log b)$ divided by $h^3$ converges to
\[
  \sum_{\mathrm{ends}} q'^2\big(2\langle j,l\rangle-\langle l,(I+P)l\rangle\big),
\]
with cubic remainder $O_l(h^4)$. By Lemma~\ref{lem:trial}, the remaining dual gain above $\log b+l_h$, divided by $h^3$, has limsup at most a constant (independent of $l$, since $|l_h|\le1$ eventually) times $\|(I+P)l-j\|_2^2$. Approximating $(I+P)^{-1}j$ in $L^2(\R_+)$ by bounded compactly supported functions yields the exact dual gain $h^3D_+\sum q'^2+o(h^3)$, establishing the self-cost third coefficient $\mathcal T(\rho)$.

\paragraph{Unconstrained part of the skew correction.}
Returning to \eqref{eq:relative} with $r=(z-w)/h$, we claim that
\begin{equation}\label{eq:free}
  \mathbb E_h[U-V^2/2]=\frac{h^2}{48}\int_0^L\rho(p')^2\dd z
                    +h^3J_R\sum_{\mathrm{ends}}\rho(p')^2+o(h^3).
\end{equation}
Expand $p$ around the midpoint $c_0=(z+w)/2$ in the triangle integral \eqref{eq:D}. Under the reflection $(a,b)\mapsto(2c_0-b,2c_0-a)$, the quadratic term of $p(a)-p(b)$ reverses sign while the linear term is invariant. By continuity of $p''$, this yields uniform expansions $D_s-(z-w)^2=p'(c_0)^2(z-w)^4/12+o(|z-w|^5)$ and $D_a=p'(c_0)(z-w)^3/3+o(|z-w|^4)$, together with $p(z)-p(w)=p'(c_0)(z-w)+o(|z-w|^2)$. Thus $U-V^2/2=h^2p'(c_0)^2R(r)$ up to an $o(h^3)$ integrated error under Gaussian domination. Replacing $a$ by $qM_h$ in $\mathbb E_h$ costs $O(h^{7/2})$ by \eqref{eq:a}, and $q(z)q(w)p'(c_0)^2$ differs from the endpoint average of $\rho(p')^2$ at $z,w$ by $o(|z-w|)$ via $C^1$ regularity. Applying \eqref{eq:defect} with $\int_\R RG=1/48$ proves \eqref{eq:free}.

\paragraph{Matching the constrained skew energy.}
We now show that the excess of \eqref{eq:relative} over \eqref{eq:free} equals $h^3D_-\sum_{\mathrm{ends}}\rho(p')^2+o(h^3)$. In inward coordinates $hs,ht$ at any endpoint $e$, we have on each fixed bounded square
\[
  hP_h(z,w)\longrightarrow\rho(e)P(s,t)\quad\text{in }L^2,\qquad
  V/h\longrightarrow\di p(e)H(s-t)\quad\text{uniformly},
\]
by \eqref{eq:a} and \eqref{eq:UV}, with $hP_h$ and $(hP_h)^{-1}$ uniformly bounded there.

For the \emph{lower bound}, subtract from $V$ the separable difference $L_h(z)-L_h(w)$, where $L_h$ is the sum of $h\di p(e)l(s)$ at the two ends for a fixed bounded compactly supported $l$, and call the result $V_0$. By the scalar entropy inequality and the fact that odd cubic terms integrate to zero under $P_h$, we get $\mathbb E_h[1-e^{-U-V_0}]=\mathbb E_h[U-V_0^2/2]+O_l(h^4)$, since $U=O(h^2r^4)$ and $e^{-U-V_0}P_h$ retains the Gaussian majorant of \eqref{eq:taylor} because the additional separable perturbation $L_h(z)-L_h(w)$ is uniformly $O_l(h)$. Subtracting \eqref{eq:free} and dividing by $h^3$, only strips intersecting the support of $l$ contribute (with integrable Gaussian tails in the other variable), and the $B_0$ term integrates to zero, giving the limiting lower bound
\[
  \sum_{\mathrm{ends}}\rho(p')^2\Big(
  \langle H-B_0/P,\nabla l\rangle_P-\tfrac12\|\nabla l\|_P^2\Big).
\]
Taking the supremum over $l$ yields the lower bound $D_-\sum_{\mathrm{ends}}\rho(p')^2$.

For the \emph{upper bound}, choose $\eta_h(z)=\eta(z/h)\eta((L-z)/h)$ in \eqref{eq:stream}. To its zero-margin density $B_h$, add at each endpoint $\rho(e)\di p(e)B(s,t)$ with $B/P\in\mathcal W$, and let $\xi$ be the resulting relative perturbation. For small $h$, these compactly supported additions fit inside $[0,L]$, maintain identically zero margins, and are $O_B(h)$ after dividing by $P_h$, so $1+\xi>0$. Expanding the entropy of $(1+\xi)P_h$ (with $\xi$ antisymmetric and $\mathbb E_h\xi^4=O_B(h^4)$) gives the upper bound
\[
  \mathbb E_h[U-V^2/2]+\tfrac12\mathbb E_h[(\xi+V)^2]+O_B(h^4).
\]
In inward coordinates, \eqref{eq:mix} gives $B_h\to-\rho(e)\di p(e)B_0(s,t)$ on fixed squares (at the right end, the sign flip of $\psi$ is absorbed into $\di p$), whence
\begin{equation}\label{eq:strong-match}
  \lim_{h\downarrow0}h^{-3}\mathbb E_h[(\xi+V)^2]
  =\sum_{\mathrm{ends}}\rho(p')^2\|H-B_0/P+B/P\|_P^2.
\end{equation}
Indeed, on any strip of scaled width $N$, the local limit extends to all values of the other variable by polynomial bounds on $\xi/h,V/h$ and Gaussian domination, while overlaps between opposite-end strips are exponentially small. Choosing $N>2$ larger than the support of $B$, the proof of \eqref{eq:match} bounds the off-strip contribution by
\[
  O(h)+O\!\left(h^{-1}\int_{\delta(z)>Nh}|a(z)-q(z)|^2\dd z\right)
  \le O(h)+O(e^{-cN}),
\]
using $\|a-qM_h\|_2^2=O(h^3)$ and \eqref{eq:decay}. Sending $h\downarrow0$ and then $N\to\infty$ proves \eqref{eq:strong-match}. Taking the infimum over $B/P\in\mathcal W$ and invoking $\overline{\mathcal W}=\mathcal V^\perp$ matches the lower bound.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:fifth}]
Combining the third-order self-costs of $f,g,\rho$ with the skew correction and multiplying by $h^2$ yields \eqref{eq:third}. When $u(e)=v(e)$ at an endpoint, let $w_0=\sqrt{uv}$. Converting physical derivatives to quantile derivatives gives $\rho''=w_0(uv)''/2$ and $((\sqrt\rho)')^2=w_0(w_0')^2/4$ (with $u^2,v^2$ for the self-terms). At a matched trace $u=v$, we have $w_0'=(u'+v')/2$ and physical $p'=(v'-u')/2$; direct algebraic subtraction yields \eqref{eq:matched}, whose strict bound $\mathcal K<-10^{-3}$ is certified in Appendix~\ref{sec:sign-cert}. For the family \eqref{eq:sign} of Corollary~\ref{cor:sign}, both endpoints have $u=v=1$ and $(u'-v')^2=64a^2$, giving $128a_*^2\mathcal K$.
\end{proof}

\subsection{Population-level Richardson extrapolation}
For a fixed geometric step $r>1$, define the Richardson operator $(\mathcal R_\alpha S)_\e=(r^\alpha S_\e-S_{r\e})/(r^\alpha-1)$, which preserves constants and eliminates the power $\e^\alpha$. Under the hypotheses of Theorem~\ref{th:surface}, $\mathcal R_{3/2}S$ reduces the error to $O(\e^2)$; on intervals under Theorem~\ref{th:interval}, the three-scale combination $\mathcal R_2\mathcal R_{3/2}S$ achieves $O(\e^{5/2})$, and Theorem~\ref{th:fifth} further shows that the four-scale combination $\mathcal R_{5/2}\mathcal R_2\mathcal R_{3/2}S$ achieves $o(\e^{5/2})$. By contrast, applying $\mathcal R_2$ alone—as appropriate in the finite-Fisher regime \cite[\S4]{Chizat} 
—merely multiplies a nonzero $\e^{3/2}$ boundary bias by $(r^2-r^{3/2})/(r^2-1)$ rather than removing it. These statements concern exact population values without sampling or discretization error.

\section{Sharp interior regularity threshold}\label{sec:rough}

We now relax the $C^2$ assumption on the interval densities and ask how much interior regularity is strictly necessary to separate the $\e^{3/2}$ boundary layer from interior oscillations. Keep the compact-interval setting of Section~\ref{sec:main}, but assume only that $f,g$ are continuous and strictly positive on their respective closed intervals. For a function $q$ on a compact interval $I$, measure its interior oscillation at scale $h$ by the Gaussian increment energy
\begin{equation}\label{eq:increment}
  Q_h(q)=\iint_{I^2}h^{-1}G((x-y)/h)|q(x)-q(y)|^2\dd x\dd y,
\end{equation}
which intentionally ignores the jump to zero outside $I$. Call the asymptotic relation
\begin{equation}\label{eq:endpoint}
  S_{h^2}-W_2^2=-CAh^3+o(h^3)
\end{equation}
the \emph{endpoint law}, with $A$ as in \eqref{eq:main}.

\begin{theorem}[Increment criterion and sharp H\"older threshold]\label{th:rough}
Assume $f,g$ are continuous and strictly positive on their respective compact intervals.
\begin{enumerate}
  \item If $Q_h(\sqrt f)+Q_h(\sqrt g)=o(h)$, then the endpoint law \eqref{eq:endpoint} holds. Conversely, for any fixed dilation factor $a>1$ and $\nu=(a^2\mathrm{id})_\#\mu$, the endpoint law holds if and only if $Q_h(\sqrt f)=o(h)$.
  \item If $f,g\in C^{0,\beta}$ on their closed intervals for some $0<\beta\le1$, then
  \begin{equation}\label{eq:holder}
    S_{h^2}-W_2^2+CAh^3=O(h^{2+2\beta}).
  \end{equation}
  Moreover, for every $0<\beta\le1$ and every fixed $a>1$, there exists a positive $C^{0,\beta}$ density $f$ such that for $\nu=(a^2\mathrm{id})_\#\mu$, the left-hand side of \eqref{eq:holder} is not $o(h^{2+2\beta})$. In particular, the endpoint law holds across all positive $C^{0,\beta}$ densities if and only if $\beta>1/2$.
\end{enumerate}
\end{theorem}

As an immediate corollary, finite intrinsic $H^{1/2}$ seminorm of $\sqrt f$ and $\sqrt g$ suffices for \eqref{eq:endpoint}: in $Q_h(q)/h$, the kernel multiplying $|q(x)-q(y)|^2/|x-y|^2$ is $r^2G(r)$ with $r=(x-y)/h$, so dominated convergence yields $Q_h(q)=o(h)$. Note also that necessity requires a non-degenerate comparison such as a dilation, because two identical rough measures always have identically zero bias.

\begin{proof}
\emph{Two-sided sandwich for the self-cost.} For a positive continuous density $\rho$ on $[0,L]$, write $q=\sqrt\rho$ and take $b=qM_h$ and $J_h$ as in Section~\ref{sec:self}. We claim that there exist constants $c_0,c_1,c>0$ such that
\begin{equation}\label{eq:sandwich}
  c_0 Q_h(q)-O(e^{-c/h})\le
  F_h(\rho,\rho)-2\int_0^L\rho\log M_h\dd z
  \le c_1Q_h(q)+O(e^{-c/h}).
\end{equation}
Indeed, by \eqref{eq:row}, the trial mass defect $1-\langle b,K_h b\rangle$ equals $\frac12\iint J_h(z,w)(q(z)-q(w))^2\dd z\dd w+O(e^{-c/h})$, and $J_h$ is uniformly comparable to $K_h$. Meanwhile, the dual gain above $b$ is nonnegative and bounded by $O(\norm{R_b}_2^2)$ (Lemma~\ref{lem:trial}); applying Cauchy--Schwarz row by row in $J_h$ gives
\[
  |bK_hb-\rho|^2(z)\lesssim
  \int_0^L J_h(z,w)|q(w)-q(z)|^2\dd w+O(e^{-c/h}),
\]
which integrates to $O(Q_h(q))+O(e^{-c/h})$, proving \eqref{eq:sandwich}. By dominated convergence and the absolute moments of $\log m$, the logarithmic boundary integral satisfies
\begin{equation}\label{eq:trace}
  2\int_0^L\rho\log M_h\dd z=2Ch\big(\rho(0)+\rho(L)\big)+o(h),
\end{equation}
with the remainder sharpening to $O(h^{1+\beta})$ whenever $\rho\in C^{0,\beta}$.

\emph{Cross-term control.} In the geometric-mean coordinate \eqref{eq:coords}, $Z$ and its inverse remain bi-Lipschitz $C^1$ maps and $p$ is continuous. We claim that for some fixed $b_0>0$,
\begin{equation}\label{eq:roughskew}
  |F_h(\mu,\nu)-F_h(\rho,\rho)|\lesssim Q_{b_0h}(p).
\end{equation}
In \eqref{eq:relative}, omit the separable correction and put $W=(D-(z-w)^2)/h^2$, whose symmetric part is $U$. Let $I_{zw}$ be the interval between $z$ and $w$, and define $J(z,w)=\iint_{I_{zw}^2}|p(t)-p(u)|^2\dd t\dd u$. From \eqref{eq:D}, boundedness of $p$, $\cosh s-1\lesssim s^2$, and Cauchy--Schwarz on the triangle, we have
\[
  0\le U\lesssim h^{-2}J(z,w),\qquad
  W^2\lesssim r^2 h^{-2}J(z,w),\qquad r=(z-w)/h.
\]
Testing $P_h$ gives the upper bound $\mathbb E_h U$, while the scalar entropy inequality gives the lower bound $\mathbb E_h[1-e^{-W}]\ge \mathbb E_h U-O(\mathbb E_h[W^2(1+e^{-W})])$, where both $P_h$ and $e^{-W}P_h$ obey the Gaussian majorant of \eqref{eq:taylor}. Hence the absolute difference is bounded by a constant times
\[
  h^{-2}\int_{\R}(1+r^2)e^{-cr^2}
     \int_{z,z-hr\in[0,L]} J(z,z-hr)\dd z\dd r.
\]
For fixed $t,u,r$, the set of $z$ for which $t,u\in I_{z,z-hr}$ has length at most $h|r|$ and is empty whenever $|r|<|t-u|/h$. Exchanging the order of integration and using $\int_{|r|\ge v}|r|(1+r^2)e^{-cr^2}\dd r\lesssim e^{-c'v^2}$ yields \eqref{eq:roughskew}.

Because both properties $Q_h(q)=o(h)$ and $Q_h(q)=O(h^{2\beta})$ are preserved under Lipschitz post-composition, bi-Lipschitz coordinate changes (up to a fixed bandwidth factor), and addition, they transfer via \eqref{eq:coords} from $\sqrt f,\sqrt g$ to $\sqrt\rho,p$. Since $1+\beta\ge 2\beta$ for $\beta\in(0,1]$, combining \eqref{eq:sandwich}--\eqref{eq:roughskew} establishes sufficiency and \eqref{eq:holder}.

\emph{Necessity via dilation inversion.} Write $F(h)=F_h(\mu,\mu)$ and $D_*(h)=F(h)-2Ch\sum_e u(e)$, so $D_*(h)\to0$ by \eqref{eq:sandwich}--\eqref{eq:trace}. For $\nu=(a^2\mathrm{id})_\#\mu$ ($a>1$), we have $A=(1-1/a)^2\sum_e u(e)$. In source coordinates, $(x-a^2y)^2$ differs from $a^2(x-y)^2$ by a separable function, so the centered cross-cost equals $F(h/a)$ while the target self-cost equals $F(h/a^2)$ (using $\Ent(g)=\Ent(f)-2\log a$). Therefore, the rescaled bias becomes an exact discrete second difference along the geometric scale orbit $\{h/a^j\}$:
\begin{align}
  R(h)&:=h^{-2}\big(S_{h^2}-W_2^2+CAh^3\big)\notag\\
  &=D_*(h/a)-\tfrac12 D_*(h)-\tfrac12D_*(h/a^2).
  \label{eq:second-difference}
\end{align}
For any $\gamma>0$, if $R(h)=O(h^\gamma)$, then the series $\sum_{j\ge0}(j+1)|R(h/a^j)|$ converges geometrically. Since $D_*(h/a^j)$ and its first differences vanish as $j\to\infty$ and the second differences of $D_*(h/a^j)$ equal $-2R(h/a^j)$, summing twice from infinity is justified by absolute convergence and yields
\[
  D_*(h)=-2\sum_{j\ge0}(j+1)R(h/a^j),
\]
together with the quantitative bound
\[
  |D_*(h)|\le\frac{2h^\gamma}{(1-a^{-\gamma})^2}
             \sup_{0<t\le h}\frac{|R(t)|}{t^\gamma}.
\]
In particular, $R(h)=o(h^\gamma)$ implies $D_*(h)=o(h^\gamma)$. Taking $\gamma=1$ and invoking the lower bound of \eqref{eq:sandwich} together with \eqref{eq:trace} yields necessity of $Q_h(\sqrt f)=o(h)$.

\emph{Sharpness for all $0<\beta\le1$.} Fix $0<\beta<1$. On $[0,1]$, define the lacunary square-root density
\[
  q(x)=c_\beta\left(B_0+\sin^2(\pi x)
              \sum_{j\ge1}2^{-j\beta}\cos(2\pi\,2^j x)\right),
  \qquad B_0>\sum_{j\ge1}2^{-j\beta},
\]
with $c_\beta>0$ chosen so that $f=q^2$ integrates to $1$. Splitting the series at $2^j|t|=1$ shows that $q$ is periodic and belongs to $C^{0,\beta}([0,1])$, while the factor $\sin^2(\pi x)$ forces vanishing endpoint derivatives. Because the side frequencies $2^j\pm1$ are odd, the Fourier coefficient at $2^n$ ($n\ge1$) is exactly $c_\beta 2^{-n\beta}/4$.

At scale $h_n=2^{-n}$, replacing the truncated Gaussian in $Q_{h_n}(q)$ by its periodization adds at most $O(h_n^{1+2\beta})$ (for each displacement $t$, the lost interval has length at most $\min(1,|t|)$ and $|q(x+t)-q(x)|^2=O(|t|^{2\beta})$). By Parseval's identity, the periodized integral equals
\[
  2\sum_{k\in\mathbb Z}(1-e^{-\pi^2 k^2h_n^2})|\widehat q(k)|^2
  \gtrsim h_n^{2\beta},
\]
whence $Q_{h_n}(q)\gtrsim h_n^{2\beta}$. Since $1+\beta>2\beta$, \eqref{eq:sandwich}--\eqref{eq:trace} give $D_*(h_n)\gtrsim h_n^{2\beta}$ for large $n$. Applying the dilation inversion with $\gamma=2\beta$ rules out $R(h)=o(h^{2\beta})$ for every $a>1$—including at the critical exponent $\beta=1/2$. Finally, for $\beta=1$, taking $f(x)=1+\frac12\cos(2\pi x)$ on $[0,1]$ (whose endpoint derivatives vanish) gives $D_*(h)=h^2\FI_{\mathrm{int}}(f)/16+O(h^3)$ by \eqref{eq:self}, so \eqref{eq:second-difference} yields $R(h)/h^2\to-(1-a^{-2})^2\FI_{\mathrm{int}}(f)/32<0$.
\end{proof}

\section{Numerical verification and open questions}\label{sec:num}

The numerical experiments reported below are exploratory double-precision diagnostics, separate from the rigorous rational certificates in Appendix~\ref{sec:cert}--\ref{sec:sign-cert}. All algorithms, CSV tables, cutoff checks, Lean~4 auxiliary checks (\texttt{BoundaryChecks.lean}), and certificate programs (\texttt{certify.py}, \texttt{sign.py}, and \texttt{trial.txt}) are included in the accompanying ancillary files (\texttt{anc/}). None of the floating-point transport diagnostics below provide a certified continuum error bound.

\paragraph{Half-line profile and one-dimensional transport.}
Prescribing $m\equiv1$ beyond a cutoff $R$, integrating the tail analytically, and solving $Km+\mathrm{tail}=1/m$ by Newton's method with composite Gauss--Legendre quadrature ($k$ nodes per unit panel on $[0,R]$) yields at $(R,k)=(18,12)$:
\[
  C\simeq 0.1758260022,\qquad C_1\simeq 0.0431464981,
\]
agreeing to all quoted digits with $(R,k)=(14,10)$. Evaluating the reciprocal convolution at $s=0$ yields $1.6487212707$ (consistent with $\sqrt e$) as an independent check, and a two-ended finite-interval iteration on $[0,32]$ without tail gives $m(0)^2\simeq 2.7182818285$.

For one-dimensional transport we fix $X(s)=s$ and test five targets:
\[
  4s,\qquad 4s-\tfrac32 s^2,\qquad s+\tfrac12s^2,\qquad
  Y_{1/4},\qquad Y_{3/4},
\]
where $Y_a$ is the family of Corollary~\ref{cor:sign}. For $Y=4s-\frac32 s^2$, Theorem~\ref{th:interval} gives $A=1/4$ and $B=9C_1/64-3/2048\simeq 0.004603$. Define the rescaled diagnostics
\[
  L_h=(W_2^2-S_{h^2})/h^3,\qquad
  B_h^{\mathrm{obs}}=(CA-L_h)/h,
\]
whose theoretical limits are $CA$ and $B$, respectively (Figures~\ref{fig:profile} and~\ref{fig:convergence}).

\begin{figure}[htbp]
\centering\includegraphics[width=.98\linewidth]{figures/convergence.pdf}
\caption{Left: $L_h=(W_2^2-S_{h^2})/h^3$ for $Y=4s-3s^2/2$ on two fixed grids and a scale-refined grid. Right: $B_h^{\mathrm{obs}}=(CA-L_h)/h$ for that target and two endpoint-matched targets ($Y_{1/4},Y_{3/4}$). Dashed lines indicate the theoretical limits of Theorem~\ref{th:interval}. Noise $h$ decreases from right to left.}
\label{fig:convergence}
\end{figure}

Our refined discretizations use $\lceil D/(2h)\rceil$ equal panels in quantile space ($D=4,4,2,2,16$, respectively) with six or ten Gauss nodes per panel (ten in the refined curves). Subtracting unregularized potentials, truncating at transport gap $>(7.5h)^2$, and eliminating row variables produces a column Newton iteration whose Jacobian is a weighted sum of row covariances. Cross-checking at $h=1/4$ on a 60-node grid (cutoff $(9h)^2$) against untruncated alternating scaling in physical coordinates gives absolute bias discrepancies below $6\cdot 10^{-15}$ for both $4s-\frac32s^2$ and $Y_{3/4}$. Importantly, discrete marginal residuals do not guarantee continuum accuracy: for $Y=4s-\frac32s^2$ at $h=0.0125$, a 192-node rule achieves relative marginal error below $4\cdot 10^{-15}$ yet returns the wrong sign $L_h=-1.486$, whereas refining to $1536$ nodes yields $0.043905$ against the predicted limit $0.043957$.

We also test two nonconstant densities, $X=s+s^2/2$ and $Y=2s-s^2/2$, via a dense two-potential Newton solver, where $A=2(1-1/\sqrt2)^2$ and $B=5C_1/4-5/384\simeq 0.04091$. As $h$ halves from $0.1$ to $0.0125$, $B_h^{\mathrm{obs}}$ progresses through $0.03885$, $0.03989$, $0.04041$, and $0.04066$.

\paragraph{The double-vanishing root.}
Evaluating the finite-interval analogue of \eqref{eq:projection} on intervals of lengths $16,24,32,40$ (solving the normal equation $(I-P)l=\int P(s,t)H(s-t)\dd t$ with zero mean and halving the two-ended energies) yields $\mathcal K\simeq -0.00405078$ and $128a_*^2\mathcal K\simeq -0.121182$. Independently, our transport solver at $a=a_*$ produces:
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$h$ & $.1$ & $.05$ & $.025$ & $.0125$ & $.00625$ & $.003125$\\
\midrule
$(S_{h^2}-W_2^2)/h^5$ & $-.12778$ & $-.12794$ & $-.12579$ &
$-.12386$ & $-.12262$ & $-.12193$\\
\bottomrule
\end{tabular}
\end{center}
Increasing from eight to ten Gauss nodes per panel alters these ratios by less than $4\cdot 10^{-9}$. While the strict negative sign in Theorem~\ref{th:fifth} is certified separately in Appendix~\ref{sec:sign-cert}, the decimal estimates of $\mathcal K$ and the transport ratios above are exploratory.

\paragraph{Two-dimensional test: unit disk to equal-area ellipse.}
Let $D\subset\R^2$ be the unit disk and $M=\operatorname{diag}(2,1/2)$, with uniform densities $1/\pi$ on $D$ and $MD$ (so $W_2^2=5/16$). By Proposition~\ref{prop:curvature}, $\Delta_M B=0$ and
\[
  L_h=L_*+O(h^2),\qquad
  L_*=\frac C\pi\left(2\pi+|\partial(MD)|-2|\partial(M^{1/2}D)|\right)
  \simeq 0.06492594.
\]
Solving the scaling equations for $U=D,M^{1/2}D,MD$ in polar coordinates on $D$ (with quadratic forms $I_2,M,M^2$, exploiting biaxial reflection symmetry up to $31\,106$ nodes on the finest grid and achieving relative marginal error below $2.1\cdot 10^{-13}$) gives the table below and Figure~\ref{fig:ellipse}. The last three columns report $(F_h[U]-2ChP(U))/h^2$ on the fine grid, all converging to the common curvature limit $1/4-4C_1\simeq 0.077414$ predicted by Proposition~\ref{prop:curvature}.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$h$ & $L_h$ (coarse) & $L_h$ (fine) & $D$ & $M^{1/2}D$ & $MD$\\
\midrule
$0.200$ & $0.06458083$ & $0.06458087$ & $0.07360$ & $0.07205$ & $0.06705$\\
$0.100$ & $0.06480814$ & $0.06480818$ & $0.07544$ & $0.07456$ & $0.07132$\\
$0.050$ & $0.06489145$ & $0.06489151$ & $0.07641$ & $0.07594$ & $0.07409$\\
$0.025$ & $0.06491652$ & $0.06491663$ & $0.07691$ & $0.07667$ & $0.07568$\\
\bottomrule
\end{tabular}
\end{center}
At $h=0.025$, passing from eight to ten radial Gauss nodes per panel (with simultaneous angular refinement) shifts $L_h$ by $1.16\cdot 10^{-7}$, compared with a gap of $9.31\cdot 10^{-6}$ to $L_*$. These comparisons probe discretization and scaling separately and provide no certified continuum error bound.

\begin{figure}[htbp]
\centering\includegraphics[width=.98\linewidth]{figures/ellipse.pdf}
\caption{Left: the unit disk $D$, equal-area target ellipse $MD$, and intermediate cross-cost domain $M^{1/2}D$ (dashed), all with uniform density $1/\pi$. Right: $L_h$ approaching the nonzero surface prediction $L_*$ from below as $h\downarrow0$.}
\label{fig:ellipse}
\end{figure}

\paragraph{Open questions.}
While Sections~\ref{sec:nonaffine}--\ref{sec:obstruction} resolve the general non-affine $O(\e^2)$ regime under $C^1$ density and $C^3$-extendable potential regularity and establish the class-wide Lipschitz obstruction, three natural questions remain open: (i) determining the minimal local regularity threshold (between Lipschitz and $C^1$/$C^3$-potential regularity) that guarantees existence of a constant $\e^2$ coefficient for non-affine transport in dimensions $d\ge2$; (ii) identifying the leading nonvanishing term when $u(e)=v(e)$, $u'(e)=v'(e)$, and $B=0$ hold simultaneously for non-translate interval densities; and (iii) analyzing the boundary layer when the densities vanish degenerately at an endpoint or boundary (e.g., $f(x)\sim \operatorname{dist}(x,\partial\Omega)^\alpha$).

\newpage
\appendix
\section{Computer-assisted rational certificates}

\subsection{Rigorous enclosures for the half-line moments}\label{sec:cert}
\begin{proposition}[Certified half-line moments]\label{prop:certificate}
Write $C_j=\int_0^\infty s^j\log m(s)\dd s$ ($C_0=C$). Then
\[
\begin{aligned}
  0.175826002153574483&\le C   \le 0.175826002153574484,\\
  0.043146498057329643&\le C_1 \le 0.043146498057329644,\\
  0.010971035572503114&\le C_2 \le 0.010971035572503116.
\end{aligned}
\]
Moreover, the piecewise-polynomial trial $b$ stored in \texttt{trial.txt} satisfies $0.98\le b\le 1.65$, $\|e^{s/8}(m-b)\|_2<10^{-22}$, and $\|m-b\|_\infty<2.1\cdot 10^{-21}$.
\end{proposition}
\begin{proof}
We establish the analytic stability bounds and specify the finite rational checks executed by \texttt{certify.py}. Let $K$ be convolution with $G$ on $\R_+$. First, we obtain explicit a priori bounds $1/5\le m\le 10$: integrating $mKm=1$ over any unit interval $J\subset\R_+$ gives $(\int_J m)^2\le e\sqrt\pi$, so $\int_J m<5/2$; summing over unit intervals on both sides of $s$ yields $Km(s)\le (5/\sqrt\pi)\sum_{k\ge0}e^{-k^2}<5$, whence $m\ge 1/5$, and then $K1\ge 1/2$ gives $Km\ge 1/10$, so $m\le 10$.

\emph{Weighted stability.} Set $R=Kb-1/b$ and $d=b-m$, so that $Kd+d/(bm)=R$. Applying the folded exponential weight $\omega$ of Proposition~\ref{prop:m} with exponent $\alpha=1/8$, symmetrization replaces $\omega(s)/\omega(t)$ in $\langle\omega d,\omega Kd\rangle$ by $\cosh(\log\omega(s)-\log\omega(t))$. Subtracting $1$ from this kernel costs at most $(e^{1/256}-1)\|\omega d\|_2^2$ by Young's inequality (since $\int_\R G(r)\cosh(r/8)\dd r=e^{1/256}$), while the remaining quadratic form is nonnegative. Since $1/(bm)\ge 1/20$, pairing and passing to the limit via Fatou's lemma yield
\[
  \|e^{s/8}d\|_2\le 25\|e^{s/8}R\|_2.
\]
Suppose $|bKb-1|\le\rho$ on $[0,24)$ and $|R(24+x)|\le\gamma e^{-x^2}$ for $x\ge0$. Using $1/b\le2$, $e^3<21$, and $\int_0^\infty e^{x/4-2x^2}\dd x<4$, together with $d=bm(R-Kd)$ and $\|G\|_2<1$, we obtain
\begin{equation}\label{eq:cert-weight}
  \|e^{s/8}d\|_2\le W:=25(210\rho+42\gamma),\qquad
  \|d\|_\infty\le 20\big(W+\max(2\rho,\gamma)\big).
\end{equation}

\emph{Finite residual verification.} Set $Q=2^{160}$ and $E=10^{-28}$. On each of the 96 panels $[i/4,(i+1)/4)$ in local coordinate $u=8s-(2i+1)$, \texttt{trial.txt} stores the integer coefficients of $Qb_i(u)$ up to degree $26$, with $b\equiv 1$ on $[24,\infty)$. Writing $|p|_*=\sum_j|p_j|$ confirms $0.98\le b\le 1.65$.

For integral $|k|\le 192$ and $|z|\le2$, we replace $G((k+z)/8)$ by its degree-30 Taylor polynomial at $z=0$ with rounded coefficients. Cauchy's estimate on $|z|=24$ bounds the truncation remainder by $3^9(12/11)12^{-31}$. The exact coefficients are $G(k/8)T_j/(32^j j!)$, where $T_0=1$, $T_1=-k$, and $T_j=-kT_{j-1}-32(j-1)T_{j-2}$. Alternating series for $e^{-1/64}$ and Machin's formula $\pi=16\arctan(1/5)-4\arctan(1/239)$ (with rational square comparisons) certify downward roundings of the positive factors $e^{-1/64}$ and $1/\sqrt\pi$ to multiples of $1/Q$; $k^2$ rounded multiplications of the former and one of the latter incur at most $(2k^2+2)/Q$, giving a total absolute coefficient-rounding error (including final signed-coefficient roundings) of at most
\[
  Q^{-1}\left((2k^2+2)\sum_{j=0}^{30}\frac{2^j|T_j|}{32^j j!}+2^{31}\right).
\]
The verifier confirms that the combined truncation and rounding error is at most $E$.

Evaluating $Kb=\frac12+\int_0^s G+K(b-1)$ on each panel by exact polynomial integration (with $k=2(i-j)$ and $z=u-v$) incurs at most $24E$ for each integral since $|b-1|\le1$. Adding $96E$ to the largest panel coefficient norm of $bKb-1$ certifies $\rho<10^{-26}$. On the tail $[24,\infty)$, using $\int_s^\infty G\le \frac12 e^{-s^2}$ and $(24+x-t)^2\ge x^2+(24-t)^2$ for $t\le 24$ yields
\[
  \gamma=\tfrac12 e^{-24^2}+
  \tfrac14\sum_{i=0}^{95}|b_i-1|_*e^{-(24-(i+1)/4)^2}.
\]
Rounding the exponentials upward using the preceding power bounds certifies $\gamma<4.2\cdot 10^{-26}$, which via \eqref{eq:cert-weight} proves the stated $L^2$ and $L^\infty$ bounds on $m-b$.

\emph{Integration of $\log m$.} On each panel, verifying $\sum_{j\ge1}2^j|(b_i)_j|\le b_i(0)/2$ bounds $|\log(b_i(u)/b_i(0))|\le\log 2$ on $|u|\le2$, so degree-100 truncation costs at most $2^{-100}$ on $[-1,1]$. The constant term $\log b_i(0)$ is computed via $2\sum_{\ell=1,3,\ldots,63}z^\ell/\ell$ with $z=(b_i(0)-1)/(b_i(0)+1)$ ($|z|\le 1/3$, tail $\le 3/3^{65}$), while nonconstant terms come from dividing $ub_i'$ by $b_i$ as a power series rounded down to $1/Q$ (at most $2/Q$ per coefficient by induction, plus $1/Q$ upon dividing by $n$), keeping the total uniform error below $E$. Integrating exactly against $s^j$ and widening each interval by
\[
  E\,\frac{24^{j+1}}{j+1}+5W\sqrt{(2j)!\,4^{2j+1}}
\]
(using $|\log b-\log m|\le 5|d|$ and Cauchy--Schwarz over $\R_+$, with upper bounds $2,12,157$ for the three square roots) yields the certified enclosures.
\end{proof}

\subsection{Certifying the strict sign in Theorem~\ref{th:fifth}}\label{sec:sign-cert}
We now detail the second rational certificate, executed by \texttt{sign.py}, for the continuous half-line problem. Set $r=s-t$, $A=m(s)m(t)-1$, $d=r(1+2st)/6$, and
\[
  Z_{\mathrm{test}}=\iint_{\R_+^2}G(r)
        \big(AH(r)-d e^{-2st}\big)^2\dd s\dd t.
\]
We certify the four continuous inequalities
\begin{equation}\label{eq:rounded-tests}
  J_2>-.176,\qquad J_R<-.008,\qquad Z_{\mathrm{test}}<.015,\qquad
  \norm{m-1}_2<.28.
\end{equation}
These four bounds immediately force $\mathcal K<-10^{-3}$. Indeed, integrating $j=\ell'/2$ by parts against $e^{-s}$ and using $\log m\le m-1$ gives
\[
  2\langle -j,e^{-s}\rangle
  =\tfrac12-\int_0^\infty e^{-s}\ell(s)\dd s
  \ge\tfrac12-\norm{m-1}_2/\sqrt2>.3,
\]
so $0\le P\le I$ implies $D_+\ge\norm{j}_2^2/2>.02$. For $D_-$, test the explicit antisymmetric zero-margin flux
\[
  B_*(s,t)=\partial_s\partial_t
  \big[-\psi(s-t)+\psi(s)e^{-t^2}-\psi(t)e^{-s^2}\big]
  =G(r)\big(H(r)+d e^{-2st}\big),
\]
whose primitive vanishes on the axes and decays along each strip. Because $P\ge (19/20)^2 G$ by Proposition~\ref{prop:certificate}, we obtain $D_-\le \frac12\iint(PH-B_*)^2/P\le \frac12(20/19)^2 Z_{\mathrm{test}}$. Combined with $C_2>.01097$, this yields
\[
  \mathcal K<-\frac{.01097}{2}+\frac{.176}{32}
              -\frac{.02}{16}-\frac{.008}{4}
              +\frac{.015}{8}(20/19)^2<-.001.
\]

\paragraph{Reduction to $[0,24]^2$.}
For $U(r)\in\{r^2,R(r)\}$, we write
\[
  J_U=\iint_{\R_+^2}G(r)A U(r)\dd s\dd t
             -\int_0^\infty rG(r)U(r)\dd r,
\]
where the subtracted constants are $1/(2\sqrt\pi)$ and $1/(48\sqrt\pi)$, respectively (the $J_2$ enclosure below is also consistent with the exact identity $J_2=-C$ proved analytically in Section~\ref{sec:fifth}). Exact polynomial integration verifies $\|b-1\|_2^2<.078$ (giving $\norm{m-1}_2<.28$) and $|b-1|<10^{-15}$ for $s\ge16$. Since $\norm{m-b}_1\le 2\|e^{s/8}(m-b)\|_2$ and the difference integrands are bounded by $100G(r)(1+|r|^6)(|m-b|(s)+|m-b|(t))$, replacing $m$ by $b$ alters each of the three double integrals by less than $10^{-15}$. Truncating to $[0,24]^2$ costs below $10^{-9}$: terms involving $b(s)b(t)-1$ outside the square have one argument in $[0,24]$ (if $\ge16$, use $|b-1|<10^{-15}$; if $<16$, then $|r|\ge8$, where $\int_{|r|\ge8}G(r)(1+|r|^6)\dd r<10^{-19}$), while the residual $d^2G(s+t)$ tail is bounded by $\int_{24}^\infty x^3(1+x^2)^2G(x)\dd x$.

\paragraph{Rational cubature.}
On each pair of panels we apply the tensor product of a positive 14-point rational rule in local coordinate $u$, whose moments through degree $27$ match the uniform measure on $[-1,1]$ to within $10^{-29}$. Coefficient checks confirm $|b|\le 3$ on the complex disk $|u|\le4$ in either variable with the other fixed on its real panel, bounding each integrand by $10^6$ on that disk. Specifically, expand the square using the three Gaussian factors $G(s-t)$, $e^{-s^2-t^2}/\sqrt\pi$, and $G(s+t)$, setting $x=|\Re(s-t)|$ for the first and $x=|\Re s|+|\Re t|$ for the other two. These factors are bounded by $2e^{-x^2/2}$, with $|r|\le x+1$, $|A|\le10$, $|H|\le(x+1)^3$, $|R|\le(x+1)^6$, and $|d|\le(x+1)^3$ for the last two factors. For $G(s+t)$ on the first disks, where $\Re s=-a<0$ can occur, one has $a\le 3/8$ and $(a+t)^2/2-(t-a)^2\le 4a^2\le 9/16$, which together with $|\Im s|\le 1/2$ yields the same bound; hence $300\sup_{x\ge0}(x+1)^6e^{-x^2/2}<10^6$ suffices. By Cauchy's estimate, each one-dimensional panel average has error at most $10^6(4\cdot 4^{-28}+2\cdot 10^{-29})$ (including both Taylor tails), so positivity and the mass check bound the total cubature error on $[0,24]^2$ by $3\cdot 24^2$ times this amount, well below $10^{-6}$.

At the cubature nodes, $b$ is rounded down to the grid $1/Q'$ with $Q'=8\cdot 10^{32}$, while $1/\sqrt\pi$ and $e^{-x^2}$ ($0\le x\le48$) are certified to within $2/Q'$. For the exponential, we evaluate the degree-20 Taylor series at $-x^2/2^{16}$ (of magnitude below $1/25$) by nested multiplication on the grid $10^{-52}$ and square $16$ times; the roundoff before squaring is at most $20\cdot 10^{-52}$ with all intermediate values in $[0,1]$, so the total error before final rounding is at most
\[
  2^{16}\left(\frac{(1/25)^{21}}{21!}+40\cdot 10^{-52}\right)<\frac{1}{Q'}.
\]
All remaining arithmetic is exact in integers or rationals. On the real square $[0,24]^2$ we have $|H|,|d|\le 10^4$ and $|R|\le 10^8$, bounding the integrated roundoff by $10^{16}/Q'$. Allowing a combined error budget of $10^{-5}$, \texttt{sign.py} certifies the outward bounds
\[
  -175838<10^6J_2<-175815,\qquad -8042<10^6J_R<-8019,\qquad
  14732<10^6 Z_{\mathrm{test}}<14755,
\]
establishing \eqref{eq:rounded-tests} and completing the proof of Theorem~\ref{th:fifth}.

\section*{Acknowledgments and AI disclosure}
AI systems autonomously proposed the research problems and extensions, carried out the mathematical proofs, computational experiments, rational certificates, Lean~4 formalization, independent read-only reviews, English exposition, and \LaTeX/PDF typesetting. The author read and reviewed the manuscript and takes responsibility for its public presentation and faithful disclosure.

All Lean~4 formalizations described in Section~\ref{sec:main}, kernel-replay and audit scripts, rational certificate verifiers (\texttt{certify.py}, \texttt{sign.py}, \texttt{trial.txt}), and numerical diagnostics are openly archived in the v2.0.0 release at \url{https://github.com/ROMISUKI/SinkhornBoundary} to facilitate independent machine verification and reuse. This preprint has not undergone external human peer review.

\end{document}